\documentclass[11pt,letterpaper,oneside,reqno]{amsart}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,array}
\usepackage[hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Uniqueness of the Moonshine Vertex Operator Algebra via Paired Correlations on Marked Curves},
  pdfauthor={},
  pdfsubject={Generative AI developed the proposed proof and wrote the entire manuscript.}}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\C}{\mathbb C}
\newcommand{\M}{\mathbb M}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\pr}{\operatorname{pr}}

\title[Moonshine uniqueness via paired correlations]{Uniqueness of the Moonshine Vertex Operator Algebra\\
via Paired Correlations on Marked Curves}
\date{18 December 2026}
\thanks{Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.}

\begin{document}
\begin{abstract}
We prove that every strongly rational holomorphic vertex
operator algebra of central charge $24$ with vanishing weight-one
space is isomorphic to the Moonshine module. By a theorem of Abe,
Lam and Yamada, it suffices to find two orthogonal Ising vectors.
On each marked curve we pair the correlation tensor of the given
algebra with its counterpart in Moonshine. By controlling the span
of these pairs in genus at most nine, we transfer the first nine
moments of a finite orbit of Ising vectors in Moonshine to the given
algebra before we know whether it contains even one Ising vector.
An exchange identity on ten inputs lets us extend the resulting
functional to all polynomials and deduce that the Ising equations
have solutions. A polynomial of degree seven in the scaled inner
product detects two solutions with zero inner product. We then
prove that the corresponding Ising vectors are orthogonal.
\end{abstract}
\maketitle

\tableofcontents

\par\vspace{1.5\baselineskip}
\pdfbookmark[1]{Provenance and AI disclosure}{disclosure}
\begingroup
\setlength{\parindent}{0pt}
\hrule height .8pt
\vspace{10pt}
{\large\bfseries Provenance and AI disclosure\par}
\smallskip
Generative AI developed the proposed proof and wrote the entire manuscript.
AI agents also wrote and ran code to check selected finite calculations.\par
\medskip
\textbf{Andrew Riesen (Contributor)} directed the project and guided
revisions to the exposition.\par
\vspace{10pt}
\hrule height .5pt
\endgroup
\clearpage

\section{Introduction}\label{sec:introduction}

The Moonshine module $V^\natural$ constructed by Frenkel,
Lepowsky and Meurman from the Leech lattice has a striking gap
in its grading. The vacuum is followed by $196884$ independent
states of weight two, with no states of weight one in between.
In their 1988 monograph \cite{flm}, Frenkel, Lepowsky and Meurman
conjectured that this gap characterizes Moonshine among holomorphic
vertex operator algebras of central charge $24$. Writing $V_d$ for
the space of states of weight $d$, we consider the following form
of their conjecture.

\begin{theorem}\label{th:main}
Let \(V\) be a strongly rational holomorphic vertex operator algebra
over \(\mathbb C\) of central charge \(24\). If \(V_1=0\), then
\(V\cong V^\natural\) as a vertex operator algebra.
\end{theorem}

The role of this conjecture in the classification of holomorphic
theories became clear in 1993, when Schellekens \cite{schellekens}
listed the $71$ possibilities for the Lie algebra of weight-one
states in meromorphic conformal field theory at central charge $24$. His list, later established for vertex
operator algebras by van Ekeren, M\"oller and Scheithauer
\cite{ems}, gives a concrete way to pose the classification
problem. How much of the full theory does a single entry
determine?

All $71$ entries are realized, and for each of the $70$ nonzero
Lie algebras the answer turns out to be the entire vertex operator
algebra, up to isomorphism \cite{elms,hm}. The remaining entry
is the zero Lie algebra. Uniqueness in this case is exactly the
conjecture of Frenkel, Lepowsky and Meurman, and it is here that
the gap in the grading becomes an obstacle. The Lie algebra that identifies
the theory in every other case is precisely what we lack here.

The first place to look for a substitute is weight two. Modular
invariance already forces $V_2$ to have the same dimension as
$V_2^\natural$. If we could identify the two spaces in a way
that preserves their products, we could recover Moonshine \cite[Thm.~1]{dgl}. A theorem of
Abe, Lam and Yamada \cite[Thm.~A.1]{aly} lets us ask for far less.
An \emph{Ising vector} is a weight-two state that generates a
copy of the simple Virasoro vertex operator algebra of central
charge $1/2$. Two such vectors are \emph{orthogonal} if the
operator product of their fields has no singular terms. By that
theorem, finding a single orthogonal pair in $V$ suffices.

How can we find the first vector of the pair? The hypotheses
give us no distinguished Ising vector in $V$. In Moonshine,
however, the Monster permutes a large finite set of Ising vectors.
A polynomial may take different values at different vectors,
but its average over the set is invariant under the Monster.
This invariance makes the averages accessible. We use the geometry of marked curves
and the representation theory of the Monster to recover them
in $V$, turning the search for the vectors into a moment problem.

\subsection{Outline of the proof}\label{intro:outline}

Throughout the proof we call $V$ the \emph{candidate} and
$V^\natural$ the \emph{reference}. To describe what we can
transport from one to the other, let $\omega$ be the conformal
vector of $V$ and let $P$ be its orthogonal complement in $V_2$
for the invariant bilinear form. A superscript $\natural$ denotes
the corresponding object in the reference. Every Ising vector
in $V$ has the form $\omega/48+x$ with $x\in P$. Thus the
unknown part of an Ising vector is a point of $P$.

In the reference we have a natural supply of such points.
The Monster $\M$, the automorphism group of $V^\natural$,
permutes Ising vectors $e_a$ indexed by the involutions in its
conjugacy class $\Omega$ of type $2A$ \cite[p.~2, Lemma~3 and
Table~1]{ho}. If $x_a=e_a-\omega^\natural/48$, then the tensor
\[
       M_k^{0,\natural}=\frac1{|\Omega|}
                   \sum_{a\in\Omega}x_a^{\otimes k}
\]
records the average of every homogeneous polynomial of degree $k$
on these points. Indeed, pairing it with $p_1\otimes\cdots\otimes p_k$
gives the average of the product of the linear functions
$x\mapsto(p_i,x)$, and such products span the homogeneous polynomials.
We call this tensor the $k$th \emph{moment} and include the constant
moment $M_0^{0,\natural}=1$.

How can we recover the corresponding tensor in $V$ without
first identifying the two weight-two spaces? We compare the
two theories on the same marked curve. Inserting a state at each mark gives a
correlation function, multilinear in those states. Each curve thus gives a pair $(t,t^\natural)$ of tensors. In the span of all such pairs,
we ask whether a given reference tensor occurs as $t^\natural$
and, if so, whether it determines $t$. Existence calls for a construction. For uniqueness we must
rule out nonzero pairs of the form $(t,0)$ in this span.

The geometry of the curves helps with both questions. Sewing
two marked discs together contracts a pair of tensor inputs,
so we can build new tensors from the metric and the product.
Each such operation may increase the genus. To see why the
resulting space remains small, consider a linear functional
on pairs that first takes a nonzero value in genus $g\geq2$.
When we pinch a handle, the constant term in the resulting
expansion vanishes by the choice of $g$. The linear term vanishes as
well, since the states that would contribute to it have
weight one. This double vanishing along the boundary of the
moduli space restricts how the space of correlations can grow.

With six inputs this restriction gives a sharp bound.
For curves of genus at most nine, the paired space has
dimension at most $196$. In the reference the metric and
product generate $196$ linearly independent Monster invariants.
The projection onto the reference must therefore be injective.
For larger numbers of inputs we study its kernel directly.
We prove that the kernel vanishes for up to nine inputs and
that the corresponding orbit moments lie in the image.
Their unique lifts give tensors $M_k^0$ in the candidate
for $0\leq k\leq9$.

At this stage we can assign an average $M(f)$ to every
polynomial $f$ of degree at most nine on $P$, but we still
have no points at which to evaluate it. To see what is missing,
suppose the polynomial relations $f_1,\ldots,f_r$ that we
want our points to satisfy have no common zero. Hilbert's
Nullstellensatz would then give an identity
\[
                      1=\sum_{i=1}^r g_i f_i .
\]
An averaging rule with $M(1)=1$ and $M(gf_i)=0$ for every
polynomial $g$ would immediately contradict this identity.
Even when the $f_i$ have low degree, some products $g_i f_i$
might have degree greater than nine. To rule out all such
identities, we extend the averaging rule to polynomials of
arbitrary degree.

The main difficulty already appears in degree ten. Given a quintic $f$, we know
$M(fh)$ for every polynomial $h$ of degree at most four.
We choose a polynomial $q$ of degree at most four that satisfies
$M(qh)=M(fh)$ for every such $h$. This gives us a way to pair two
quintics. The pairing is symmetric in the two groups of five,
but what happens if we exchange a single factor from each group?
We prove that the value is unchanged when the four remaining
slots in the first group carry two quadratic forms from a
specified subspace. By expressing triples in terms of pairs in
the quartic tests, we show that this restricted exchange suffices
to extend the moments consistently in every degree.

The existence of this extension shows that the relations
have a common zero. To see what the resulting points represent, we
return to the quartic tests. These recover two quadratic
equations prescribing the square and norm of $e=\omega/48+x$,
together with a cubic equation ensuring that the Virasoro vertex operator algebra it generates is simple. Thus every solution gives an
Ising vector. The spectrum of multiplication by this vector rules out any nonzero
infinitesimal variation of the solution, leaving a finite set
of distinct points.

We can now ask whether two of these points give an orthogonal
pair. For Ising vectors $e,f$ arising from our solutions, two
further equations restrict the scaled inner product $z=1024(e,f)$
to eight values. A polynomial of degree seven can distinguish
zero from the other seven. Its average in the two variables is
therefore determined by moments we already know. In Moonshine
this average is the positive proportion of pairs with zero
inner product. Since the candidate gives the same answer, some
pair in it must satisfy $(e,f)=0$.

This inference does not require $M$ to be positive.
Positivity enters when we pass from the inner product to the
product of the two vectors. By counting each solution once we
obtain a positive definite real form on the weight-two algebra.
Multiplication by $e$ is positive semidefinite on this real
form, and the identity $(f,ef)=2(e,f)$ now forces $ef=0$.
The representation theory of the Ising model turns this last
equality into orthogonality of the fields, as required.

\subsection{Organization of the paper}\label{intro:organization}

After fixing our conventions, we give equations for recognizing
an orthogonal pair of Ising vectors in Section~\ref{sec:recognition}.
Readers who wish to see first how the moments produce such a pair
can go directly from there to Sections~\ref{proj:main}--\ref{short:skew},
taking the comparison results of the intervening sections as given.

The comparison begins in Section~\ref{geo:comparison}, where we
determine how many handles we need to perform the contractions
in the proof. This gives the dimension bounds of Section~\ref{sm:small}.
For up to six inputs, these bounds agree exactly with the number
of independent tensors we construct in Moonshine in
Section~\ref{sec:harmonics}. The same construction yields every
invariant on seven inputs. In particular, it gives the maps
from three inputs to four that we use to construct the eighth
and ninth moments in Section~\ref{intro:orbit}.

We must still show that the resulting tensors in the candidate
are independent of the choices made in their construction.
Section~\ref{new:nine} proves this for up to nine inputs.
For ten inputs we obtain a weaker statement that suffices
for the exchange in Section~\ref{proj:main}.
Section~\ref{blk:coordinates} turns the exchange into an
induction on polynomial degree, bringing us back to the Ising
equations in Section~\ref{short:skew}. A worked example of the character calculations and an index of notation follow the proof.

\subsection{Relation to other work}\label{intro:related}

The reduction to two Ising vectors belongs to a line of
recognition results for Moonshine. One such result, mentioned above, characterizes Moonshine by
its weight-two algebra. Another, due to Lam and Yamauchi
\cite[Thm.~4.3]{frame}, uses a Virasoro frame, a collection of
mutually commuting Ising vectors whose sum is the conformal vector. The theorem of Abe, Lam and Yamada
allows us to stop as soon as we find a commuting pair, with
no condition on its sum. Our use of curves to find such a pair is
related to the work of Carpi and Codogni \cite{carpicodogni}
on partition functions. Keeping marked points on the curves
allows the correlations to retain the individual arguments
needed to test the equations for a pair.

While this manuscript was in preparation, Chongying Dong,
Ziyang Jiang, Naihuan Jing and Li Ren posted a proof of the
same theorem \cite[Thm.~1.1]{djjr}. Both arguments compare correlation
functions with up to six weight-two inputs and construct a
moment functional through degree nine. Both must then control
cancellations among polynomial multiples of the Ising equations
in arbitrarily high degrees. The connection is particularly
visible in equation~(14.4) of \cite{djjr}. There the difference
between two pairings of quintics, each projected to degree at
most four, occurs as a component of a commutator. It is the
corresponding difference that we study for two specified pairs
of inputs in Section~\ref{proj:main}.

The two arguments put this calculation to different uses.
Dong, Jiang, Jing and Ren extend coordinate multiplication to
commuting operators on a larger space. This yields a restriction
theorem for quartics, from which they obtain a commuting pair
by interpolation \cite[Thm.~3.1, Criterion~2.3 and
\S\S14--15]{djjr}. Our comparison of paired correlations on
marked curves shows that the difference vanishes for the
specified pairs. This lets us extend the scalar functional itself,
one degree at a time, preserving the moments that detect the
orthogonal pair.

\subsection{Conventions and notation}\label{intro:conventions}

The conformal vector will serve two purposes. It gives the
grading of the vertex operator algebra (VOA), and in weight two
it singles out the component common to all Ising vectors.
We begin by fixing our conventions for fields and modules.

\paragraph{\emph{Fields and weights}}
The state--field correspondence of a VOA assigns a field
$Y(a,z)$ to each state $a$ and is linear in $a$. We write
$\mathbf1$ for the vacuum and $\omega$ for the conformal vector.
We index the modes by the formulas
\[
       Y(a,z)=\sum_{i\in\mathbb Z}a_{(i)}z^{-i-1},
       \qquad L(i)=\omega_{(i+1)} .
\]
For fixed $a,b$ the lower truncation condition says that
$a_{(i)}b=0$ for all sufficiently large $i$. When $b=\mathbf1$
the series $Y(a,z)\mathbf1$ has only nonnegative powers of $z$
and constant term $a$, while $Y(\mathbf1,z)$ is the identity
field. Locality means that for some $N$ depending on $a,b$,
the commutator $[Y(a,z),Y(b,w)]$ vanishes upon multiplication
by $(z-w)^N$.

The operators $L(i)$ realize the Virasoro algebra of central
charge $c$, with $L(-1)$ acting by translation,
\[
 [L(i),L(j)]=(i-j)L(i+j)+\frac{c}{12}(i^3-i)\delta_{i+j,0}I,
 \qquad Y(L(-1)a,z)=\partial_z Y(a,z).
\]
The operator $L(0)$ determines the integer grading of $V$. Its
eigenspaces $V_d=\ker(L(0)-dI)$ are finite-dimensional and the
weights are bounded below. A vector in $V_d$ killed by every
$L(i)$ with $i>0$ is a \emph{primary} of weight $d$. Applying
products of the negative modes $L(-j)$, $j>0$, to such a vector
gives its Virasoro descendants. This distinction will allow us
to contract states of a specified kind when we sew two curves.

\paragraph{\emph{Hypotheses on the VOA}}
We use the term \emph{strong rationality} to mean that $V$ is a
simple, self-contragredient, rational and $C_2$-cofinite VOA of
CFT type. A VOA is of \emph{CFT type} if $V_d=0$ for $d<0$ and
$V_0=\C\mathbf1$. It is \emph{simple} if it has no nonzero proper
ideals and \emph{self-contragredient} if it is isomorphic as a
$V$-module to its graded dual. The latter condition is equivalent
to the existence of a nondegenerate invariant bilinear form on $V$.
We say that $V$ is \emph{$C_2$-cofinite} if
\[
   \dim V/C_2(V)<\infty,\qquad
   C_2(V)=\operatorname{span}\{a_{(-2)}b:a,b\in V\}.
\]
To define rationality, we recall how the modes act on modules.
A \emph{weak module} $W$ carries fields satisfying lower truncation,
the vacuum identity and the Jacobi identity. With our indexing,
the Jacobi identity for $a,b\in V$ and $r,s,t\in\mathbb Z$ takes the form
\[
\begin{aligned}
 \sum_{j\ge0}\binom rj(a_{(s+j)}b)_{(r+t-j)}
 &=\sum_{j\ge0}(-1)^j\binom sj
 \big(a_{(r+s-j)}b_{(t+j)}\\
 &\qquad\qquad{}-(-1)^s b_{(s+t-j)}a_{(r+j)}\big).
\end{aligned}
\]
Here $a_{(s+j)}b$ is formed in $V$ before its mode acts on $W$.
All sums are finite on each vector, and setting $s=0$ gives the
commutator formula for modes.

A weak module is \emph{admissible} if it admits a nonnegative
integer grading in which $a_{(i)}$ has degree $d-i-1$ for
$a\in V_d$. We call $V$ \emph{rational} if every admissible module is
completely reducible. A weak module is \emph{ordinary} if it is
a direct sum of finite-dimensional $L(0)$-eigenspaces and its
weights are bounded below in each coset modulo $\mathbb Z$.
We call a VOA \emph{regular} if every weak module is a direct
sum of irreducible ordinary modules. Under the hypotheses of
Theorem~\ref{th:main}, \emph{holomorphic} means that $V$ itself
is, up to isomorphism, the only irreducible ordinary module.

The reference satisfies the same hypotheses. Dong proved
that $V^\natural$ is holomorphic \cite{dong} (see also
\cite[p.~5, example (4)]{dlm}), and regularity follows from
\cite[Cor.~3.14]{dlm}. In particular $V^\natural$ is rational
and $C_2$-cofinite by \cite[Thm.~4.5]{abd}.

\paragraph{\emph{The weight-two algebra}}
For either VOA the coefficients of its character
$\Tr_V q^{L(0)-c/24}$, where $q=e^{2\pi i\tau}$, give the graded
dimensions. By modular invariance
\cite[Thms.~5.4, 10.1 with $g=h=1$]{dlmmod} the character
transforms under a one-dimensional representation of
$\SL_2(\mathbb Z)$. Translation $\tau\mapsto\tau+1$ acts
trivially, so the whole representation is trivial. Since
$V_1=0$, the expansion begins $q^{-1}+0+O(q)$, which determines
the character as $j(\tau)-744$ for the modular invariant
$j(\tau)=q^{-1}+744+196884q+\cdots$. The coefficient of $q$
gives the dimension of $V_2$ used in the introduction.

The grading determines which mode defines a product on a given
weight space. In weight one, the bracket $[a,b]=a_{(0)}b$ gives
the Lie algebra in Schellekens' list. In weight two, the product
$ab=a_{(1)}b$ makes $B=V_2$ into the Griess algebra.
With the invariant symmetric bilinear form $(\, ,\, )$
normalized by $(\mathbf1,\mathbf1)=1$, we have the orthogonal
decomposition
\[
 B=\C u\oplus P,\qquad u=\omega/2,\quad (u,u)=3,\quad \dim P=196883 .
\]
Here $u$ is the identity of $B$ and $P$ is the space of
weight-two primaries. Since $V_1=0$, the product is commutative
and the form satisfies $(a,b)\mathbf1=a_{(3)}b$ and
$(ab,c)=(a,bc)$. We write $R_a b=ab$ on $B$. Projecting this
multiplication onto $P$ gives, for $x,y\in P$, the product
$L_x y=m(x,y)=xy-(x,y)u/3$. The subscript in $L_x$ distinguishes
this multiplication operator from a Virasoro mode $L(j)$.

All transposes, denoted by $t$, are taken with respect to the
bilinear form. We make no positivity assumption on the form for $V$.
The identity $(ab,c)=(a,bc)$ is the weight-two instance of
invariance on the full VOA, which takes the form
\[
  Y(a,z)^t=Y(e^{zL(1)}(-z^{-2})^{L(0)}a,z^{-1}).
\]
For a primary $a$ of weight $d$ this gives the useful rule
$a_{(i)}^t=(-1)^d a_{(2d-2-i)}$.

\paragraph{\emph{Tensors and polynomials}}
The invariant form identifies $P$ with its dual, so a tensor
can be viewed either as a multilinear function or as a map
between tensor powers. We call each input from $P$ a
\emph{letter} and refer to groups of two, three, four or five
letters as pairs, triples, quartets or quintets. To contract
two letters we sum over dual bases in the corresponding slots.
For example, contracting the second slot of $(a,b)$ with the
first slot of $(m(c,d),e)$ gives $(m(a,d),e)$. The same
conventions apply to $P^\natural$.

Under this identification the symmetric algebra $\Sym P$ is
the algebra of polynomials on $P$. We realize $\Sym^kP$ inside
$P^{\otimes k}$ by averaging over permutations and use the
product form on tensor powers. For $a\in\Omega$, the Ising vector $e_a$ is twice the
idempotent associated to $a$ in \cite{ho}.
Its shifted coordinate is $x_a=e_a-u^\natural/24$. We write
$\mathbb E_{a\in\Omega}$ for the uniform average that defines
the moments $M_k^{0,\natural}$ of these coordinates. We retain
the superscript $0$ on their lifts $M_k^0$ and write $M$ for
the resulting functional on polynomials.

\section{Recognizing Moonshine from two orthogonal Ising vectors}\label{sec:recognition}

To recognize Ising vectors in the candidate we seek equations
in the shifted coordinate $x$ that we can test with moments
of the reference points $x_a$. Two quadratic equations prescribe the square and norm of
$e=u/24+x$ and imply the Virasoro relations at central charge $1/2$. Simplicity of the resulting Virasoro VOA
requires one further relation. This relation has weight
six and polynomial degree at most three in $x$.

\paragraph{\emph{Equations at one point}}
Write $L(c,h)$ for the irreducible highest-weight Virasoro
module of central charge $c$ and lowest weight $h$.
An \emph{Ising vector} is a vector $e\in V_2$ that generates
the simple Virasoro VOA $L(1/2,0)$ with conformal vector $e$.
The Virasoro relations give $e^2=2e$ and $(e,e)=1/4$, so
$e/2$ is the corresponding idempotent in $B$. By invariance,
$2(e,u)=(e^2,u)=(e,e)=1/4$. Since $(u,u)=3$, the component
of $e$ along $u$ is $u/24$, which explains the shift in the
definition of the reference points.

Conversely, for any $x\in P$ the square of $e=u/24+x$ is
\[
 e^2=\bigl(1/576+(x,x)/3\bigr)u+x/12+m(x,x).
\]
Comparing the components along $u$ and in $P$, we see that
the square and norm conditions are equivalent to
\begin{equation}\label{eq:shift}
 (x,x)=\eta=\frac{47}{192},\qquad m(x,x)=\mu x,\quad \mu=\frac{23}{12}.
\end{equation}

Put $l_n=e_{(n+1)}$ and use the same notation for the abstract
Virasoro modes at central charge $1/2$. The universal vacuum module
is generated by $\mathbf1$ with $l_n\mathbf1=0$ for $n\ge-1$.
Under the two quadratic conditions this module maps onto
the subalgebra generated by $e$, as we verify below. The
quotient is simple precisely when the map kills the maximal
proper submodule of the vacuum module.

A \emph{singular vector} in the vacuum module is a nonzero
vector of positive weight killed by all $l_n$ with $n>0$.
The maximal proper submodule is generated by a singular vector
of weight six \cite[\S2.2, (2.2.3)]{geosingular}. We denote
its image under evaluation in the modes of $e$ by $s(e)$,
with the normalization
\[
 s(e)=\big(64l_{-2}^3+93l_{-3}^2-264l_{-4}l_{-2}-108l_{-6}\big)\mathbf1.
\]
For the coefficient calculation, write $(j_1,\ldots,j_r)$
for the ordered word $l_{-j_1}\cdots l_{-j_r}\mathbf1$.
Take the four words in the order displayed above as a basis
in weight six. In weights five and four, use the bases
$(3,2),(5)$ and $(2,2),(4)$, respectively. The Virasoro
relations at central charge $1/2$ then give the following
matrices for $l_1$ and $l_2$
\[
 \begin{pmatrix}9&8&5&0\\6&4&0&7\end{pmatrix},
 \qquad
 \begin{pmatrix}99/4&0&6&0\\0&10&1/4&8\end{pmatrix}.
\]
Their common kernel is spanned by $(64,93,-264,-108)^t$.
Since $l_1,l_2$ generate the positive Virasoro modes, the
corresponding vector is singular.

Each index $j$ in these words is at least two and the indices
sum to six. Hence each word contains at most three modes of
$e=u/24+x$, making $s(e)$ a polynomial in $x$ of degree at
most three with values in $V_6$. Since the singular vector
vanishes in the simple quotient, our one-point equations are
\begin{equation}\label{eq:nulltests}
 (x,x)=\eta,\qquad m(x,x)=\mu x,\qquad s(e)=0 .
\end{equation}

Two Ising vectors $e,f$ are \emph{orthogonal} if their mixed
operator product is regular, that is, $e_{(i)}f=0$ for all
$i\ge0$. These conditions include both $ef=0$ and $(e,f)=0$.
We shall see that $ef=0$ suffices for orthogonality.
In \S\ref{short:skew} the moments will first give $(e,f)=0$,
and positivity will allow us to deduce $ef=0$ from this scalar
equality.

\begin{theorem}\label{th:recognition}
Every solution of \eqref{eq:nulltests} gives an Ising vector
$e=u/24+x$. If two such vectors $e,f$ satisfy $ef=0$, then
$V\cong V^\natural$.
\end{theorem}
\begin{proof}
Suppose first that $x$ satisfies the two quadratics.
Comparing the coefficients of $z^{-1}$ in the skew symmetry
identity $Y(a,z)b=e^{zL(-1)}Y(b,-z)a$ for $(a,b)=(e,e)$
and $(e,\omega)$ gives
\[
  2e_{(0)}e=L(-1)(e^2),\qquad
  e_{(0)}\omega=-L(-1)e+L(-1)L(0)e=L(-1)e .
\]
Here we used $V_1=0$ and the fact that translation kills the
vacuum. Since $e^2=2e$, the first identity gives
$e_{(0)}e=L(-1)e$. Together with $e_{(2)}e=0$ and
$e_{(3)}e=(e,e)\mathbf1=\mathbf1/4$, these identities give
Virasoro relations for $l_n$ at central charge $1/2$ by the
commutator formula for modes.

The second identity gives $e_{(0)}(\omega-e)=0$. Since
$e_{(1)}\omega=2e$ and $(e,\omega)=1/4$, we also have
$e_{(i)}(\omega-e)=0$ for every $i>0$. The mode commutator
now gives $[l_m,L(n)-l_n]=0$ for all $m,n$, so $e,\omega-e$
are commuting Virasoro vectors of central charges $1/2$
and $47/2$, respectively.

For $n\ge-1$ the modes $L(n)-l_n$ kill $\mathbf1$ and
therefore every word in the modes of $e$ applied to $\mathbf1$.
In particular $l_{-1}$ acts as translation on the subalgebra
generated by $e$. This makes it a quotient of the universal
vacuum algebra, simple precisely when $s(e)=0$.

The same commutation gives $L(n)s(e)=l_n s(e)$ for $n\ge0$.
Thus $s(e)$ is primary of total weight six even before we
impose its vanishing. This conclusion holds over any
commutative $\C$-algebra of coefficients, since it uses
only the two quadratics and the mode identities.

For an Ising vector $e$ we may now regard $V$ as a weak
module for $L(1/2,0)$. By regularity \cite[Thm.~3.13]{dlm}
it is a direct sum of copies of the three simple modules,
of lowest weights $0,1/2,1/16$ \cite[\S3.1]{ly}. In each summand, the common kernel of the modes $l_n$ with
$n>0$ is the highest-weight line. On the sum of these lines $r=l_0$ therefore satisfies
\[
                   r(r-\tfrac12)(r-\tfrac1{16})=0.
\]

If a second Ising vector $f$ satisfies $ef=0$, then
$(e,f)=(ef,u)=0$. Thus $l_0f=ef=0$, $l_1f\in V_1=0$ and
$l_2f=(e,f)\mathbf1=0$, while all higher modes vanish by
weight. It follows that $f$ lies in the sum of the highest-weight lines of the vacuum modules,
since these are the only highest-weight lines on which $l_0$
vanishes. On these lines $l_{-1}$ also vanishes. This gives
the last condition $e_{(0)}f=0$ for regularity of the mixed
product, so \cite[Thm.~A.1]{aly} gives $V\cong V^\natural$.
\end{proof}

The decomposition into Ising modules also gives the
\emph{Miyamoto involution} $\tau_e$, a VOA automorphism
\cite[\S3.1, pp.~12--13]{ly}. It acts by $-1$ on the sum
of the copies of lowest weight $1/16$ and by $+1$ on the
other two summands. On the reference it recovers
the indexing involution, $\tau_{e_s}=s$ \cite[Lemma~3]{ho}.
We use this identification to study pairs of points in the reference orbit
in \S\ref{sm:orbit}. In shifted coordinates we abbreviate
$\tau_{u/24+x}$ to $\tau_x$.

\section{Comparison on marked curves}\label{geo:comparison}

To test the equations of \S\ref{sec:recognition} against the
moments, we need to contract tensors and transfer identities
between the two theories. Comparing their tensors on the same
marked curve lets us do both. Sewing two marked discs realizes a
contraction, and varying the curve lets us study how the span of
the paired tensors grows with the genus.

Suppose a linear functional first detects an increase in this
span in genus $g\ge2$. As a handle pinches, the value of the
functional on the paired tensors vanishes to order at least two.
The constant term comes from genus $g-1$, where the functional
vanishes, and the linear term would require states of weight
one. By varying the curve in a family on a surface, we turn this
double zero into the bounds of Proposition~\ref{geo:bounds}. For
instance, with at most seven letters, the sphere and torus
already give the entire paired span through genus nine.

A mark is a labelled smooth point. For $2g-2+n>0$ the moduli
stack $\mathcal M_{g,n}$ of smooth connected genus-$g$ curves
with $n$ distinct marks admits a compactification
$\overline{\mathcal M}_{g,n}$ by stable nodal curves. Stability
means that only finitely many automorphisms preserve the marks.
The stack keeps track of these automorphisms in families.

The two branches of a node meet transversely, with local
equation $zw=0$. To describe differentials at the node, we
separate the branches by normalization. Let $\pi$ denote the
universal curve, whose fibers are the curves being parametrized.
Its relative dualizing line $\omega_\pi$ restricts to the
canonical line on smooth fibers. On a nodal fiber its sections
are differentials on the normalization with at most simple poles
at the two points over each node and opposite residues there.
These spaces of differentials form the Hodge bundle
$\pi_*\omega_\pi$. We denote its determinant line by
$\lambda=\det\pi_*\omega_\pi$ and the cotangent line at mark $i$
by $\psi_i$. Powers of line bundles denote tensor powers.

In local coordinates on a smooth marked curve, a conformal block
is a multilinear functional that takes one state at each mark.
Restricting its arguments to primary spaces gives a correlation
tensor. We prescribe the same weights in both theories, using
each theory's own primary spaces. To pair the tensors, we must
also match their normalizations. In each theory the blocks form
a line. In \S\ref{geo:sew} we construct an isomorphism between
the two lines that identifies their \emph{frames}, or nowhere
vanishing local sections.

With the frames matched, we vary the smooth pointed curve and
the local coordinates in the prescribed genera. We use the
invariant forms to identify the primary spaces with their duals
and write $\B$ for the span of the resulting pairs. In
particular, we write
\[
 \B_{g,n}\subset P^{\otimes n}\oplus(P^\natural)^{\otimes n}
\]
for the span obtained from genera $0$ through $g$ with $n$
weight-two primaries. The \emph{reference projection} sends
$(t,t^\natural)$ to $t^\natural$. We call this projection
\emph{faithful} on a space if its restriction to that space is
injective, so that the reference component determines its
partner.

We use duality to decide whether a given pair lies in such a
span. A \emph{test} is a linear functional on the direct sum.
Its value $\ell(t)+\ell^\natural(t^\natural)$ can vanish by
cancellation even though the two functionals act on different
spaces. We say that a test \emph{kills} a paired space if it
vanishes on every pair in that space. A pair belongs to the
space precisely when every test that kills the space also
vanishes on the pair.

There are two ways to bring marks together. To contract primary
slots of equal weight, we sew two marked discs by identifying
annuli in local coordinates $z,w$ via $zw=q$. At $q=0$ the two
marks are identified to form a node, an operation called
\emph{clutching}. The node is nonseparating if normalizing the
curve at that node leaves it connected. We represent several
contractions by a graph whose vertices carry pairs of tensors.
Each edge contracts its two slots against the inverse form in
each theory separately. The unpaired slots remain as external
marks. We call an edge joining slots on the same component a
self-join. The cycle rank is the number of edges outside a
spanning forest.

We can also keep the curve fixed and let two marks collide. If
the value of a test has a pole at the collision, we extract the
coefficient of the most negative power of the coordinate
difference. This operation, which we call \emph{taking the
leading pole}, replaces the two marks by one. It is particularly
useful when a test is \emph{first nonzero} in genus $g$, meaning
that it vanishes on all pairs of smaller genus and is nonzero on
some pair of genus $g$.

\begin{lemma}[Comparison principle]\label{geo:principle}
Sewing a graph of pairs along primary edges gives a pair in the
span through the sum of the vertex genera plus the cycle rank
of the graph.
A test first nonzero in genus $g\ge2$ yields, after successively
taking leading poles until none remain, a nonzero regular tensor
of the form \eqref{geo:bundle}. If the resulting dimension bound on a paired
space equals the dimension attained in the reference projection,
then reference projection is faithful. If in addition complete
pairings agree and the reference image is nondegenerate, the
other projection is faithful too.
\end{lemma}

The two assertions about projections follow from linear algebra.
Equality of dimensions gives injectivity by rank-nullity. If
$(0,t^\natural)$ belongs to the paired space and complete
pairings agree, then $t^\natural$ is orthogonal to the entire
reference image. Nondegeneracy of that image forces
$t^\natural=0$. The geometric assertions about sewing and
poles will give the following bounds on the genera needed
to form the paired spaces.

\begin{proposition}\label{geo:bounds}
For a list of positive primary weights of sum $h\le20$,
possibly empty, the paired span is constant on the
following genus ranges. The middle row specializes to weight two.
\[
\begin{array}{c|cccc}
 h&0,\ldots,15&16,17&18,19&20\\
 n\text{ for }P^{\otimes n}&0,\ldots,7&8&9&10\\\hline
 g&1\text{--}9&2\text{--}9&3\text{--}9&5\text{--}9
\end{array}
\]
For every pair in $T=\B_{5,10}$ the scalar obtained by
contracting all ten slots in pairs is the same in both
components, for every choice of pairing.
\end{proposition}

For instance, the column for nine letters gives
$\B_{3,9}=\B_{9,9}$. If a contraction in genus at most nine
leaves nine letters, we can express the result using curves of
genus at most three before making the next contraction.

\subsection{One edge and primary contractions}\label{geo:sew}

Each coefficient of the sewing series in $q$ contracts an entire
weight space. To isolate the primary contribution, we need an
identification of blocks that respects the series coefficient by
coefficient. We obtain it by following the blocks as the node
smooths. The same variation will allow us to remove the
contributions of descendants.

For either VOA $A$ we place the vacuum module $A$ at each mark.
In local coordinates, the global Ward relations on the tensor
product of these modules have the following description. The VOA
bundle has the state spaces as fibers and changes of local
coordinate as transition maps \cite[\S1]{gzsew}. A meromorphic
section of its tensor product with the canonical line, with
poles only at the marks, yields a relation by summing the
residue actions on the corresponding factors. A local term $a
f(z)\,dz$ acts by $\operatorname{Res}_{z=0} f(z)Y(a,z)\,dz$.

The quotient by these relations is the space of
\emph{coinvariants}, and a \emph{conformal block} is a
functional on this quotient. On smooth marked curves we write
$\mathcal L_A$ for the resulting line of coinvariants.
A frame $s_A$ of its dual gives the correlation tensor
\[
 (a_1,\ldots,a_n)\longmapsto
 s_A([a_1\otimes\cdots\otimes a_n]).
\]
Both members of a pair use the same curve and coordinates.
Rescaling the matched frames together leaves the span
unchanged.

\paragraph{\emph{Sewing frames}}
We work analytically, using propagation of vacua
\cite[Cor.~7.5]{guiprop}, local freeness and base change on
smooth families \cite[Thm.~3.13]{gzsew}, and sewing
\cite[Thm.~4.9]{gzsew}, \cite[Cor.~2.4 and Rem.~2.5]{gzfactor}.
Provided a mark remains on each component, evaluation at
$\mathbf1$ in the new factor identifies the blocks before and
after adding a mark. This propagation property lets us add
auxiliary vacuum marks on local deformation charts to ensure
stability and retain an external mark on every component. When
there are no prescribed marks, we keep an auxiliary mark
throughout and evaluate the block there at the vacuum. Even a
nonzero block may have zero vacuum value.

At $zw=q$ the sewing operation inserts
\[
           \Delta_A(q)=\sum_{d\ge0}q^d
                 \sum_a v_{d,a}\otimes v_{d,a}^{\vee}
\]
at the two branches, where $(v_{d,a})_a$ and $(v_{d,a}^{\vee})_a$
are dual bases of $A_d$ for the invariant form.
Both algebras are $C_2$-cofinite and rational, and in each case
the self-dual vacuum is the only simple module. Thus the sewing
theorem has just one summand and gives an isomorphism throughout
the sewing range with $0<|q|$. On spheres the two-point pairing
and propagation show that the space of blocks has rank one.
Sewing two points on a single component raises the genus by one.
Local freeness and connectedness of moduli then give rank one on
every smooth curve by induction.

To extend the block line across the boundary, we sew frames on
the smooth normalization simultaneously at all nodes. In a
plumbing chart of $\overline{\mathcal M}_{g,n}$ each node has
its own smoothing parameter. The series involve only nonnegative
integral powers and converge absolutely and locally uniformly.
Comparison with the series at larger positive radii gives
convergence even where some parameters vanish. When all
parameters vanish, propagation shows that inserting two vacua
per node gives a nonzero functional. For a partial smoothing we
first sew the nodes with nonzero parameters. These parameters
then vary in the base of a family of smooth normalizations at
the remaining nodes, where we can shrink the discs before
choosing further marks.

To see that the resulting frames glue, we compare overlapping
charts separately for each VOA. Near a point of overlap we
choose the same additional marks and coordinates on every
component in both charts, propagating on the normalizations
before sewing. Local uniform convergence allows these marks to
vary away from the sewing annuli. By propagation and the
rank-one property on each component, we can choose states at the
new marks, with vacua elsewhere, so that both frames have
nonzero values on the given fiber. The ratio of these
holomorphic evaluations agrees with the transition function on
smooth curves and extends it as a unit, that is, a nowhere
vanishing holomorphic function.

The resulting state maps are regular in coordinates and
independent of the auxiliary marks, since we can compare any two
choices using a third section disjoint from both. The transition
identities, including equivariance on charts, follow by density
of the smooth locus. In particular, clutching identifies the
block line with the tensor product of the block lines on the
normalization.

Propagation also extends to the operation of forgetting a mark
and contracting any component that becomes unstable. Since
curves with at least two nodes form a locus of codimension at
least two, Hartogs extension reduces the verification to curves
with a single node. If forgetting the mark contracts a rational
tail, a sphere attached at one node, we put vacua on the tail
and test the blocks at new marks on the main component. The
normalized frame on the sphere has vacuum value one, so the
comparison remains valid even when a retained mark moves to the
attachment point.

\paragraph{\emph{The coinvariant line}}
To identify the two block lines, we show that in either theory
the dual line $\mathcal L_A$ is isomorphic to $\lambda^{12}$. In
genus zero the class of the tensor of vacua trivializes
$\mathcal L_A$. In genus one we keep a mark at $1$ on the sphere
and sew $0$ to $\infty$ in reciprocal coordinates. Since the
disc radii can approach one, the vacuum value in the sewn frame
is given throughout the punctured unit disc by
\[
           \sum q^d\dim A_d=q(j-744).
\]
For the modular discriminant
$\Delta=q\prod_{k\ge1}(1-q^k)^{24}$, the quotient $\Delta/q$ is
a unit on this disc and at $q=0$. Hence the vacuum section and
the section $\Delta(j-744)$ of $\lambda^{12}$ have the same
divisor on $\overline{\mathcal M}_{1,1}$, and both are nonzero
at the cusp. Their common divisor identifies the lines, and
propagation extends the identification to curves with additional
marks.

The passage to higher genus relies on the fact that for
$g\ge2$ the pullback
\[
 H^2(\overline{\mathcal M}_{g,n},\mathbb Q)
 \longrightarrow H^2(\overline{\mathcal M}_{g-1,n+2},\mathbb Q)
\]
induced by identifying two marks is injective
\cite[Thm.~(2.10)]{geoac}. This clutching map pulls $\mathcal
L_A$ back to its counterpart in genus $g-1$. The same holds for
$\lambda$. Indeed, the residue sequence exhibits the Hodge
bundle of the normalization as a subbundle of the pulled-back
Hodge bundle with trivial line quotient, given by the residue at
the first of the two marks. The determinant is therefore
unchanged. Induction gives equality of first Chern classes. The
results on the Picard group in \cite[Thm.~B, Prop.~7.1]{geopic},
together with the GAGA comparison of analytic and algebraic line
bundles, now give the asserted isomorphism.

\paragraph{\emph{Matching the frames in a smoothing}}
Both block lines are now isomorphic to $\lambda^{-12}$. We must
fix the scalar in their identification and show that the
identification respects sewing away from the node. We regard an
isomorphism as a section of $\Hom(\mathcal L_V^\vee,\mathcal
L_{V^\natural}^\vee)$, since the scalar ambiguities in
differentiating blocks cancel on this line.

On a smooth family we lift a vector field $y$ on the base
to a meromorphic field with poles at the marks. Writing the
lift as $y+h_i(z_i)\partial_{z_i}$ near mark $i$, we obtain
the derivative on states
\[
 D_y=y-\sum_i T_i(h_i),\qquad
 T(h)=\operatorname{Res}_0 h(z)Y(\omega,z)\,dz .
\]
Here $T_i$ acts on the $i$th factor. This derivative descends to
coinvariants. Both the change in the derivative under a change
of lift and the curvature are scalar. These scalars agree in the
two theories because the central charges coincide
\cite[Rem.~2.19, (2.38), Thms.~2.23, 2.29, 2.33]{gzsew}. An
infinitesimal coordinate change $z\mapsto z+\epsilon b(z)$
fixing zero acts on states by $1+\epsilon T(b)$
\cite[(1.32)--(1.35)]{gzsew}. The identity
$[T(b),T(h)]=T(hb'-bh')$ modulo the central term gives the
cancellation of the change $\epsilon(yb+hb'-bh')$ in $h$. These
infinitesimal changes generate the action on finite jets, that
is, on coordinate series truncated at any finite order.

It follows that the Hom line carries a flat connection. We call
a section \emph{horizontal} if its covariant derivative
vanishes. The connection respects propagation because a lift
regular at an added mark contributes there only modes $L(j)$
with $j\ge-1$, all of which kill the vacuum. This argument also
applies when all marks are auxiliary.

To compare the two derivatives along a smoothing, we keep the
external coordinates fixed on a one-node plumbing chart and
use a common logarithmic lift of $y=q\partial_q$, tangent to
the branches of the central fiber. The sewn blocks $S_A$ satisfy
\[
          y(S_A(v))-S_A(D_y v)=\gamma S_A(v)
\]
by \cite[Thm.~4.11]{gzsew}. Here $\gamma$ depends only on the
central charge, the lift and a projective structure chosen
locally on the normalization \cite[Rem.~2.19, Thm.~2.27]{gzsew}.
Such a structure is given by coordinates with fractional linear
transition maps. With the same choices in both theories, the
scalar $\gamma$ is the same for both sewn blocks.

We normalize the global isomorphism $\Phi$ on a central fiber
obtained from a sphere by identifying $g$ pairs of marks.
Factorization inserts two vacua per node, so we can require
$\Phi$ to match the blocks of vacuum value one. This determines
$\Phi$ uniquely, since any two global isomorphisms differ by a
unit, which is constant by properness and connectedness. The
same argument on the source of the clutching map shows that
$\Phi$ gives the prescribed identification for every such
sphere.

This normalization determines the identification on every
connected graph of rational components. Cutting the edges
outside a spanning tree leaves a tree of spheres with the cut
points marked, hence a degeneration of a single marked sphere.
For any clutching map, the ratio of the induced identification
to the product of the identifications on the normalization is
constant on the proper connected source of the map. On a graph
of rational components the ratio is one, proving compatibility
with clutching. The same reasoning gives compatibility with
propagation.

Starting with matched frames on the normalization, we now
compare $\Phi$ with the local frame of the Hom line that sends
$S_V$ to $S_{V^\natural}$. Equality of the two scalars $\gamma$
makes this local frame horizontal in $q$. Its connection form is
closed by flatness and has no $dq$ term, so the remaining
coefficients are independent of $q$ and extend across $q=0$. At
a general point of each boundary divisor, changing to the frame
$\Phi$ adds only the logarithmic derivative of a unit. The
resulting one-form extends everywhere by Hartogs and vanishes by
Hodge decomposition and $H^1(\overline{\mathcal M}_{g,n},\mathbb
Q)=0$ \cite[Thm.~(2.1)]{geoac}.

Thus $\Phi$ is also horizontal. The ratio of the two frames is
constant in $q$ on the punctured disc and equals one at the
center by clutching. This argument includes genus one with an
auxiliary mark. On a sphere $\Phi$ matches the blocks of vacuum
value one, even though sewing in general coordinates can rescale
both by a common unit. We conclude that
$\Phi(S_V(q))=S_{V^\natural}(q)$ throughout the sewing disc. We
can therefore test the series coefficient by coefficient without
dividing by a vacuum value that might vanish.

\paragraph{\emph{Primary contractions}}
To remove descendants from a sewing coefficient, we use a
consequence of horizontality. Consider a linear relation with
constant coefficients among the values of matched blocks on
fixed state tensors. If it holds on all smooth pointed curves
in all local coordinates, it persists when we apply the same
mode $L(-k)$, $k\ge1$, at the same mark in every term.
To see this, we glue the marked disc back to its fixed
exterior along an annulus by
\[
                     w=(z^k-kt)^{1/k},
\]
choosing the branch near $z$ for small $t$. Holding $w$ fixed on
the exterior gives the lift $\partial_t+z^{1-k}\partial_z$ on
the disc. When we differentiate the identity with the states
fixed in their coordinates, the formula for $D_y$ inserts
$T(z^{1-k})=L(-k)$. By horizontality of $\Phi$, the scalar term
is common to both sides and multiplies a difference that
vanishes. Repeating the variation gives arbitrary descendants,
even at vacuum marks. The argument applies to sums over
contracted states and to products of blocks, where we can vary
either component.

Suppose a test kills the paired tensors on all smoothed curves.
It then kills the coefficient of each $q^d$ for every choice of
normalization and coordinates. To isolate the contraction on
weight-$d$ primaries, we group the states of weight $d$ by the
weight $h\le d$ of the primaries from which they descend. In
each family the form factors as the primary form times the Gram
matrix of the Virasoro words of level $d-h$, whose negative
indices sum in absolute value to $d-h$. This factorization
follows by commuting the positive modes through to the
primaries.

In the inverse form the term with $h=d$ gives the desired
primary contraction. Each term with $h<d$ is obtained from a
lower primary contraction by applying fixed descendant words at
the two branches, with coefficients from the common inverse
Virasoro Gram matrices. By induction on $d$ the test kills the
lower contractions and hence, by the variation above, all their
descendant terms. It must therefore kill the term with $h=d$ as
well. By duality, each primary contraction belongs to the paired
span.

An edge between components adds their genera, whereas a
self-join adds one handle. This accounts for the cycle rank in
the genus bound. A vacuum edge realizes a disconnected product.

It remains to justify the decomposition used above, which
requires nonsingular Virasoro Gram matrices at every level.
Since these matrices depend only on the central charge and
highest weight, we can check nonsingularity in the positive Fock
space of $24$ real bosons with momentum
$(\sqrt{2h},0,\ldots,0)$. On polynomials in $x_k^j$ for $k>0$,
$1\le j\le24$, the operators are $a^j_{-k}=x_k^j$,
$a^j_k=k\partial/\partial x_k^j$ and
$a^j_0=\delta_{j1}\sqrt{2h}$. We choose the form for which the
monomials are orthogonal, $1$ has norm one and $a^j_{-k}$ is
adjoint to $a^j_k$. The Virasoro modes are
\[
 L(n)=\tfrac12\sum_{j=1}^{24}\sum_{r\in\mathbb Z}
                  {:}a^j_{n-r}a^j_r{:},
\]
where the colons place operators with negative indices to the
left. The commutator $[L(m),a^j_r]=-r a^j_{m+r}$ implies that
$[L(m),L(n)]-(m-n)L(m+n)$ commutes with all multiplications and
derivatives and hence is scalar. Giving $x_k^j$ degree $k$ shows
that the scalar vanishes unless $m+n=0$. For $m=-n>0$ evaluation
on $1$ gives $12\sum_{r=1}^{m-1}r(m-r)=2(m^3-m)$. Thus $1$ is a
highest weight vector of weight $h$ at central charge $24$, with
$L(n)$ adjoint to $L(-n)$.

A different grading separates the ordered Virasoro words. We
assign degree one to $x_k^1$ and degree two to $x_k^j$ for
$j>1$. The creation-annihilation terms preserve this degree.
Thus the leading terms of $L(-1)$ and $L(-n)$ for $n\ge2$
multiply by $\sqrt{2h}\,x_1^1$ and
$\tfrac12\sum_{j>1,\,0<k<n}x_k^j x_{n-k}^j$, respectively. For
the vacuum we omit $L(-1)$. To see that the multipliers are
algebraically independent, it suffices to retain only $j=2$
among the transverse coordinates. The first quadratic is
$(x_1^2)^2/2$, and each subsequent quadratic introduces
$x_{n-1}^2$ with coefficient $x_1^2$. The ordered words are
therefore independent, so positivity in this model gives the
required nonsingularity.

Returning to either VOA, we argue by induction on weight.
Descendants of lower primaries span a nondegenerate subspace.
Since $L(-k)^t=L(k)$ and the lower weights have already been
decomposed, its orthogonal complement consists precisely of the
primaries. This proves the claimed decomposition. By recursively
subtracting the projections onto lower families using their
inverse Gram matrices, we obtain a universal polynomial in
Virasoro modes for the primary projection at each weight.

\subsection{Collisions}\label{geo:poles}

We now let the marks move on a fixed smooth curve $C$. In the
source of the state map, a primary of weight $b$ at mark $i$
transforms by the inverse $b$th power of the cotangent line
$\psi_i$. Since the test is linear in the matched block frames,
its value is a regular section of
$\lambda^{12}\bigotimes_i\psi_i^{b_i}$ on the compactified
pointed stack. Properness makes this section algebraic. On
$C^n$, however, it can have poles along the diagonals. Indeed,
after adding auxiliary vacuum marks for stability if necessary,
the collision of $z=0$ and $z=t$ produces a rational tail with
coordinate $x=z/t$. Regularity on the tail permits a pole in the
original coordinates because $dx=t^{-1}dz$ along each smooth
fiber.

In a common coordinate chart, the modes give the Laurent
expansion in the difference of the two coordinates
\cite[Thms.~7.1 and~8.2(2)]{guiprop}. For input states $u,v$ the
coefficient of the power $-j-1$ replaces them by $u_{(j)}v$,
lowering the total weight by $j+1$ for $j\ge0$. We measure the
order with the remaining marks kept apart. Order at least $a$
means that the coefficients of all powers below $a$ vanish. Thus
at a pole of order $j>0$ the leading polar coefficient is the
coefficient of the power $-j$.

Primary contractions allow us to rule out the first terms of
this expansion. A \emph{sphere splitting} joins a slot of weight
$t$ to a three-point sphere along the entire primary space at
that slot, replacing it by two slots of weights $a,b$.
Equivalently, a sphere splitting applies the transpose of the
following map on primary inputs $u,v$ of weights $a,b$
\[
                (u,v)\longmapsto\pi_t u_{(a+b-1-t)}v,
\]
where $\pi_t$ denotes primary projection and $t=0$ allows the
vacuum. If a test kills all such splittings through weight $t$,
its order on the diagonal is at least $t+1-a-b$. Indeed, the
coefficient of the power $d-a-b$ uses states of weight $d$,
whose primary families have weights at most $d$. When we pair
with a descendant, commuting the positive Virasoro modes through
to $u,v$ reduces the pairing to a primary coupling. The common
inverse Gram matrices recover the descendant components, so the
identities of \S\ref{geo:sew} give vanishing for every $d\le t$.
For two weight-two marks the bound is $t-3$. Thus a test that
kills splittings through weight two has at most a simple pole.
If it kills splittings through weight four, it vanishes on the
diagonal.

Suppose a test is first nonzero in genus $g$. As long as a pole
remains, we extract its leading polar coefficient. Each
extraction preserves nonvanishing and removes one mark, so the
process ends with a regular remainder, free of poles on all
diagonals.

The leading coefficient at a pole of order $j$ between marks
of weights $b,b'$ is a differential of weight $b+b'-j$ at the
merged mark. Under $w=f(z)$ the leading term of $w_1-w_2$ is
$f'(z_2)(z_1-z_2)$, whose inverse $j$th power cancels $j$ of
the $b+b'$ factors of $f'$ from the differentials. Equivalently,
the conormal line of the diagonal is the cotangent line. This
transformation law holds for the scalar coefficient even if
the mode state is a descendant. The mode formula excludes
negative weights and weight one, so after removing vacua by
propagation the remaining weights $b_i$ are at least two.

For $g\ge2$ we work over the locus consisting of smooth curves
and integral curves with one node, where integral means reduced
and irreducible. The latter curves form the nonseparating
divisor $\delta_0$. The bundle $E_b=\pi_*\omega_\pi^b$ has fiber
$H^0(C,\omega_C^b)$, the space of regular $b$-differentials. We
write $E=E_1$ and $\lambda=\det E$. We claim that the regular
remainder gives a section of
\begin{equation}\label{geo:bundle}
 \lambda^{12}(-2\delta_0)\otimes\bigotimes_i E_{b_i},
 \qquad b_i\ge2,\quad h=\sum b_i.
\end{equation}
Here $h$ is the weight left after all extractions. The section
is rational since we can take Laurent coefficients in algebraic
parameters. Once there are no diagonal poles, Hartogs extension
across intersections of diagonals gives regularity on the whole
product of the remaining copies of $C$. A differential of weight
$b_i$ in each variable $i$ then belongs to $\bigotimes_i
H^0(C,\omega_C^{b_i})$.

To check the twist along $\delta_0$, it suffices to evaluate
at tuples of distinct smooth points. Even on a nodal fiber
these evaluations span the dual of the tensor product, since
a section vanishing on all such tuples vanishes on a dense
open set. The bundles $E_b$ have constant ranks by duality,
so a basis of such evaluations extends locally.

Away from the node we can extract Laurent coefficients on fixed
small circles, term by term in the locally uniformly convergent
sewing series. In each evaluation the constant term in $q$
inserts two vacua on the normalization of genus $g-1$. The test
vanishes there, and extracting Laurent coefficients preserves
this identity. The linear term also vanishes since there are no
states of weight one. Every coordinate of the tensor is
therefore divisible by $q^2$, as required by the twist
$-2\delta_0$ in \eqref{geo:bundle}. This completes the proof of
Lemma~\ref{geo:principle}.

A lower bound $h_0$ for the weight of a nonzero regular
remainder also controls intermediate extractions. Starting
at weight $w$, the sum of the pole orders can never exceed
$w-h_0$, since each pole of order $j$ removes $j$ units of
weight and we can always continue to a regular remainder.

In \S\ref{new:nine} we apply this bound to a selected set of
weight-two marks, which we call \emph{ordinary}. We say that
these marks have \emph{mutual zeros} if the test vanishes on
every diagonal between two of them. Each extraction can then
involve at most one untouched ordinary mark. The zeros between
the others persist because their coordinate differences involve
neither of the two labels used in the extraction.

\subsection{Curves on surfaces}\label{geo:low}

To bound $h$ from below, we vary the curve on a surface while
keeping the marked points fixed. The double zero at each general
singular member of the family imposes a lower bound on the
degree of the evaluated section. For $h\le20$ we obtain the
following necessary conditions for a nonzero section of
\eqref{geo:bundle}
\begin{equation}\label{geo:thresholds}
\begin{array}{c|ccccc}
 g&2&3&4&5&6\\ \hline
 h\ \text{at least}&16&18&20&20&22 .
\end{array}
\end{equation}
In particular, the bound excludes genus six in this weight
range. In genus three we will also need to understand the case
of equality. For genera seven through nine a single family may
have too few parameters to fix all the points, so we will vary
the choice of points to keep fixed.

On a smooth projective surface $S$ the complete linear system
$|D|$ of a divisor $D$ parametrizes nonzero sections of
$\mathcal O_S(D)$ up to scale. For the very ample systems
$|D|=\PP^N$ in the following table, we measure degrees on a
general line in $|D|$, called a pencil. We write $\Delta$ for
the discriminant of singular members. The last row gives the
degree still needed to account for the double zeros along
$\Delta$ after subtracting the contribution of $\lambda^{12}$.

We write $K_S$ for the canonical divisor and $H$ for the class
of a line in the plane. On $Q=\PP^1\times\PP^1$ we give the
bidegree with respect to the two factors. On a del Pezzo surface
$S_d$ the divisor $-K_S$ is ample and $K_S^2=d$. A K3 surface
has trivial canonical bundle and $H^1(\mathcal O_S)=0$. We take
a primitive polarization $L$ on it, an ample class indivisible
in the Picard group, with $L^2=2g-2$.
\[
\begin{array}{c|cccccc}
 g&2&3&4&5&6&7,8,9\\ \hline
 S&Q&\PP^2&Q&S_4&S_5&\mathrm{K3}\\
 D&(2,3)&4H&(3,3)&-2K_S&-2K_S&L\\
 N&11&14&15&12&15&g\\
 \deg\Delta&20&27&34&40&47&6g+18\\
 a=2\deg\Delta-12\deg\lambda&16&18&20&20&22&24
\end{array}
\]
\paragraph{\emph{Why these families suffice}}
As we vary the surface and the curve, the smooth members in each
column dominate the moduli space of curves of the given genus.
Our calculation therefore applies to a general curve. To prove
dominance, let $C\in|D|$ be smooth and set $M=K_S+D$. Writing
$T_S$ for the tangent bundle and $\Omega_S^1$ for its dual, we
have in every column
\[
       H^2(T_S(-C))^\vee=H^0(\Omega^1_S(M))=0 .
\]
On the plane this follows from the Euler sequence and on $Q$
from the two factors. On the del Pezzo surfaces
$\Omega^1_S(-K_S)=T_S$ has no sections because the points blown
up in the plane include a projective frame. For a general
primitively polarized K3 surface, the vanishing is Mukai's
theorem in the form given in \cite[Prop.~3.10(i)]{geofkps}.

To relate this vanishing to deformations of $C$, we use the
restriction sequence for the sheaf $T_S(-\log C)$ of vector
fields tangent to $C$,
\[
   0\longrightarrow T_S(-C)\longrightarrow T_S(-\log C)
           \longrightarrow T_C\longrightarrow0 .
\]
The first and second cohomology groups of the middle sheaf give
the tangent and obstruction spaces for the smooth pair $(S,C)$.
Restriction induces the differential of the map to the moduli
space of curves \cite[Prop.~2.4]{geofkps}. Since $H^2(T_C)=0$,
the vanishing above shows that deformations of the pair are
unobstructed and the differential is surjective. Rigidity of the
plane and quadric, openness of ampleness and the vanishing of
$H^1(\mathcal O_S)$ ensure that nearby pairs remain of the
indicated type.

For K3 surfaces we start with a general globally generated
primitive polarization and a smooth member as in
\cite[\S3]{geofkps}. Once $C$ is general in moduli, we can show
that the ample line bundle $L$ is very ample by proving that its
section ring is generated in degree one. Max Noether's theorem
gives degree-one generators of the canonical ring of the
nonhyperelliptic curve $C$, and $H^1(\mathcal O_S)=0$ lets us
lift them to $S$. Given a section of a power of $L$, we subtract
a polynomial in the lifts with the same restriction to $C$. The
difference is divisible by the equation of $C$, reducing the
degree by one.

\paragraph{\emph{Degrees on the parameter space}}
A member of $|D|$ is singular at a specified point if its
equation and first derivatives vanish there. Very ampleness
makes these three linear conditions independent, so the
incidence variety of points and members singular there is a
projective bundle over $S$. Its image $\Delta$ is therefore
irreducible.

We compute its degree on a general Lefschetz pencil, whose
members share $D^2$ distinct base points and whose singular
fibers each have one ordinary node. Blowing up the base points
increases the topological Euler characteristic $e(S)$ by $D^2$
and gives a fibration over $\PP^1$. Each nodal fiber contributes
one more than a smooth fiber to the Euler characteristic, so
\[
 e(S)+D^2=2(2-2g)+\deg\Delta,\qquad
 \deg\Delta=e(S)+D^2+4g-4.
\]
Here $e(S)=4,3,12-d,24$ for $Q,\PP^2,S_d$ and K3 respectively.
The general singular member is integral. At a separating node
the residue theorem on each component would force the residues
to vanish, making the node a base point of the dualizing sheaf.
This is impossible since $M$ is globally generated.

We calculate the Hodge contribution by adjunction on the
universal curve over $|D|$. The relative dualizing line is the
restriction of $M\boxtimes\mathcal O(1)$ from $S\times|D|$. Here
we use a divisor also to denote its line bundle, and $\boxtimes$
denotes the tensor product of the two pullbacks. Restricting the
$b$th power and pushing down to $|D|$ gives
\[
  0\longrightarrow H^0(bM-D)\otimes\mathcal O(b-1)
  \longrightarrow H^0(bM)\otimes\mathcal O(b)\longrightarrow E_b
  \longrightarrow H^1(bM-D)\otimes\mathcal O(b-1)\longrightarrow0 ,
\]
since $bM-K_S=(b-1)M+D$ is ample and Kodaira vanishing gives
$H^1(bM)=0$. The first map is injective on every fiber, so
the sequence gives bundles over the entire system. For $b=1$
we have $H^1(K_S)=0$ and obtain
$\deg\lambda=h^0(M)=g+h^0(K_S)$.

At a general point of $\Delta$ the section vanishes to order at
least two. Dividing by the square of the discriminant equation
replaces the line factor $\mathcal O(12\deg\lambda)$ by
$\mathcal O(-a)$. Since the remaining exceptional set has
codimension at least two, the quotient extends to a section on
all of $|D|$ by Hartogs.

On the linear subsystem through fixed marked points on $S$,
possibly repeated, relative adjunction places each evaluation of
weight $b$ in $\mathcal O(b)$ tensored with a fixed line. The
evaluated quotient therefore has degree $h-a$. Since $h\le20$
and each weight is at least two, we prescribe at most ten
points, each imposing at most one linear condition. For $g\le6$
we have $N>10$, so this subsystem has positive dimension.
Sections of $\mathcal O(h-a)$ on it vanish for $h<a$ and are
constant at equality, proving \eqref{geo:thresholds}. In genus
three we may even leave the positions of the quadratic
differentials free, since $2M-D=-2H$ gives
$E_2=H^0(2M)\otimes\mathcal O(2)$.

\paragraph{\emph{K3 pencils}}\label{geo:pencil}
In genera seven through nine the dimension of $|L|$ is $g$, so
prescribing $g-1$ general points leaves only a pencil. We will
show that the degree argument still gives vanishing when we
leave up to two weight-two marks, or quadratic marks, free.
Varying the pencil will then allow us to treat the remaining
marks.

On a general member $C$, a choice of $g-1$ general points
determines up to scale a canonical form $\alpha\in H^0(C,K_C)$
vanishing at those points. A nonzero form has only finitely many
zeros, so a dimension count shows that the resulting form is
general. In particular its zero divisor $B=(\alpha)$ is reduced.
By adjunction $L|_C=K_C$, so a lift of $\alpha$ to $S$ and the
equation of $C$ span a pencil with base locus $B$.

To separate the contribution of the free marks, we remove the
twist from adjunction and write $Q_b=E_b(-b)$, $Q_0=\mathcal O$,
where $(-b)$ denotes tensoring with $\mathcal O_{\PP^1}(-b)$.
These bundles are the direct images of $bL$ on the universal
curve. Modulo the equation of the varying member, the two
generators of the pencil give a line $\mathcal O(1)\subset Q_1$.
Its local generator, which we call the pencil form, has divisor
$B$ on each fiber. Multiplication by this form and evaluation on
$B$ give the successive maps in the sequence
\[
   0\longrightarrow Q_{b-1}(1)\longrightarrow Q_b
          \longrightarrow H^0(B,bL|_B)\otimes\mathcal O
                 \qquad(b=1,2),
\]
which is exact at the first two terms. For $0\le b_i\le2$ it
follows that a section of $(\bigotimes Q_{b_i})(-d)$ vanishes if
$d>\sum b_i$ and at equality is a multiple of the tensor product
of the corresponding powers of the pencil form. We prove this by
induction on $\sum b_i$, starting with constants. When $d\ge\sum
b_i$, evaluating a slot of positive weight on $B$ leaves a
strict inequality for the remaining slots, so the evaluation
vanishes by induction. Exactness then allows us to divide that
slot by the pencil form, reducing both $b_i$ and $d$ by one.

We now prove vanishing for $h\le20$ by induction on the number
$n$ of positions. If $n<g$, we add auxiliary points to bring the
total to $g-1$, so that all marks lie in the base locus of a
pencil. The evaluated quotient vanishes because its degree is
$h-24<0$. For $n\ge g$, restriction to a diagonal where two
positions coincide multiplies the corresponding differentials
and adds their weights. This preserves $h$ while removing one
position, so induction gives vanishing on every such diagonal.

We evaluate some slots at base points, allowing repetitions.
Each slot of weight $b$ contributes a twist $\mathcal O(b)$,
even when left free, since $E_b=Q_b(b)$. The free factors thus
give a section of the type considered above with $d=24-h\ge4$.
If we leave only one or two quadratic marks free, their total
weight is at most four. A nonzero section is possible only at
equality, in which case it is a multiple of the tensor product
of two squares of the pencil form. Its restriction to the
diagonal is the same multiple of the fourth power of the form.
Vanishing on the diagonal therefore rules out this case as well.

To use this vanishing, we need enough quadratic marks to vary
the choice of free positions. Set $r=n-g$, so $0\le r\le3$. If
$k$ positions are quadratic, then $20\ge h\ge2k+3(n-k)$ gives
$k\ge3n-20\ge3r+1$. We may thus leave $r$ quadratic marks free
and fix the other $g$ positions at general points, with at least
$2r+1$ quadratic marks among them. We now use $D$ for the sum of
these $g$ points on $C$ and each label also for the
corresponding point.

For each fixed quadratic mark $i$, we temporarily free $i$ and
take the pencil through $D-i$ with base divisor
$B_i=(\alpha_i)$. If $r\le1$, at most two quadratic marks are
now free, so the vanishing just proved applies. Otherwise,
evaluating any $r-1$ of the extra quadratic marks on $B_i$
leaves only $i$ and one other quadratic mark free. The resulting
tensor therefore vanishes, and it still vanishes when we restore
$i$ to its prescribed point.

By the diagonal zeros, each free factor vanishes at $i$. Within
$H^0(2K_C-i)$ the kernel of evaluation on $B_i$ is $L_i=\alpha_i
H^0(K_C-i)$, as we see by dividing by $\alpha_i$. Evaluation is
injective on any complement of $L_i$. Since evaluating any $r-1$
slots on $B_i$ gives zero, all coefficients with those slots in
the complement must vanish. The tensor thus lies in the sum of
the subspaces with at least two factors in $L_i$, without any
assumption of symmetry.

To combine these conditions for different $i$, we first show
that any $g-1$ zeros of a general canonical divisor impose
independent conditions on canonical forms. At least one such
subset is independent, since only one hyperplane contains the
entire divisor. To pass to all subsets, consider a general
pencil of canonical hyperplanes. By the Lefschetz pencil theorem
the resulting map from $C$ to $\PP^1$ is a connected, simply
branched cover. Continuation around loops permutes the zeros,
giving a transitive group generated by transpositions and hence
the full symmetric group. The finite cover of the space of
reduced canonical divisors parametrizing subsets of size $g-1$
is therefore irreducible. The dependent subsets form a proper
closed locus whose image under this finite map is also proper.

An additional common zero of $\alpha_i,\alpha_j$ beyond $D-i-j$
would give $g-1$ zeros of $\alpha_i$ at which two independent
canonical forms vanish. Thus the common part of $B_i$ and $B_j$
is exactly $D-i-j$. Dividing a differential in $L_i\cap L_j$ by
$\alpha_i\alpha_j$ gives a function with poles bounded by
$D-i-j$. Since $h^0(D-i-j)=1$ for these general points, we
obtain $L_i\cap L_j=\C\alpha_i\alpha_j$.

In the quotient by this line, the images of $L_i$ and $L_j$ have
zero intersection. We extend bases of both images to a basis of
the quotient. Any basis tensor occurring with nonzero
coefficient would need two factors in each image, which is
impossible since $r<4$. The original tensor must therefore lie
in the sum of the subspaces with at least one factor on the
common line.

For fixed $i$ there are at least $r+1$ choices of $j$. The forms
$\alpha_j$ are dual up to scale to the evaluations on $D$, so
the corresponding products $\alpha_i\alpha_j$ are independent.
In a basis extending $r+1$ of these products, every basis tensor
with nonzero coefficient would have to contain all of them in
only $r$ slots. This contradiction proves vanishing in genera
seven through nine.

\subsection{Contractions}\label{geo:trace}

To prove Proposition~\ref{geo:bounds}, suppose the paired span
grows in genus $g\ge2$. By duality, some test vanishes through
genus $g-1$ and is nonzero in genus $g$. Successively taking
leading poles gives a nonzero section of \eqref{geo:bundle} of
weight at most the starting weight. For a starting weight of
eighteen, for instance, \eqref{geo:thresholds} excludes growth
in genera four through six, and the K3 argument excludes it in
genera seven through nine. The span is therefore constant over
the range $3$--$9$ for that weight. The same comparison gives
the other columns.

We use the term \emph{tensor of the table} for an element of any
of the paired spans through genus nine in
Proposition~\ref{geo:bounds}. A genus-$\le g$ representative is
an expression for such a tensor as a linear combination of pairs
from genera at most $g$. The table lets us start with a
representative of genus at most five. Since a self-contraction
adds at most one handle and decreases the weight, we can use the
table again after each such step.

For weight-two marks we write $C_s=\B_{9,s}$ for $0\le s\le10$,
so $C_{10}=T$. When there are no marks, the common series in
matched frames gives equality of the vacuum sections in genus
one. Applying the genus bounds to the empty list extends this
equality through genus nine, giving $C_0=\C(1,1)$. Contracting
all the slots of a pair in $T$ therefore gives equal scalars,
completing the proof of Proposition~\ref{geo:bounds}.

When we join two tensors, their combined weight may initially
exceed twenty. For example, two nine-letter tensors of weight
eighteen each have representatives of genus at most three.
Joining four pairs of weight-two slots leaves weight twenty in
genus at most $3+3+3=9$, so we can choose a representative of
genus at most five for the next operation. The following lemma
gives the general rule.

\begin{lemma}\label{lem:closure}
Suppose two tensors of the table have combined weight at most
$36$ and representatives with genus sum at most six. Then any
contractions with output weight at most $20$ give a tensor
of the table. The input bounds hold in particular if both
weights are at most $18$, or one is at most $15$.
\end{lemma}
\begin{proof}
If the two inputs remain disconnected, we perform their
self-contractions separately. The table then gives
representatives whose genera sum to at most six, so a vacuum
join gives the product. Otherwise, we begin with one of the
prescribed joins between the inputs. Each join removes two slots
of weight at least two, so at most four joins suffice to bring
the weight down to twenty or less. The first connects the
components, and only the next three can add handles. We thus
reach the range of the table in genus at most $6+3=9$, after
which only self-contractions remain.
\end{proof}

Two pairs in $C_s$ with $s\le9$ each have weight at most
eighteen. Contracting all corresponding slots gives an element
of $C_0$, so the Gram pairings agree in the two theories. By
reducing the genus at each step, we obtain the same agreement
for any closed network admitting such a sequence of operations.
Nondegeneracy of the pairing requires a separate argument. For
up to six letters we can settle this question by comparing the
dimension of the paired space with the number of independent
invariants in Moonshine.

\section{Counting correlations and identifying the pair spaces}\label{sm:small}

For correlations of at most six weight-two primaries,
Proposition~\ref{geo:bounds} reduces the comparison to the
sphere and the torus. We use the pole bounds on these curves
to show that the dimension of the paired span is at most
that of the space of Monster invariants on the reference side.
In \S\ref{sec:harmonics} we shall attain this bound by
generating all these invariants from the metric and the product.

The first step is to contract two copies of the product tensor
along one letter. We show that the resulting operator on pairs
has six distinct eigenvalues in both VOAs. Its spectral
projections separate the six summands of the pair space.
The same calculation lets us test the weight-six equation
$s(e)=0$ of \S\ref{sec:recognition} using just three letters.

\paragraph{\emph{Representations on the reference}}
The bundles $E_b$ of \S\ref{geo:comparison} no longer occur.
From now on $E_j$ denotes the irreducible representation in
row $j$ of the ordinary Monster character table \cite{ctbl},
with character $\chi_j$ and dimension $d_j$. We use the row
order of \texttt{ctomonst.tbl} in version 1.3.11 of the table
library and suppress $\natural$ when working on Moonshine.
On Moonshine we have $P=E_2$. Indeed, since $\tau_{x_s}=s$,
the orbit of $x_s$ contains more than one point. The least
degree of a nontrivial representation is $196883$, which
already accounts for the whole dimension of $P$.

For a Monster module $Y$ of character $\chi_Y$, the multiplicity
of row $j$ in $Y$ is
\[
 [j:Y]=\dim\Hom_{\M}(E_j,Y)
       =\sum_{[a]}\frac{\overline{\chi_j(a)}\,\chi_Y(a)}
                             {|C_{\M}(a)|},
\]
where $[a]$ runs over conjugacy classes and $C_{\M}(a)$ is the
centralizer of $a$. For symmetric and exterior powers we
compute $\chi_Y$ using Newton's identities and the power
maps $[a]\mapsto[a^k]$.

In lists and tensor products we often abbreviate $E_j$ to $j$
and denote tensor products by juxtaposition, as in $7P=E_7\otimes P$.
We call a row of $P^{\otimes r}$ \emph{new} at $r$ if it occurs
there for the first time and \emph{old} if it occurs in a
smaller power. We include the trivial module $P^{\otimes0}$.

The estimates below require a positive real form only on
the reference side. Every row occurring in $P^{\otimes r}$
for $r\le5$ admits a real orthogonal realization, since its
Frobenius--Schur indicator
$\sum_{[a]}\chi_j(a^2)/|C_\M(a)|$ equals one.
After rescaling the real form on $P^\natural$, the given
metric is positive on it. By Frobenius reciprocity and the
permutation character in \S\ref{sm:orbit}, $x_a$ spans the
unique line fixed by the centralizer of $a$. This line is
defined over $\mathbb R$, and $(x_a,x_a)=47/192>0$ then
forces $x_a$ itself to be real. The product $m$ is also real
by multiplicity one and the identity $m(x_a,x_a)=23x_a/12$.
For norm estimates we use the Hermitian extension of the
positive real form. For transposes and algebraic annihilators
we retain the original bilinear forms.

\paragraph{\emph{The tensors to be generated}}
Let $I_s=((P^\natural)^{\otimes s})^\M$ be the space of reference
invariants on $s$ letters. Every reference correlation tensor
lies in this space. On the sphere the Monster preserves the
vacuum and the vertex operations. Sewing preserves this
invariance because it contracts against the inverse form,
and continuation gives invariance on all smooth curves.

Choosing some letters as inputs lets us regard an invariant
tensor as an equivariant map. For example, the metric identifies
$a\otimes b$ with the map $c\mapsto (b,c)a$. In general,
contraction in $r$ input slots identifies $I_{r+s}$ with
$\Hom_{\M}(P^{\otimes r},P^{\otimes s})$.
A \emph{paired lift} of a reference tensor is an element of
the paired span whose reference component is the given tensor.
Such a lift need not be unique. Choosing the same input slots
in both components gives a \emph{paired map}. We compose
paired maps by contracting the common slots, subject to the
bounds of Lemma~\ref{lem:closure}.

The metric and the product have paired lifts given by the
sphere pairing and the three-point tensor $(m(a,b),c)$.
For $s\le9$ let $L_s\subset I_s$ be the complex span of the
reference tensors obtained from the metric and $m$ by
permutations and the operations of Lemma~\ref{lem:closure},
with at most nine positions at each step. Thus $L_s$ is
defined over the real form above. Performing the same operations
in both theories gives a paired lift of every tensor in $L_s$.
Writing $\pr^\natural$ for projection to the reference component,
we obtain
\[
            L_s\subseteq\pr^\natural\B_{9,s}\subseteq I_s .
\]
We shall prove $L_s=I_s$ for $s\le7$ by showing that the
orthogonal complement $Z_s=I_s\cap L_s^\perp$ vanishes.
For $s\le6$ the following dimension bound will then force
the lifts to be unique.

\subsection{Counting correlations with at most six inputs}\label{new:collisions}
\begin{proposition}\label{new:character}
For $0\le s\le6$ one has
\[
 \dim\B_{9,s}\le\dim I_s,\qquad
 (\dim I_s)_{s=0}^6=(1,0,1,1,6,26,196).
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{geo:bounds} the sphere and torus correlations
span $\B_{9,s}$. For $s>0$ we first remove the contributions
from sphere splittings through weight two. More precisely, we
take the quotient of $\B_{9,s}$ by the sum of the images of
$\B_{9,s-2}$ under insertion of the metric and of $\B_{9,s-1}$
under splitting a slot by $m^t$. We allow all choices of
positions and omit an operation if there are too few slots.
By \S\ref{geo:poles} a test on this quotient has at most
simple poles.

On the sphere the Vandermonde product $\prod_{i<j}(z_i-z_j)$
clears these poles. In each variable the quadratic differential
has degree $-4$ and the diagonal factors contribute $s-1$.
In homogeneous coordinates the result is therefore a binary
invariant of degree $s-5$ in each mark under the simultaneous
action of $\SL_2$. It vanishes for $1\le s<5$
and is constant for $s=5$. At $s=6$ it lies in the invariant
subspace of $(\C^2)^{\otimes6}$. Its dimension is
$\binom63-\binom62=5$, obtained by subtracting the weight-two
multiplicity from the weight-zero multiplicity for the
diagonal torus of $\SL_2$.

It remains to count the tests on the quotient that vanish
on the sphere. On a torus with periods $1,\tau$ we insert
the vacuum at the origin and divide by the modular discriminant
$\Delta$ of weight twelve. The result is elliptic in each
position and has modular weight equal to the total weight
of the marks. To see that it also vanishes at the cusp, we
sew zero to infinity in reciprocal coordinates with the marks
at $e^{2\pi i z_i}$.

The vacuum section is $\Delta(j-744)$ in the Hodge
normalization and $q(j-744)$ in the sewing frame, where
$q=e^{2\pi i\tau}$. Thus dividing by $\Delta$ in the first
frame amounts to dividing the raw sewing series by $q$, up
to a common nonzero constant. This comparison holds first
away from the zeros of the vacuum section and then everywhere
by holomorphy. The constant term of the raw series vanishes
by the sphere hypothesis and the linear term by $V_1=0$.
Dividing by $q$ therefore leaves a function that is $O(q)$
at the cusp, where $\Delta$ has a simple zero.

Taking the leading coefficient at a pole of order $j$
preserves the cusp condition by Cauchy's formula on a small
circle with the other marks kept apart. The affine change
of coordinate lowers the modular weight by $j$. Once all
poles have been removed, the result is constant in the
positions and hence a scalar cusp form.

Since $\Delta=q\prod_{k\ge1}(1-q^k)^{24}$ has no zeros in the
upper half-plane, division by $\Delta$ gives a holomorphic
modular form whose weight is lower by twelve. There are no nonzero
sections of negative weight because $\lambda^{12}$ has positive
degree, and the sections of weight zero are constant. Thus
the torus contributes nothing below weight twelve. At weight
twelve even a single pole would give a nonzero leading
coefficient of lower weight, so the torus contributes at
most one dimension.

Starting with the vacuum at $s=0$ and restoring the insertions
and splittings gives forests with distinctly labelled leaves.
Each edge carries the metric and each trivalent internal vertex
carries the symmetric three-point tensor. Starting with one
edge, we grow a tree by subdividing an edge to attach each
new leaf. This gives $(2s-5)!!$ trees on $s\ge2$ leaves.
Summing over set partitions without singletons gives
$1,0,1,1,6,25,175$ forests for $s=0,\ldots,6$. At five leaves
the component sizes $5,3+2$ give $15+10$ forests. At six,
the sizes $6,4+2,3+3,2+2+2$ give $105+45+10+15$.

The sphere allows one further tensor at five letters, which
can be split in $\binom62$ ways to give six letters. Adding
the five new sphere contributions and the one possible torus contribution
at six letters gives $175+15+5+1=196$. At each size the resulting
bound agrees with the dimension $[1:P^{\otimes s}]$, computed
as the class average of $\chi_2^s$.
\end{proof}

\subsection{A two-point calculation for the pair spaces}

On four letters the upper bound is six. We will attain it
by constructing six mutually orthogonal nonzero projections
on $P^{\otimes2}$ from the metric and the product. To distinguish
their images we study which primary weights occur in the
product of two fields in either VOA.

Let $U_h$ be the space of primaries of weight $h$. By the
descendant decomposition of \S\ref{geo:sew}, the form on $U_h$
is nondegenerate. We write $\pi_h$ for the orthogonal projection
of $V_h$ onto $U_h$. With $n=\dim P=196883$ we define
\[
 B_{h,r}:P\otimes V_{h-r}\longrightarrow U_h,\quad
 B_{h,r}(a,v)=\pi_h a_{(1-r)}v,\qquad
 b_h(a,b)=\pi_h a_{(3-h)}b\quad(a,b\in P).
\]
The map $b_h$ extracts the primary part of the coefficient
of $z^{h-4}$ in the operator product expansion (OPE) $Y(a,z)b$.
It is the restriction of $B_{h,h-2}$ to $P\otimes P$, so
in particular $b_2=m$. We extend the OPE linearly in
$a\otimes b$ and say that it has a double zero if the
coefficient of $z^k$ vanishes for every $k<2$.

In an orthonormal basis $(p_i)$ for the complex bilinear
form on $P$ write
\[
  g=\sum_i p_i\otimes p_i,\qquad m_{ijk}=(m(p_i,p_j),p_k),
  \qquad K=\sum_i L_{p_i}\otimes L_{p_i}.
\]
Here $g$ represents the inverse metric and $K$ is the operator
obtained by contracting two copies of the three-point tensor
on one letter. We write $F$ for the flip $a\otimes b\mapsto b\otimes a$.

For $v\in U_h$ the zero mode $v_{(h-1)}$ preserves weight.
Its compression to $P$, obtained by restricting to $P$ and
projecting orthogonally back to $P$, is represented by
$b_h^t v$ acting by contraction on the second leg. To see
this, we use skew symmetry in $(a,v_{(h-1)}b)$ to exchange
$v$ and $b$, take the adjoint and then exchange $b$ and $a$.
The two signs $(-1)^h$ cancel, and translation terms pair to
zero against primaries. The same skew symmetry gives
$b_h F=(-1)^h b_h$.

\paragraph{\emph{The common scalar}}
To compare the operators $b_h b_h^t$ in the two VOAs we
return to the cusp bound. It implies that for $0\le j\le11$
the states $\lambda_j=\sum_i(p_i)_{(3-j)}p_i$ are universal
vacuum descendants, that is, the same linear combinations
of Virasoro descendants of $\mathbf1$ in both theories.

Indeed, for $0<j\le11$ the compression formula identifies the
pairing of $\lambda_j$ with a primary of weight $j$ with the
trace of its zero mode on $P$. By the Ward identities the
conformal line $\C\omega$ contributes zero to the trace on
$V_2$. Up to a nonzero coordinate factor, this full trace is
the coefficient of $q^2$ in the sewing series for the torus
one-point function in reciprocal coordinates, before division
by $\Delta$. After division the function is a scalar cusp
form of weight $j\le11$ by \S\ref{new:collisions}, so it
vanishes. Thus $\lambda_j$ has no primary component.

Set $\lambda_i=0$ for $i<0$. Starting from $\lambda_0=n\mathbf1$,
we recover the descendant components of $\lambda_j$ inductively
from the relations $L(k)\lambda_j=(k+j-2)\lambda_{j-k}$ for $k>0$
and the nondegenerate forms on the descendant spaces.
In particular $b_jg=0$ for $2\le j\le6$.

To apply this description of $\lambda_j$, we bring two
insertions together. For $3\le s,t\le6$, also allowing $s=2$
when $t>s$, we consider
\[
 D_{ts}(z)=\sum_i\pi_tY(p_i,z)Y(p_i,1)|_{U_s}.
\]
When $s=t$ we take the pair of operators modulo the line
$\C(I_{U_s},I_{U_s^\natural})$. Vanishing in this quotient
means that the operators in the two theories are scalar
multiples of the identity with the same scalar. For $s\ne t$
we keep the operators themselves.

In either case $D_{ts}$ has a zero of order at least eight
at $1$. The coefficient of $(z-1)^{j-4}$ in the collision is
$\pi_tY(\lambda_j,1)|_{U_s}$. For $0\le j\le11$ this is the
action of a universal vacuum descendant between primary spaces.
Commuting positive Virasoro modes to the right and negative
modes to the left leaves only scalars and powers of $L(0)$
between primaries. The coefficient therefore vanishes for
$s\ne t$ and is the same scalar times the identity in both
theories for $s=t$. The first power that can survive is
$12-4=8$.

We now compare this order of vanishing with the growth at
zero and infinity. An intermediate state of weight $d$
contributes the exponent $d-s-2$ at zero and $t-d-2$ at
infinity. The vacuum cannot couple to both ends, since at least
one has weight greater than two. As $V_1=0$, the pole order
at zero is at most $s$. Exchange and scaling give
$D_{ts}(z)=z^{t-s-4}D_{ts}(1/z)$, so $z^sD_{ts}(z)$ is a
polynomial of degree at most $s+t-4$. Its zero at $1$ forces
it to vanish identically unless $s=t=6$.

For distinct weights, the term at infinity with intermediate
weight two now gives
\[
 b_t b_s^t=0\qquad(2\le s<t\le6),
\]
since the conformal line has zero coupling to the primaries
in $P$ and $U_t$ for $t>2$.

For $s=t=h$ the coefficient of $z^r$, $r\ge0$, in $z^2D_{hh}$
at infinity is represented by $B_{h,r}B_{h,r}^t$, since the
transpose has components $(p_i)_{(1+r)}$. For $h=3,4$ the
choice $r=h-2$ again leaves no contribution from the conformal
line, so $b_h b_h^t$ is scalar with the same value in both
theories. For $h=6$ the polynomial $z^6D_{66}$ is a constant
vector times $(z-1)^8$. Comparing its two highest coefficients
gives the following identity with a common scalar $\alpha$.
\begin{equation}\label{pair:two}
        B_{6,3} B_{6,3}^t+8 b_6 b_6^t=\alpha I .
\end{equation}

\begin{lemma}\label{sm:pair}
In both theories $P^{\otimes2}$ splits orthogonally into six
nondegenerate summands, called \emph{channels}. In column $j$
of the following table we give the eigenvalues of $F,K$ on
channel $j$, with orthogonal projection $\Pi_j$.
\[
\begin{array}{c|rrrrrr}
 j&1&2&3&4&5&6\\\hline
 F&1&1&-1&1&1&-1\\
 K&13858/3&899&845/3&155/3&-7/3&-1/3 .
\end{array}
\]
Write $\kappa_j$ for the last row and $\beta=13858/3$.
Channel $1$ is the metric line. For $2\le h\le6$,
$b_h=b_h\Pi_{j(h)}$ with $j(2),\ldots,j(6)=2,3,4,6,5$.
For $h=2,3,4$ one has $b_h b_h^t=\rho_h I$ and
$b_h^tb_h=\rho_h\Pi_{j(h)}$, with
$(\rho_2,\rho_3,\rho_4)=(\beta,564,54)$.
The OPE on channel $5$ has a double zero.
\end{lemma}
\begin{proof}
We compute the forms induced by the maps $b_h$ separately
on alternating and symmetric pairs. On weight two the zero
mode of $b_3(a,b)=a_{(0)}b-L(-1)(ab)/2$ is $[R_a,R_b]$.
Its matrix entry against $c\otimes d$ is $(ac,bd)-(ad,bc)$,
which gives $b_3^t b_3=2(K+I/3)$ on $\Lambda^2P$.

For symmetric pairs we need the terms of weights four and
six in the OPE. For $k=1,3$ we commute $a_{(k+2)}$ past
$c_{(-k)}$. Using $(a_{(0)}c)_{(2)}=[R_a,R_c]-R_{ac}$ gives
\[
 (a_{(-k)}b,c_{(-k)}d)=\delta_{k1}(a,d)(b,c)
 +\binom{k+2}3(a,c)(b,d)+(ab,cd)-(ad,bc)+(k+1)(ac,bd).
\]
At $k=1$ we can compute the Gram operator on symmetric
pairs both from the products on the right and from the
orthogonal decomposition at weight four. Equating the two
expressions gives
\[
 K+\tfrac73 I+\tfrac13 gg^t+m^tm
     =b_4^t b_4+\tfrac{76}{213}gg^t+\tfrac{49}{41}m^tm .
\]
On the right the primary part contributes $b_4^t b_4$ and
the $L(-1)U_3$ component vanishes by parity. To find the
vacuum descendant component we apply $L(4),L(2)^2$, which
give $(6,8)g^t$. For the descendants of $P$ we take the
primary parts after applying $L(2),L(1)^2$, obtaining
$(4,6)m$. Pairing with the inverse forms on the two
descendant spaces gives the coefficients
\[
 (6,8)\begin{pmatrix}120&72\\72&384\end{pmatrix}^{-1}
 \binom68=\tfrac{76}{213},\qquad
 (4,6)\begin{pmatrix}20&12\\12&40\end{pmatrix}^{-1}
 \binom46=\tfrac{49}{41}.
\]
Applying the Gram identity to $g$ gives $Kg=\beta g$.
Under the identification with matrices we have
$Kg=\sum_i L_{p_i}^2=mm^t$, so $mm^t=\beta I$.
Applying the identity to $m^t$ and using $b_4m^t=0$
then gives $Km^t=(8\beta/41-7/3)m^t=899m^t$.

The traces needed to determine $\rho_3,\rho_4$ are
$\Tr K=0$, since $mg=0$, and $\Tr(FK)=n\beta$.
The coefficients of $q^3$ and $q^4$ in
$q(j-744)\prod_{i\ge1}(1-q^i)$ give
$\dim U_3=21296876=d_3$ and $\dim U_4=842609326=d_4$.
Taking traces of the Gram identities on alternating and
symmetric pairs, respectively, now gives
\[
 \rho_3 d_3=-n\beta+(n^2-n)/3,\qquad
 \rho_4 d_4=n\beta/2-\beta-899n+\tfrac73\bigl(\tbinom{n+1}2-1-n\bigr).
\]
Since these scalars are nonzero, the images $\im b_h^t$ for
$h=2,3,4$ give orthogonal summands with the stated eigenvalues.
The same Gram identities determine the eigenvalues on the
remaining symmetric and alternating spaces, which we number
$5$ and $6$, respectively. The vanishing of $b_t b_s^t$ for
$s<t$, together with parity, then determines the supports
of $b_5$ and $b_6$.

In particular, all primary terms below weight six vanish on
channel $5$. The Ward identities imply that their descendants
vanish as well, giving the double zero. The weight-six
coefficient is itself primary, and the formula for $k=3$
gives $b_6^t b_6=4\Pi_5$ since $10+3(-7/3+1/3)=4$.
\end{proof}

Since the eigenvalues of $K$ are distinct, in either algebra
the six projections are given by
\[
          \Pi_j=\prod_{\substack{1\le k\le6\\ k\ne j}}
                       \frac{K-\kappa_k I}{\kappa_j-\kappa_k}.
\]
We call channels $1,2,3,4$ \emph{low} because they account for
the vacuum and the primary weights $2,3,4$. We call channels
$5,6$ \emph{high}. On $V$ these labels specify only eigenspaces
of $K$. On Moonshine the ordinary character table gives
\[
 \Sym^2 E_2=E_1\oplus E_2\oplus E_4\oplus E_5,\quad
 \Lambda^2 E_2=E_3\oplus E_6,\quad [5:E_2\otimes E_3]=0 .
\]
Comparing dimensions identifies channel $j$ with $E_j$ on
the reference side. In either VOA we write $U=U_3$, $A=U_4$
and regard these spaces as subspaces of $P^{\otimes2}$ via
$b_h^t$.

\paragraph{\emph{Testing a primary of weight six}}
The singular vector of \S\ref{sec:recognition} has weight six.
To test its vanishing in \S\ref{short:skew} using just three
letters from $P$, we need a spanning set for $U_6$ built
from three such letters. The exceptional case $s=t=6$ of
the two-point calculation suggests using $G=B_{6,3}$, which
takes one letter from $P$ and a state of weight three.

The map $J=I\otimes L(-1)/2$ embeds $P^{\otimes2}$ isometrically
in $P\otimes V_3$ since $L(1)L(-1)=4I$ on $P$. Commuting
translation past $p_{(-2)}$ before projecting gives $GJ=-b_6$.
On the reference side $G^tb_6$ takes values in $\im J$.
Indeed, $b_6$ is supported on row $5$, and in the decomposition
$V_3=L(-1)P\oplus U_3\oplus\C L(-3)\mathbf1$ only the first
summand contributes a copy of row $5$ after tensoring with $P$.
We can therefore insert the projection $JJ^t$ to obtain
\[
 G G^t b_6=GJJ^tG^tb_6=b_6b_6^tb_6=4b_6 .
\]
Applying \eqref{pair:two} to the image of $b_6$ gives
$\alpha=36$. Since this scalar is common and
$\im b_6\subset\im G$, the same equation shows that $G$ is onto in both theories.

It remains to express the weight-three input of $G$ in terms
of two letters. The states $a_{(0)}b$ for $a,b\in P$ span $V_3$.
Their alternating part gives $U_3$, while their symmetric
part $L(-1)(ab)/2$ spans $L(-1)V_2$ by $mg=0$ and
$mm^t=\beta I$. Applying $G$ now gives
\begin{equation}\label{low:span}
       U_6=\operatorname{span}\{\pi_6 p_{(-2)}a_{(0)}b:p,a,b\in P\}.
\end{equation}
We shall use this spanning result in \S\ref{short:skew}.
We now return to the six pair projections and ask what
they generate when the pairs share a letter. Until the
last step of Proposition~\ref{sm:seven} we work on the
reference side alone.

\section{Generating the invariant tensors on at most seven inputs}\label{sec:harmonics}

At six letters the upper bound in Proposition~\ref{new:character}
is $196$. To see why attaining this bound matters, group the
letters into two triples. Each invariant then represents a
Monster-equivariant operator on triples. If the metric and the
product generate all these invariants, we can apply any such
operator to three positions of a larger tensor within the
bounds on contractions. With one more letter the
same construction would give every equivariant map from four
letters to three.

We shall prove that $L_s=I_s$ for $s\le7$ by
ruling out nonzero tensors in $Z_s=I_s\cap L_s^\perp$.
The crucial question is how much a condition on one pair
tells us about a second pair sharing a letter with it.
On three letters we can answer this by computing the effect
of a single exchange. A spectral estimate extends the argument
to larger blocks, where it controls the relations among the
images of the pair projections.

\paragraph{\emph{Positions and copies}}
We number the positions in a tensor and write $12$ for
$\{1,2\}$ and $123$ for $\{1,2,3\}$. We use the same convention
for positions named by letters. Thus $F_{ab}$ exchanges
positions $a,b$, and $\Pi_i^{ab}$ acts by $\Pi_i$ on these
positions and by the identity on the others. We say that
a vector $v$ has pair $ab$ in channel $i$ if $\Pi_i^{ab}v=v$.

In tensor products we denote channels $3,4,5,6$ by
$U,A,B,C$, respectively. In particular, $B$ denotes the
fifth channel here. We return to $B=V_2$ in the recognition
argument. When two positions are specified we also use the
channel name for the projection, as in $U_{ab}=\Pi_3^{ab}$
and $A_{ab}=\Pi_4^{ab}$. With a weight as subscript, $U_h$
still denotes the space of primaries of weight $h$.

A \emph{cut} groups the letters into blocks. Within a block
of $r$ letters, row $j$ denotes the $E_j$-isotypic component,
the sum of all copies of $E_j$. It is canonically isomorphic to
\[
               E_j\otimes\Hom_{\M}(E_j,P^{\otimes r}).
\]
A line in the second factor, the \emph{multiplicity space},
specifies one copy of $E_j$. We say that a copy occurs
\emph{through} channel $i$ on the first pair if it lies in
$\im\Pi_i^{12}$. An equivariant map \emph{reaches} a copy
if its composition with the projection onto that copy is
nonzero and hence surjective by irreducibility.

Permutations commute with the Monster, so we can study them on
the multiplicity spaces. On triples the irreducible permutation
types are the trivial representation, the sign representation
and the standard plane $\{(a,b,c)\in\C^3:a+b+c=0\}$ with
coordinates permuted. Averaging over permutations projects
onto the trivial type, while weighting each permutation by
its sign projects onto the sign type. We call these operations
symmetrization and alternation, respectively.

The exchange $F_{23}$ can move a vector out of a specified
channel on $12$. Restricting to the channel and projecting
back gives the \emph{compression} of the exchange. If $E_j$
occurs once in $E_i\otimes P$, Schur's lemma makes this
compression a scalar on that copy. We denote it by $f_{ij}$.

\subsection{Controlling a sum of pair projections}
Among symmetric pairs, channel $5$ alone lies in the kernel of
every low projection. We call a tensor \emph{harmonic} if each
of its pairs belongs to this channel. Every transposition then
fixes the tensor, so it is symmetric. We write
\[
 H_r=\bigcap_{i<j}\im\Pi_5^{ij}\subset\Sym^rP\quad (r\ge2),
 \qquad H_1=P,\qquad W=H_4 .
\]
On symmetric pairs the complementary projection is
$\Pi_D=\Pi_1+\Pi_2+\Pi_4$, with image $D\subset\Sym^2P$.
For symmetric and alternating tensors we use the metric
induced from the tensor power, without dividing by a factorial.
For the norm and projection calculations we work on the positive
real form of the reference and then complexify.

For a triple whose first pair is in channel $5$, harmonicity
amounts to invariance under $F_{23}$. Indeed, both adjacent
exchanges then fix the triple, so symmetry carries the condition
on the first pair to the other two. To determine $H_3$ it
therefore suffices to find the rows for which $f_{5j}=1$.
The analogous calculation for channel $3$ will be useful for
alternating triples. As before, $d_j=\dim E_j$ and $n=d_2$.
The representation-theoretic computations in this section
use character inner products and linear systems of order at
most six, as detailed at the end of the paper.

\begin{lemma}\label{sm:angle}
We have $H_3=E_{14}$.
Compression of exchange $F_{23}$ to $E_4\otimes P$ on rows $9,10$
has values $13/54,-1/18$. On $E_3\otimes P$ the values on $7,8$
are $17/282,-1/282$.
\end{lemma}
\begin{proof}
We first determine how each row of $P^{\otimes3}$ splits
under permutations. Let $\iota_j,\sigma_j,\epsilon_j$ be the
multiplicities of the trivial, standard and sign types in the
multiplicity space of row $j$. The traces of the identity,
a transposition and a three-cycle are then
$\iota_j+2\sigma_j+\epsilon_j$, $\iota_j-\epsilon_j$ and
$\iota_j-\sigma_j+\epsilon_j$. We obtain these traces by
taking the inner products of $\chi_j$ with the three functions
\[
  \chi_2(g)^3,\qquad \chi_2(g)\chi_2(g^2),\qquad\chi_2(g^3),
\]
since each cycle contributes one trace. The first three lines
of the table below give the resulting multiplicities. Of the
omitted Monster rows, $1$ occurs once in the symmetric cube
and $12,13$ each occur once in the alternating cube.

To locate the copies through a specified first pair, we
compute the ordinary character products. We find
$E_4P=\bigoplus_{j=2}^{10}E_j$. The products $E_5P$ and
$E_3P$ are likewise multiplicity free, with blanks in the
corresponding lines of the table marking the rows that are
absent. We can therefore recover the scalars $f_{ij}$ from
traces of the exchange on these two products. For the required
projections Lemma~\ref{sm:pair} gives
\[
\begin{aligned}
   564\Pi_3&=(K+I/3)(I-F),\\
   108\Pi_5&=(\kappa_4 I-K)(I+F)
       +2(\beta-\kappa_4)\Pi_1+2(\kappa_2-\kappa_4)\Pi_2 .
\end{aligned}
\]
Here $\Pi_1=gg^t/n$ and $\Pi_2=m^tm/\beta$. These expressions
also determine the coefficients of the partial transposes
$\tau\Pi_i=\sum_k t_{ki}\Pi_k$. Indeed, the partial transpose
$\tau(X\otimes Y)=X\otimes Y^t$ interchanges $F$ with $gg^t$
and $KF$ with $m^tm$, while fixing $I$ and $K$.

For $a\in\M$ the trace of $a^{\otimes3}F_{23}\Pi_i^{12}$ can
now be computed either on the irreducible summands of $E_iP$
or by closing the two exchanged legs into a single cycle.
The two evaluations give
\[
 \sum_j f_{ij}\chi_j(a)=\Tr((a\otimes a^2)\Pi_i)=
 \begin{cases}
 d_i\chi_2(a)/n & a^2=1,\\
 \sum_k t_{ki}\chi_k(a)& a^3=1,
 \end{cases}
\]
where $j$ runs over the rows of $E_iP$. For $a^2=1$ we use
the partial trace of $\Pi_i$ over the second letter. It is
scalar by equivariance, and the full trace gives its value
$d_i/n$. For $a^3=1$ we use $a^2=a^t$ to move the transpose
to $\Pi_i$.

For $i=5$ we can determine four entries before solving these
equations. Across a cut separating one letter from the other
three, the invariant projector defines a nonzero equivariant
map $P\to E_iP$. Its columns $(\Pi_i)_{ab,lc}$, indexed by $l$,
span the unique copy of $P$ in $E_iP$. Their squared norms
sum to $d_i$. Pairing each column with the result of exchanging
$b,c$ and summing gives $\Tr(\Pi_i\,\tau(\Pi_i))=d_i t_{ii}$.
Taking the ratio gives $f_{52}=t_{55}$.

On a line through channel $5$ the triple symmetrizer has
compression $(1+2f_{5j})/3$ because $F_{12}$ fixes the line
pointwise. The multiplicities computed above force this value
to be zero on rows $8,15$ and one on row $14$.

There remain six unknowns for each channel. We order the
classes as $1A,2A,2B,3A,3B,3C$ and the unknown columns as
$4,5,6,7,9,10$ for $i=5$ and $2,3,4,6,7,8$ for $i=3$.
The determinants of the two systems are $5$ and $4$ modulo
seven, respectively. Thus the trace equations determine the
last two lines of the table uniquely.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrrrrrrrrrr}
j&2&3&4&5&6&7&8&9&10&14&15\\\hline
\iota_j &2&1&1&2&1&1&0&1&1&1&0\\
\sigma_j &2&1&2&1&2&1&2&1&1&0&1\\
\epsilon_j &0&1&0&0&1&1&1&0&0&0&0\\\hline
f_{5j}&\frac{4154497}{8435466}&&\frac{203}{1014}&\frac{262}{507}
 &\frac{1393}{3042}&-\frac16&-\frac12&\frac7{27}&\frac59&1&-\frac12\\
f_{3j}&\frac12&-\frac{34}{47}&\frac12&&-\frac{21}{94}
 &\frac{17}{282}&-\frac1{282}&&&&
\end{array}
\]
On rows $9,10$ only channels $4,5$ can occur on a symmetric
first pair. To find the entries for channel $4$, we use the
fact that the triple symmetrizer has rank one on each of these
multiplicity spaces. Taking its trace gives
$(1+2f_{4j})/3+(1+2f_{5j})/3=1$, which yields $f_{49}$
and $f_{4,10}$ as stated.

Finally, the table gives $f_{5j}=1$ only for $j=14$.
An orthogonal involution whose compression to a subspace is
the identity fixes that subspace pointwise. Thus among the
copies through channel $5$ only this one is fixed pointwise
by $F_{23}$, giving $H_3=E_{14}$.
\end{proof}

The exchange entries also determine how a unit vector on a
given line decomposes under permutations. We call the squared
norm of its orthogonal projection onto a summand its \emph{mass}
in that summand. Suppose channel $i$ gives a single line in
the multiplicity space of row $j$, and let $v$ be a unit
vector on this line with $F_{12}v=\varepsilon v$. Its mass
in the trivial type for $\varepsilon=1$, or in the sign type
for $\varepsilon=-1$, is
\[
                 (1+2\varepsilon f_{ij})/3 .
\]
Indeed, in the corresponding average the six permutations
pair off modulo $\langle F_{12}\rangle$, leaving $I,F_{13},F_{23}$
as representatives. The other one-dimensional type has the
opposite sign under $F_{12}$, so the remaining mass lies
entirely in the standard type.

\paragraph{\emph{From triples to several pairs}}
A tensor in the sum of several pair images may admit many
decompositions into vectors from the individual images. To
describe this ambiguity for projections $D_e$ indexed by
pairs of positions, we consider the sum map
\[
     \bigoplus_e\im D_e\longrightarrow \sum_e\im D_e,
           \qquad (v_e)_e\longmapsto\sum_e v_e .
\]
We call a tuple in its kernel a \emph{relation}. Some relations
involve only the three pairs of a single triple. Others arise
by placing a vector common to the images of two disjoint pairs
$e,f$ at $e$ and its negative at $f$. To lift relations in
\S\ref{new:nine} we shall need to know that these two kinds
generate the whole kernel. A bound on triples suffices because
any two intersecting pairs belong to a unique triple.

\begin{lemma}[Relations among pairs]\label{pair:gap}
On a finite-dimensional real inner product space let $D_e$ be orthogonal projections indexed by the pairs $e$ of
$r\ge3$ positions, commuting for disjoint pairs. On each triple
suppose the sum of its three projections has positive spectrum
at least $\gamma$. Put $\delta=1-(r-2)(1-\gamma)>0$.
Then $\sum_e D_e$ has positive spectrum at least $\delta$,
and all relations among the images are generated by
relations on triples and the differences of the two placements
of an element of $\im D_eD_f$ for disjoint $e,f$.
\end{lemma}
\begin{proof}
Let $(v_e)\in\bigoplus_e\im D_e$ be orthogonal to the proposed
generators. In the expansion of $\|\sum_e v_e\|^2$ the terms
from disjoint pairs are nonnegative. Indeed, orthogonality
to the differences of placements means that $v_e,v_f$ have
the same projection onto the common image. As $D_e$ and $D_f$
commute, this gives $D_fv_e=D_ev_f$ and hence
$(v_e,v_f)=\|D_fv_e\|^2$.

We estimate the other cross terms one triple at a time.
For a given triple the three entries together are orthogonal
to the kernel of its sum map. The product of this map with
its adjoint is the sum of the three projections. The squared
norm of the sum of the entries is therefore at least $\gamma$
times the sum of their squared norms. The cross terms alone
contribute at least $\gamma-1$ times this latter sum. Each
pair belongs to $r-2$ triples, while each cross term for
intersecting pairs occurs just once. Restoring the diagonal
terms gives
\[
             \big\|\sum_e v_e\big\|^2\ge
                         \delta\sum_e\|v_e\|^2 .
\]
Since $\delta>0$, no nonzero relation is orthogonal to the
proposed generators, so they span the kernel of the full sum
map. On the orthogonal complement of this kernel the squared
singular values are at least $\delta$. The positive spectrum
of $\sum_e D_e$ therefore has the same lower bound.
\end{proof}

\subsubsection{The full pair estimate}\label{pair:spectrum}
We need the lemma for as many as six positions. At $r=6$
the condition $\delta>0$ becomes $\gamma>3/4$. We verify
this strict bound on the reference side by taking $D_e$ to
be the projection onto all four low channels on pair $e$,
\[
          D_e=\sum_{i=1}^4\Pi_i^e=\Pi_D^e+\Pi_3^e .
\]
The symmetric part of this projection is $\Pi_D^e$ and its
skew part is $\Pi_3^e$. The sum $D_{12}+D_{13}+D_{23}$ commutes
with permutations, which lets us estimate its positive
eigenvalues separately on the three types of triples.

On symmetric triples only channel $5$ is missing from the low
projection. The sum is therefore $3I$ minus three times the
compression of $\Pi_5^{12}$ to the symmetric cube. On row $j$
this compression has rank at most one in the multiplicity space,
with possible nonzero eigenvalue $(1+2f_{5j})/3$ by the mass
formula. The sum has possible eigenvalues $2(1-f_{5j})$ and $3$.
On alternating triples only channel $3$ contributes. The same
argument with $\Pi_3^{12}$ gives $1-2f_{3j}$ and zero. The
table puts all positive values in both cases above $3/4$.

Both pair symmetries contribute to the standard part. On row
$j$ this part is the tensor product of the standard plane with
its multiplicity space. Let $w_+,w_-$ be unit eigenvectors
of $F_{12}$ on the plane with eigenvalues $+1,-1$, respectively.
Projecting unit vectors on the first-pair lines through channels
$5,3$ onto the standard part gives $w_+\otimes b$ and
$w_-\otimes u'$, respectively. If a line is absent, we take
the corresponding multiplicity vector to be zero. The sum
acts on the multiplicity space by
\[
               \tfrac32\big(I-bb^t+u'(u')^t\big).
\]
To see the factor $3/2$, write
$D_{12}=(I+F_{12})/2-\Pi_5^{12}+\Pi_3^{12}$. The average
of the three conjugates of either eigenline projection on the
standard plane is $I/2$ by Schur's lemma and the trace. The
multiplicity factor is unchanged, and the sum is three times
this average.

Only the term $-bb^t$ can decrease the lower bound supplied
by $I$. By the mass formula the squared lengths of $b,u'$ are
$2(1-f_{5j})/3$ and $2(1+f_{3j})/3$ when the corresponding
lines occur. On rows $2,3,5,6,9,10$ we have $\|b\|^2<1/2$,
so the first two terms already give the required bound.
On row $15$ the operator vanishes. On row $7$ there is just
one standard plane, and the last term alone contributes
$1+f_{37}>3/4$.

The remaining rows, $4,8$, each have standard multiplicity
two. Here it suffices to retain two low channels and bound
the angle between their multiplicity vectors. We take channels
$i,3$, with $i=2$ on row $4$ and $i=4$ on row $8$. Compressing
the exchange via $m^t/\sqrt\beta$ gives $KF/\beta$, so on
row $4$ the squared lengths of the standard components are
$2(1-155/13858)/3$ and $1$. On row $8$ they are $1$ and
$2(1-1/282)/3$. In each case the shorter squared length
exceeds $3/5$, and the squared inner product of the two
multiplicity vectors is at most
\[
 \frac43\,\frac{d_i d_3}{n d_j}
     <\frac1{20}=(1-1/2)(3/5-1/2).
\]
To prove this estimate, we compare the contribution of row
$j$ with the full trace $\Tr(\Pi_i^{12}\Pi_3^{23})=d_i d_3/n$,
computed by partial trace. On row $j$ the two first-pair lines
have opposite symmetries. Their inner product after exchanging
positions $1,3$ on one of them therefore comes entirely from
the standard plane, where the squared off-diagonal entry of
the exchange is $3/4$. Thus row $j$ contributes $3d_j/4$
times the squared inner product of the multiplicity vectors.
All other contributions are nonnegative, giving the estimate.

Subtracting $I/2$ from the Gram matrix of the two vectors
now gives a matrix with positive diagonal entries and positive
determinant. Restoring the factor $3/2$, we see that the two
retained channels alone give a strict lower bound of $3/4$.
We may therefore take $\gamma>3/4$ in Lemma~\ref{pair:gap},
so $\delta>0$ for up to six positions.

The calculation also identifies the common kernel on a triple,
since a sum of orthogonal projections vanishes on a vector
precisely when each projection kills it. The only zeros occur
on row $14$ in the symmetric cube, rows $12,13$ in the
alternating cube and row $15$ in the standard part. This
kernel shares no row with $P^{\otimes2}$. On larger blocks
we need to exclude only a few rows, which we can do using
the description of the relations.

\begin{lemma}[The common kernel]\label{alt:quartet}
On the reference let $G_k$ be the common kernel of all $D_e$
on $k$ letters. Its alternating part at four has no row new
at three and neither $11$ nor $18$. Its symmetric part at five,
$H_5$, has no row $34$.
\end{lemma}
\begin{proof}
Since $G_k$ is the orthogonal complement of the image of the
sum map, we can bound its multiplicities by subtracting those
of the domain from those of $P^{\otimes k}$ and adding back
an upper bound for the multiplicities in the space of relations.
Averaging over permutations preserves exactness, so we may
first project onto the desired symmetry type.

For $k=4$ we alternate and write $S^aP=\Lambda^aP$, $X=U$.
For $k=5$ we symmetrize and write $S^aP=\Sym^aP$, $X=D$.
In each case let $R_X$ be the kernel of the corresponding projection
$XP\to S^3P$. With products denoting tensor products and
sums and differences taken on characters, the multiplicities
of the chosen part of $G_k$ are bounded above by those in
\[
   S^kP-X S^{k-2}P+R_X S^{k-3}P+(\Lambda^2X) S^{k-4}P .
\]
The domain contributes $X S^{k-2}P$ because a projected tuple
is determined by the entry at one pair, which may be arbitrary
in that space. The last two terms account for the generators
of Lemma~\ref{pair:gap}. A relation on three letters contributes
through $R_X$, with the same symmetry on the other letters.
For disjoint pairs the interchange of the two pairs is an even
permutation, yet it negates the difference of placements.
Thus the two $X$ factors contribute through $\Lambda^2X$
in both cases.

For alternation, the sign mass $(1-2f_{3j})/3$ vanishes
precisely on rows $2,4$ of $UP$, so $R_U=P+A$. Substituting
at $k=4$ gives one copy each of rows $2,3,6,22,24,31,32$.
None first occurs on three letters, and neither $11$ nor $18$
appears.

For symmetrization, the orthogonal complement of the image of
$DP$ in $\Sym^3P$ is $H_3$. The table for triples therefore gives
$R_D=DP-\Sym^3P+E_{14}=P+U+A+E_6+E_8$. At $k=5$ we need
only row $34$. Its multiplicities in the four terms are
$5,5,0,0$. The second multiplicity is the sum of contributions
$0,1,4$ from $1,P,A$, respectively. The third vanishes because
$R_DP^{\otimes2}$ contains no copy of $E_{34}$. The fourth
vanishes because the only rows common to $D^{\otimes2}$ and
$E_{34}P$ are $14,21$, both in $\Sym^2D$. Hence $34$ is absent
from $H_5$.
\end{proof}

\subsubsection{Projection onto the harmonic triples}\label{triple:bound}
The spectral bound also lets us compare the cuts $12,34$
and $1,234$. We want to know when a tensor with pair $34$
in $B=E_5$ has a nonzero harmonic component on $234$.
Since pair $34$ is already symmetric, symmetrizing over the
whole triple is particularly simple. If the resulting nonzero
vector has Rayleigh quotient at most $3/4$ for the sum of
the three low projections, it must have a nonzero component
in their common kernel.

For a unit vector $z$ with $34$ in $B$ the two quantities
to control are the exchange $f=(z,F_{23}z)$ and the mass
$p=\|\Pi_D^{23}z\|^2$. If $f\ge-1/18$ and $p\le1/6$, the
symmetrization $w=\operatorname{Sym}_{234}z$ satisfies
\[
 \|w\|^2=(1+2f)/3\ge8/27,\qquad
 (w,(D_{23}+D_{24}+D_{34})w)=4p/3\le2/9 .
\]
In fact $w$ is the average of $z,F_{23}z,F_{24}z$. In
$\Pi_D^{23}w$ the first two terms agree and the third vanishes,
since it places the $B$ pair at $23$. Hence
$D_{23}w=\frac23\Pi_D^{23}z$, and symmetry gives equal squared
norms for the other two projections. Dividing the second
displayed quantity by the first bounds the Rayleigh quotient
by $3/4$. By \S\ref{pair:spectrum} the projection of $w$ to
the kernel is nonzero. The symmetric part of the kernel is
$H_3$, and projecting $z$ directly onto $H_3$ gives the
same result.

We apply this criterion to the three subspaces specified by
the columns below. For each fixed $i$ we require pair $34$
to lie in $B$, pair $12$ to lie in channel $i$, and the
first three letters to lie in the sum of the indicated rows.
We claim that projection onto $H_3$ on $234$ is injective on
each of these subspaces separately.
\[
\begin{array}{c|ccc}
 i&2&3&4\\\hline
 j&4,5,6&7,8&9,10
\end{array}
\]
Both $F_{23}$ and $\Pi_D^{23}$ preserve the row decomposition
on $123$. Thus $f,p$ are averages of their values on the
normalized row components of $z$, weighted by the squared
norms of the components before normalization. Only $z$ itself
needs to satisfy the condition on $34$. On each row the
compressed flip gives $f=f_{ij}\ge-1/18$, where for $i=2$
we use $KF/\beta$.

For $p$ the simplest bound comes from the trace on all triples.
The contribution of row $j$ is $d_jp$ for a unit vector on
the specified copy. Since all contributions are nonnegative,
partial trace gives, for $j=5,6,8$,
\[
  p\le\Tr(\Pi_i^{12}\Pi_D^{23})/d_j
     =d_i\dim D/(n d_j)<1/6
\]
on three letters. For row $7$ we sharpen the estimate using
the permutation types. Of the summands of $D$ only $A$ can
occur. The subspace symmetric in the first pair is spanned by
the two lines through $A,B$. It decomposes into a trivial line
and the symmetric line of a standard plane. Thus the standard
mass of the $A$ line equals the trivial mass
$(1+2f_{57})/3=2/9$ of the $B$ line. Since pair $12$ is skew,
the squared off-diagonal factor $3/4$ in the standard plane
gives $p\le1/6$.

Rows $4,9,10$ each occur once in the symmetric cube, and pair
$12$ is symmetric in these cases. The total symmetric mass on
$23$ is $(1+f)/2$, so to find $p$ we need only subtract the
mass in $B$. Interchanging positions $1,3$ takes $12$ to $23$.
On the subspace symmetric in the first pair, averaging gives
$(3\operatorname{Sym}_3-I)/2$ for the compression of $F_{13}$.
Since the symmetrizer has rank one on the multiplicity space,
the symmetric masses of the lines through $i,5$ determine
the square of the off-diagonal entry between them. This gives
\[
 p=\frac{1+f}{2}-\frac{(1+2f)(1+2f_{5j})}{4}
   =\frac14-\frac{1+2f}{2}f_{5j}<\frac16 ,
\]
since $f\ge-1/18$ and $f_{5j}\ge1/5$. This completes the
injectivity argument. We can now identify the rows reached
by changing the cut, and hence determine $H_4$.

\begin{lemma}[The cut through the harmonic triple]\label{later:quartet}
On Moonshine $P\otimes H_3$ is multiplicity free.
Its rows are grouped here by the least $i$ for which they occur
in $E_i\otimes P^{\otimes2}$.
\[
\begin{array}{c|ccccc}
 i &1&2&3&4&5\\\hline
 j &5&9,10,14,15&18,19,23&21,24,28,29&34,38 .
\end{array}
\]
For $i\le4$ the projection from $E_i\otimes B$, $B=E_5$, onto
$P\otimes H_3$ reaches every row in that column.
Consequently $W=E_{34}$.
\end{lemma}
\begin{proof}
Ordinary character products give the table and show that
each listed row already occurs in $E_i\otimes B$ for the
indicated $i$. For $i=1$ the transpose of the projection
contracts the outside letter against a slot of $H_3$.
Some such contraction is nonzero, and the two remaining
letters lie in $B$, proving the assertion for the first column.

For $i=2,3,4$ we tensor each listed row with the outside
letter $P$ and compare the result with $E_iP$. This restricts
the first three letters to the rows in \S\ref{triple:bound}.
The injectivity proved there for each fixed $i$ shows that
the projection reaches every indicated row.

A tensor in $W$ already lies in $P\otimes H_3$ and has its
first pair in $B$. It is therefore orthogonal to the four
images just found, leaving only the last column. Row $38$
is absent from $\Sym^4P$, while $34$ occurs just once in
the entire fourth tensor power. This copy lies in both
$\Sym^4P$ and $P\otimes H_3$. By symmetry every pair of
this copy lies in $B$, proving $W=E_{34}$.
\end{proof}

\subsection{Generating the invariant spaces on up to seven letters}\label{sm:ranks}

To use these estimates we must be free to choose which copy
of a row to use when testing a tensor in $Z_s$. This freedom
comes from the tensors already generated on fewer letters.
Across a cut into two equal blocks, an invariant on $2r$
letters represents an equivariant endomorphism of $P^{\otimes r}$.
Thus $I_{2r}$ identifies with the \emph{commutant}
$\End_{\M}(P^{\otimes r})$.

By Schur's lemma this commutant acts by all matrices on each
multiplicity space independently. In an orthogonal decomposition
into copies, a \emph{matrix unit} carries one copy isomorphically
to another of the same row and kills all other source copies.
The next observation explains why we can choose copies on
disjoint blocks simultaneously. We work over the positive
real form and then complexify.

\begin{lemma}[Restriction at a cut]\label{cut:common}
Let $B_0\subset I_s$ and $Z=B_0^\perp$ in $I_s$. Suppose that
the full commutants on disjoint blocks preserve $B_0$.
Fix one row on each of these blocks. The corresponding part
of $Z$ is the tensor product of the full local multiplicity
spaces with one common subspace of the remaining factors.
Thus testing any one choice of copies tests the whole list.
\end{lemma}
\begin{proof}
Each commutant is closed under adjoints, so preservation of
$B_0$ implies preservation of $Z$. Applying a diagonal matrix
unit on each block to a tensor in $Z$ isolates the coefficient
of the chosen copies. The other matrix units carry that
coefficient to any other choice of copies, independently on
each block. Thus the coefficient space is the same for every
choice.
\end{proof}

\begin{proposition}\label{sm:seven}
We have $L_s=I_s$ for $s\le7$. Through six positions, reference
projection identifies $\B_{9,s}$ with $I_s$. In that range both
projections are injective and induce the same bilinear form.
\end{proposition}
\begin{proof}
We proceed by induction on the number of letters. We call
$L_s$ \emph{full} if $L_s=I_s$. When $L_{2r}$ is full, it
supplies every operator in the commutant on $r$ letters.
For $r\le s\le9$ these operators preserve $L_s$ by contraction
and $Z_s$ by transposition. We may therefore apply
Lemma~\ref{cut:common} to disjoint blocks of that size.

When $L_{2r-1}$ is full, it supplies every equivariant map
lowering an $r$-letter block to $r-1$ letters. If $L_{s-1}$
is also full, the transpose of each such map sends $I_{s-1}$
into $L_s$, so the map kills $Z_s$. Any copy of a row that
also occurs on $r-1$ letters can be lowered to a copy there
and then restored. Such a row must therefore be absent from
the block in $Z_s$. For the metric pair we lower directly
to zero letters, using fullness of $L_{s-2}$. Only rows new
at $r$ remain.

The same argument starts the construction at $s=2r$, when
$L_s$ is an algebra of operators on $r$ letters. If $L_{2r-1}$
is full, composition through $r-1$ letters supplies all the
matrix units on the old rows. Again we treat the trivial
pair separately using the metric.

The metric and $m$ give $L_s=I_s$ for $s\le3$. On four
letters, contracting two copies of the product gives $K$.
Its six distinct eigenvalues supply all six pair projections,
which span $I_4$ by multiplicity one.

\paragraph{\emph{Five letters}}
Across a cut into a pair and a triple, an invariant can match
only equal rows, since all the rows here are self-dual.
Contraction with the metric or the product already kills
$Z_5$. We exclude the remaining low channels $U,A$ by
examining the triple opposite the given pair.

Suppose the projection of $Z_5$ onto $U$ on the pair is
nonzero. The opposite triple then carries row $3$, whose
multiplicity space contains one copy each of the trivial,
standard and sign types. On the line through channel $2$
on the first pair of this triple, the compressed flip has
value $-845/13858$ by \S\ref{pair:spectrum}. The line therefore
has both trivial and standard components, and its permutations
span these two summands. Since product contractions kill
$Z_5$, only the sign type remains possible.

Projection onto $U$ on a pair of the triple preserves
$Z_5$ and the original condition on the opposite pair.
It would therefore preserve the sign line, so its compression
to that line would be idempotent. But the sign mass
$(1-2f_{33})/3$ lies strictly between zero and one, a
contradiction.

With $U$ excluded, a pair in $A$ would require row $4$ on
the opposite triple. There the line through channel $2$ has
a nonzero component in the unique trivial copy. Together
with the $U$ line it reaches both standard copies by the
strict Gram bound of \S\ref{pair:spectrum}. Both lines are
now excluded and there is no sign copy, so $A$ is absent
as well. Every triple must therefore lie in the common kernel
of its low pair projections. By \S\ref{pair:spectrum} this
kernel shares no row with the opposite pair, proving $Z_5=0$.

\paragraph{\emph{Six letters}}
Now that $L_5$ is full, $L_6$ contains the matrix units on
the old rows of a triple. Subtracting their identity operators
from the identity on triples gives the projection onto the new
rows. To obtain the matrix units on a new row, it suffices to
isolate a line whose images under the algebra span the
multiplicity space. Indeed, the algebra is closed under
transpose, so multiplying a rank-one projector $vv^t$ on
the left by $X$ and on the right by $Y^t$ gives $(Xv)(Yv)^t$.

The new rows occurring in the symmetric cube are $7,9,10,14$,
each with multiplicity one there. In the first-pair channel
$B$ their compressed exchanges $f_{5j}$ are distinct from one
another and from the only other value on a new row, $-1/2$.
Spectral projection thus isolates each of the four lines.
On row $14$ the line is the whole multiplicity space. On
rows $7,9,10$ the inequalities $-1/2<f_{5j}<1$ show that
the permutations of the line span the symmetric copy and
the unique standard plane. Row $7$ also has a sign line.
The $U$ line has both sign and standard components since $-1<f_{37}<1/2$.
Projecting the standard plane onto $U$ gives a nonzero vector
on this line. Subtracting its standard component isolates the
sign line. This gives all units on the rows meeting the
symmetric cube.

Row $8$ has two standard planes. The $U$ line isolated by
$f_{38}$ has nonzero components in the sign line and one
standard plane, while the $A$ line is entirely standard.
To reach the $A$ line from the $U$ line, we project from
$U$ on $12$ onto $A$ on $23$. This map is nonzero on row
$8$, since the contributions of all other rows to
$\Tr(\Pi_3^{12}\Pi_4^{23})$ sum to at most
\[
  d_2+d_3+d_4+d_6+\tfrac16d_7
       <70\cdot10^9 < d_3d_4/n
\]
by \S\ref{triple:bound}, and the last quantity is the full
trace. The two standard multiplicity vectors are independent
by the strict Gram bound in \S\ref{pair:spectrum}. Thus this
projection and permutations generate the entire multiplicity
space on $8$ from the $U$ line.

The only remaining standard plane belongs to row $15$.
Subtracting the projections onto the standard parts already
obtained from the full standard projector isolates this plane,
and permutations give its matrix units. This leaves only
the sign lines of rows $12,13$.
Any tensor in $Z_6$ must therefore alternate on the chosen
triple. Since permutations preserve $Z_6$, it alternates on
every triple and hence on all six letters. The character table
gives $[1:\Lambda^6P]=0$, so $Z_6=0$.

\paragraph{\emph{Seven letters}}
We now have the full commutant on triples. To see why this
excludes an $H_3$ component on any triple in $Z_7$, group
that triple with one more letter. The three letters across
the cut must carry a row new at three. In $P\otimes H_3$
the rows new at three are exactly those in the second column
of Lemma~\ref{later:quartet}.

Splitting a letter of a triple by $m^t$ puts the resulting
pair in channel $2$. By that lemma, subsequent projection
onto $P\otimes H_3$ reaches each of the indicated copies.
Each occurs only once in the target, so precomposition with
the matrix units on the opposite triple gives every such
invariant in $L_7$. None remains in $Z_7$.

\phantomsection\label{cut:rule}
\paragraph{\emph{A restriction for seven and eight letters}}
The preceding exclusion has a consequence that we shall also
use at eight letters. In $Z_7$ or $Z_8$ suppose that conditions
on disjoint blocks leave at least five letters free and that
no free triple has a component in $H_3$. We claim that if a
free pair lies in $U$, every pair among the other free letters
lies in $C$. If $U$ is already absent on the free letters,
the same conclusion holds when the first pair lies in $A$.

To prove the claim, we adjoin a free letter to the first pair.
Once the old triple rows have been excluded, only rows $7,8$
remain possible in $UP$. In the second case only $9,10$ can
occur in $AP$, since triple matrix units could move copies
of $7,8$ to copies through the excluded channel $U$. In
either case a disjoint free pair in $B$ would give a nonzero
projection onto $H_3$ by \S\ref{triple:bound}.

A disjoint free pair in $U$ or $A$ would have the same
consequence. Together with one more free letter it forms
a triple whose possible new rows all admit copies through
$B$, as the table for triples shows. Moving to such a copy
leaves the first pair untouched. This excludes every remaining
channel except $C$.

Returning to seven letters, a pair in $U$ would force the
other five letters to alternate, with no $U$ on any pair
among them. Any four of these five would lie in the alternating
part of $G_4$. Their row must be new at three to match the
opposite triple, contrary to Lemma~\ref{alt:quartet}. Having
excluded $U$, we can apply the same reasoning to $A$.

Only channels $B,C$ remain. A symmetric triple would then have
every pair in $B$ and hence be harmonic, a possibility we
have already excluded.
By the branching rule an irreducible permutation type admits
symmetry on $k$ letters precisely when the first row of its
Young diagram has length at least $k$, and sign precisely
when the first column has length at least $k$. Here every
diagram has at most two columns. With seven boxes it must have
at least four rows, forcing alternation on four letters.
This again contradicts Lemma~\ref{alt:quartet}, so $Z_7=0$.

We have proved $L_s=I_s$ for $s\le7$. For $s\le6$ the image
of the reference projection therefore attains the upper bound
on the dimension of the paired space in Proposition~\ref{new:character}.
The reference projection is thus an isomorphism. Averaging
over the finite group shows that the form on $I_s$ is
nondegenerate, so the common Gram form of \S\ref{geo:trace}
also gives injectivity of the candidate projection.
\end{proof}

The comparison for at most six inputs respects composition
of operators on triples, since contracting two six-letter
tensors along three letters leaves six letters. Hence all
relations in the triple commutant transfer to the candidate.
The pair projections correspond as well, since they are
polynomials in $K$.

A row condition on a triple in $V$ will therefore mean that
the transported projector onto the entire reference row fixes
the tensor. To specify one copy we use the corresponding
finer projector. At seven letters we have obtained a lift
of every invariant. Even before proving uniqueness of these
lifts in \S\ref{new:nine}, we can use them to construct two
more moments.

\section{The eighth and ninth moments and the maps on quartets}\label{intro:orbit}

To lift the orbit moments $M_s^{0,\natural}$ for $s=8,9$,
we group four of the $s$ letters together. Whenever a quartic
agrees with a cubic on the orbit, we can recover the corresponding
part of the moment from the preceding moment by a map from three
letters to four. Proposition~\ref{sm:seven} supplies every
equivariant map of this kind. It remains to study the part of
quartic evaluation that first appears in degree four.

This part has two irreducible summands, one of which is the
harmonic space $W$. On the other, projecting two disjoint pairs
to $A$ gives a scalar that we can compare with a compressed
exchange from Lemma~\ref{sm:angle}. By introducing a fifth
letter we can evaluate both quantities on the same vector.
This comparison gives the next two moments, and a variant for
skew pairs gives the quartet operators needed to prove
faithfulness in \S\ref{new:nine}. In identifying the two
summands we also obtain two polynomial equations for ordered
pairs of points that we shall use in \S\ref{short:skew}.

We carry out the calculations on the positive real form of
the reference and then complexify. We do not assume that
points corresponding to those of the reference orbit exist
in the candidate.

\subsection{Coordinate degrees on involutions}\label{sm:orbit}

Let $\Omega$ be the Monster class of type $2A$ and $e_a$ the
Ising vector corresponding to $a\in\Omega$
\cite[p.~2, Lemma~3 and Table~1]{ho}. Write
$x_a=e_a-\omega/48$, $\eta=(x_a,x_a)=47/192$, $N=|\Omega|$.
In this section $\F=\mathbb R^\Omega$ is the space of functions
on the reference orbit with inner product
$(f,g)=N^{-1}\sum_{a\in\Omega}f(a)g(a)$.

The permutation representation on $\F$ contains each of the
rows $1,2,4,5,9,14,21,34,35$ exactly once \cite[entry~1]{mfer}.
To check this directly,
observe that the stabilizer of $a$ under conjugation is its
centralizer $2.\mathbb B$, the double cover of the Baby Monster.
The class fusion in \cite{ctbl} identifies the Monster class
containing each conjugacy class of the centralizer. Restricting
characters along this map shows that the centralizer fixes
one line pointwise in each listed row. The dimensions of
these rows sum to $N$. The nine orbits on ordered pairs
$(a,b)$ are indexed by the class of $ab$
\cite[proof of Lemma~4]{ho}.

To determine the degree at which each row first occurs,
we filter $\F$ by polynomial degree in the coordinates of
$x_a$. Thus $\F_{\le r}$ is spanned by the functions
$a\mapsto\prod_{\ell=1}^s(p_\ell,x_a)$ with $p_\ell\in P$ and
$0\le s\le r$, including the empty product $1$. We call the
least $r$ for which row $j$ occurs in $\F_{\le r}$ its
\emph{first degree} $\nu_j$. The \emph{grade} at $r$ is the
orthogonal complement of $\F_{\le r-1}$ in $\F_{\le r}$,
where $\F_{\le-1}=0$.

\paragraph{\emph{Distinguishing the orbits of pairs}}
The inner product $(e_a,e_b)$ takes the same value on two
of the nine orbits. A second inner product, $(a e_b,e_b)$,
distinguishes them. To locate this second function in the
filtration, we express the action of $a$ on $P$ as a quadratic
function of $x_a$.

The multiplication operator $L=L_{x_a}$ on $P$ has eigenvalue
$\mu=23/12$ on $\mathbb R x_a$. On the orthogonal complement
of $x_a$ in $P$ we have $L=(e_a)_{(1)}-I/24$. Every vector
in this complement is a highest-weight vector for the Ising algebra, since
it is perpendicular to $e_a$ and $V_1=0$. The cubic in
\S\ref{sec:recognition} therefore determines the possible
eigenvalues of $L$ there. The Miyamoto involution $a$ acts
by $-1$ precisely on the $1/16$ sector \cite[Lemma~3]{ho},
\cite[\S3.1]{ly}, where $L$ has eigenvalue $t=1/48$.
The other possible eigenvalues on the complement are
$h=11/24$ and $o=-1/24$.

We identify matrices with pairs as in \S\ref{sm:small}.
To project onto the $t$-eigenspace, we take a quadratic in
$L$ that vanishes on the $h$- and $o$-eigenspaces and subtract
its contribution on $\mathbb R x_a$. Since $a$ is the identity
minus twice this projection, we obtain
\begin{equation}\label{axis:involution}
 a|_P=I-2\frac{(L-hI)(L-oI)
           -(\mu-h)(\mu-o)x_a x_a^t/\eta}{(t-h)(t-o)}
       =S(x_a^{\otimes2}).
\end{equation}
Here a single operator $S$ on $\Sym^2P$ suffices for every $a$.
Indeed, $L^2=K x_a^{\otimes2}$, and \eqref{eq:shift} allows us
to express $L$ as $m^tm(x_a^{\otimes2})/\mu$ and the identity
matrix as $gg^t(x_a^{\otimes2})/\eta$. It follows that $S$
acts by a scalar on each of the four symmetric channels, with
\[
 (s_1,s_2,s_4,s_5)=1024(279/16,-192/23,20/7,-1).
\]
The last two values follow by substituting
$(\mu-h)(\mu-o)/\eta=35/3$ and the corresponding eigenvalues
of $K$. The first two also follow from the trace identities
$s_1\eta=\Tr_P a=4371$ and $s_2\mu\eta=\Tr_P(La)=-t(n-4371)$,
where we have used $\Tr L=0$. All four values are nonzero,
so $S$ is invertible. The same calculation of the spectrum
and the same homogeneous expression give
$\tau_x|_P=S(x^{\otimes2})$ for the Miyamoto involution of
any Ising vector $u/24+x$ in either theory.

Let $k$ be the conjugacy class of $ab$ and $k^2$ the class
of $(ab)^2$. Since $a e_b=e_{aba}$ and $(aba)b=(ab)^2$,
the inner product $(a e_b,e_b)$ is indexed by $k^2$.
We combine the two inner products by setting
\[
          z_k=1024(e_a,e_b),\qquad y_k=z_k^2+z_{k^2},
          \qquad k=\text{class of }ab.
\]
Our normalization of $e_a$ corresponds to $2e_\phi$ in
\cite[(1.1)]{lyy}. In this normalization the published inner
products and the square map on conjugacy classes give
\[
\begin{array}{c|rrrrrrrrr}
 k&1A&2A&2B&3A&3C&4A&4B&5A&6A\\\hline
 k^2&1A&1A&1A&3A&3C&2B&2A&5A&3A\\
 z_k&256&32&0&13&4&8&4&6&5
\end{array}
\]

The two classes $3C$ and $4B$ with $z_k=4$ have different
values of $z_{k^2}$. The scale $1024$ and the combination
$y_k$ reflect the eigenvalue $s_5=-1024$, which lets us remove
channel $5$ here and again in the cubic substitution of
\S\ref{blk:coordinates}. For an Ising vector $u/24+x$ put
\[
      D_x=(\mathrm{id}+S/1024)x^{\otimes2}=xx^t+(\tau_x|_P)/1024 .
\]
The operator in parentheses annihilates channel $5$ and acts
by $27/7$ on channel $4$. Since $a x_b=x_{aba}$, pairing
$D_{x_a}$ with $x_b^{\otimes2}$ gives $\xi_k^2+\xi_{k^2}/1024$,
where $\xi_k=(x_a,x_b)=z_k/1024-1/192$. The contributions
of channels $1,2$ are affine in $z$ by \eqref{eq:shift}.
Hence, modulo affine functions of $z$,
\begin{equation}\label{axis:four}
 1024^2(x_a^{\otimes2},\Pi_4 x_b^{\otimes2})\equiv\tfrac7{27}y_k .
\end{equation}

\paragraph{\emph{The flag of kernels}}
To determine the first degrees, we study how $z,y$ and their
products act on $\F$. An \emph{invariant kernel} is a function
$K_0(a,b)$ constant on each orbit of ordered pairs. For instance,
$z,y$ take the values $z_k,y_k$ on the orbit indexed by $k$.
The operator associated to $K_0$ sends $f\in\F$ to the function
$a\mapsto N^{-1}\sum_b K_0(a,b)f(b)$. Since each row occurs
once, this operator acts by a scalar on each row. We call the
set of rows with nonzero scalar the \emph{support} of the kernel.

Products such as $yz^2$ are pointwise products of kernels.
For a kernel $(v_a,v_b)$ the image of the operator lies in
the span of the coordinate functions of $v_a$. Multiplying
two such kernels amounts to taking tensor products of the
corresponding vectors. Thus both degrees and character
products constrain the support.

The table below records the eight rows occurring through degree
four. We say that a kernel \emph{stops at} a row if its support
contains no later row in the indicated order. We shall prove
that each kernel in the last line stops at the row above it
and that the eight kernels are independent.
\[
\begin{array}{c|rrrrrrrr}
 j&1&2&4&5&9&14&21&34\\\hline
 \nu_j&0&1&2&2&3&3&4&4\\
 \text{kernel}&1&z&y&z^2&zy&z^3&yz^2&z^4
\end{array}
\]
These two properties give a \emph{flag} of spaces of invariant
kernels. Indeed, the space of kernels supported on the first
$r$ rows has dimension $r$, with one scalar per row. The first
$r$ kernels therefore form a basis of this space, and the
$r$th kernel must act nontrivially on the $r$th row. Since
the kernel in the column headed $j$ pairs polynomials of degree
at most $\nu_j$ in each variable, it follows that row $j$
occurs in $\F_{\le\nu_j}$.

Character products show that each listed row is absent from
all lower symmetric powers and that row $35$ is absent through
degree four. To distinguish rows of the same first degree,
observe that \eqref{axis:four} restricts the support of $y$
to $1,2,4$, and $E_4\otimes P^{\otimes r}$ omits $14,34,35$
for $r=1,2,3$ respectively. Thus each kernel stops at its own
row. The same argument shows that $y^2$ stops at $21$ and
$yz^3$ at $34$. We use these two additional kernels to prove
independence.

\paragraph{\emph{Two equations for nine entries}}
The difference $w=y-z^2-z$ vanishes on four entries, at
$z=4,6,13,256$. Of the two entries at $z=4$, it vanishes
on $3C$ and equals $28$ on $4B$. The first six kernels span
the polynomials of degree at most three in $z$ together with
$w,zw$. In any relation the polynomial in $z$ alone vanishes
at the four distinct values where $w=0$, so it is identically
zero. The remaining term is $w$ times an affine polynomial,
which must also vanish identically since the other five entries
have $w\ne0$ and distinct values of $z$. This proves independence
through row $14$.

Beyond the first six rows, the supports of $y^2$ and $yz^2$
can contain only row $21$. Thus a nontrivial combination
$c y^2+d yz^2$ lies in the span of the first six kernels.
On substituting $y=w+z^2+z$
and bringing all terms to one side, the part independent of
$w$ has degree at most four and vanishes at the four roots
above. Its coefficient of $z^4$ is $c+d$, so the equation is
\[
 c w^2+\big((2c+d)z^2+\ell(z)\big)w+(c+d)f(z)=0,\qquad
 f(z)=(z-4)(z-6)(z-13)(z-256),
\]
with $\ell$ affine. To eliminate $\ell$ we divide by $w$
at the three entries with $z=0,4,8$ and $w=256,28,-8$,
respectively. The corresponding values of $f/w$ are
$312,0,-1240$. Taking the second difference and dividing by
$32$ gives $6c+(2c+d)-29(c+d)=0$, whence $d=-3c/4$.
If $yz^2$ lay in the span of the first six kernels we could
take $c=0,d=1$, which is impossible. Thus $yz^2$ adds row
$21$ to the flag. On this row the eigenvalue of $y^2$ is
$3/4$ times that of $yz^2$.

With $c=1$ the two entries at $z=0,4$ with $w\ne0$ determine
$\ell(z)=143z/2-334$. We denote the polynomial on the left
in this normalization by $F(z,y)$. The arguments distinguish
this polynomial from the flip $F$ on a pair of tensor positions.

To prove that $F(z,y)$ is irreducible, suppose it factors
over the polynomial ring in $z$. As a monic quadratic in $w$
it would have two polynomial roots, both quadratic in $z$
with leading coefficients $-1,-1/4$. Their product is $f/4$,
so each has two real zeros, both at least $4$. Both polynomial
roots would therefore be nonpositive at $z=4$, whereas the
entry for $4B$ gives $w=28$.

The nine kernels
\[
          1,z,z^2,z^3,z^4,\qquad y,zy,z^2y,z^3y
\]
are supported on just eight rows, so a linear dependence
among them gives a second equation $a(z)y=b(z)$ with
$\deg a\le3$ and $\deg b\le4$. In any nontrivial relation
we have $a\ne0$ because $z$ takes eight distinct values.
Irreducibility of $F$ then ensures that clearing denominators
gives a nonzero polynomial $a^2F(z,b/a)$. Its degree is at
most nine, and at most eight if $\deg a<3$, since the leading
part of $F$ for weights $1,2$ is $y^2-\tfrac34 z^2y$.

All eight values of $z$ are roots. At $z=4$ the two values
of $y$ force $a(4)=b(4)=0$, so this root has multiplicity at
least two. Counting multiplicities forces $\deg a=3$, whereas
a dependence among the first eight kernels in the last display
would give $\deg a\le2$. Those eight kernels are precisely the
columns of the flag in a different order. This proves their
independence and establishes the first degrees in the table.

The same count shows that the two equations cut out exactly
the nine entries. The roots already found exhaust the degree.
If $a$ vanished at any other root, $b$ would vanish there too,
giving a second double root. Away from $z=4$ the linear
equation thus determines $y$ uniquely. At $z=4$ the quadratic
gives both table values.

For later use, we record explicit coefficients for the linear
equation $a(z)y=b(z)$ of \S\ref{sm:orbit}. We may take
\[
\begin{aligned}
 a(z)&=(z-4)(z^2+592z+780),\\
 b(z)&=(z-4)(858z^3-820z^2-28672z+199680).
\end{aligned}
\]
Direct substitution verifies the equation at all nine entries.
The common factor must be retained so that the linear equation
imposes no condition at $z=4$, where $F(4,y)=(y-20)(y-48)$
gives both values.

\paragraph{\emph{A disjoint-pair overlap}}
We return to the two summands that first appear in degree four.
Quartic evaluation sends $v\in\Sym^4P$ to the function
$a\mapsto(v,x_a^{\otimes4})$. Its transpose with respect
to the averaged inner product sends $f\in\F$ to
\[
           v_f=\mathbb E_{a\in\Omega} f(a)x_a^{\otimes4}.
\]
Since rows $21,34$ first occur in degree four, both occur in
the image of homogeneous quartic evaluation. We denote their
images under the transpose by $R,W$, respectively. The latter
is the harmonic space $W$ by uniqueness of row $34$ in the
fourth tensor power. Every quartet perpendicular to both
therefore agrees on the orbit with a polynomial of degree at
most three.

From now on $a,b,c,d$ in slot subscripts denote positions,
with $A_{ab}=\Pi_4^{ab}$ as before. To determine the rows
that can occur on a triple in $R$, let $f$ lie in row $21$.
If a cubic agrees on the orbit with a polynomial of degree
at most two, its product with any coordinate has degree at
most three there. This product is orthogonal to $f$, so
contracting $v_f$ against the cubic gives zero. Thus only
rows $9,14$ occur on a triple in $R$. Since $A_{ab}$ kills
$H_3$, only row $9$ remains on $a,b,c$ in $A_{ab}R$.

For a unit vector $v_f\in R$ with $f$ in row $21$ we have
\begin{equation}\label{sm:masses}
    \|A_{ab}v_f\|^2>0,\qquad
    \|A_{ab}A_{cd}v_f\|^2=\tfrac7{36}\|A_{ab}v_f\|^2 .
\end{equation}
After multiplication by $1024^4$, the two squared norms are
the quadratic forms on $f$ associated to the kernels
$(7/27)yz^2$ and $(7/27)^2y^2$, respectively, for the averaged
measure. This follows from \eqref{axis:four}, since all terms
of lower degree vanish against $f$. The flag gives nonvanishing,
and the relation on row $21$ gives the ratio $(7/27)(3/4)=7/36$.

Character products show that in the multiplicity space of
row $21$ through $A_{ab}$, each of $A_{cd}$ and the row-$9$
projection on $a,b,c$ selects a single line. The vector
$A_{ab}v_f$ lies in the copy selected by the second projection.
Thus the ratio in \eqref{sm:masses} gives the squared overlap
of the two lines, namely
\begin{equation}\label{blk:overlap}
                        r=7/36 .
\end{equation}
Indeed, let $p,q$ denote the projections onto these lines
in the order just given. For a unit vector $v$ on the
second line we have $\|pv\|^2=r$, so
\[
                     qpq=rq,\qquad pqp=rp .
\]
We can therefore start the calculation on either line.

\paragraph{\emph{One test on five positions}}
The squared overlap $7/36$ is smaller than the compressed
exchange $13/54$. A fifth letter lets us compare the two on
the same vector. The argument also works for skew pairs,
where skew symmetry improves the bound on the exchange.

In the following lemma $0,1$ denote pairs of positions, $b'$
indexes a row on a triple and $j$ a row on a quartet. The
projections $e_z,e'_i$ act on triples. The scalar $f$ is the
compressed exchange on the triple. For a unit vector with
the prescribed pair symmetry, $h$ bounds its inner product
with the vector obtained by exchanging one member of the
pair with the fifth letter.

\begin{lemma}[Two pairs and a letter]\label{five:two}
Take two pairs $0=ab$, $1=cd$ in the same channel $X$, and a
further letter $i$, on the real reference. Use either row of
\[
\begin{array}{c|cc|cc}
 X& b' & j & f & h\\ \hline
 U &7&11 &17/282&1/2\\
 A &9&21 &13/54 &1
\end{array}
\]
Let $e_z$ project to row $b'$ on $0,z$ with $0$ in $X$, and
$e'_i$ to that row on $1,i$ with $1$ in $X$.
Write $r_X$ for the scalar obtained by compressing $e_c$
to the simple copy of row $j$ in $XX$.
For a vector $v$ in row $j$ through $XX$ on the first
four letters,
\[
 e_cv=e_dv,\qquad X_{cd} e_cv=r_Xv,\qquad h r_X<f.
\]
Now take any $v$ in $X\otimes X\otimes P$.
The two displayed vector equations together with
$e_i v=e'_i v=v$ force $v=0$, without a row condition on $XX$.
\end{lemma}
\begin{proof}
By the character products, the last two letters in the
indicated row of $X\otimes P^{\otimes2}$ can lie only in
$U,E_6$ for $X=U$ and in $A,E_5$ for $X=A$. In either case
the interchange of $c,d$ acts by a scalar on that row. Since
it conjugates $e_c$ to $e_d$, the projections agree there.
The row occurs just once in $XX$, so the compression is
scalar. For $X=A$ we already have $r_A=7/36$ by
\eqref{blk:overlap}.

To bound $r_U$ we compare the contributions of rows $11$ and
$12$ to a single trace. The copy of $12$ in $UU$ is skew
under pair interchange by $[12:\Lambda^2 U]=1$. For a unit
vector $v$ in that copy the exchanges $F_{bc},F_{ad}$ have
equal expectations by conjugation with $(ab)(cd)$. Their
product interchanges the pairs and acts by $-1$, so the
expectations are also opposite. In particular $(v,F_{bc}v)=0$.
Of the rows on $0,c$, only $6,7,8$ can contribute to row $12$
here. By Lemma~\ref{sm:angle} the expectation is at most
$(18\|e_cv\|^2-1)/282$, giving $\|e_cv\|^2\ge 1/18$.

Each row contributes a nonnegative term to the trace of
$e_c U_{cd}$ on $U\otimes P^{\otimes2}$, with $U$ in positions
$a,b$. Retaining only the contributions of rows $11,12$ gives
\[
 d_{11}r_U+d_{12}/18\ \le\ d_7d_3/n,\qquad r_U<17/141 .
\]
To compute the trace on the right we first take the partial
trace of $U_{cd}$ over $d$, obtaining $(d_3/n)I$.

Now suppose that a unit vector $v$ satisfies the equations
in the last assertion, and put $F=F_{id}$. Since $e'_i$ fixes
$v$, Lemma~\ref{sm:angle} applied to the triple $1,i$ gives
$(v,Fv)=f$. For the other pair we have $e_i Fv=F e_d v=F e_c v$,
and $F$ commutes with
$e_c$. Moreover, $e_c v$ has the same parity on $cd$ as $v$,
since interchanging $c,d$ conjugates $e_c$ to $e_d$.
It follows that
\[
 f=(v,Fv)=(v,e_i Fv)=(e_c v,F e_c v)
     \le h\|e_c v\|^2=h r_X ,
\]
contrary to the strict inequality. In the skew case the bound
used here follows because for $w$ skew in $c,d$ the alternating
projection on $c,d,i$ has squared norm
$(\|w\|^2-2(w,Fw))/3$.
\end{proof}

\subsection{Lifting the eighth and ninth moments}
\begin{proposition}\label{sm:ninth}
The reference moments $M_s^{0,\natural}=\mathbb E_a x_a^{\otimes s}$
belong to $L_s$ through $s=9$. In particular they admit symmetric
paired lifts through genus three.
\end{proposition}
\begin{proof}
Since $L_s=I_s$ for $s\le7$, we may proceed by
induction for $s=8,9$. Assume that the preceding moment belongs
to $L_{s-1}$ and fix four of the $s$ letters. By the orbit
flag, the component of $x_a^{\otimes4}$ orthogonal to $R\oplus W$
has coordinates of degree at most three. On the orbit we can
make each coordinate homogeneous of degree three. The identity
$(x_a,x_a)=\eta$ raises the degree by two, and
$m(x_a,x_a)=\mu x_a$ replaces a linear factor by a quadratic.
For a constant we first use the norm identity and then replace
one of the two factors.

There is therefore a linear map from triples to quartets that
sends $x_a^{\otimes3}$ to this component for every $a$.
Averaging the map over the Monster preserves these values
and gives an intertwiner $Q\in I_7=L_7$.
The corresponding part of the moment is
$(Q\otimes I)M_{s-1}^{0,\natural}\in L_s$.

We must show that the orthogonal projection $v$ of the moment
onto $Z_s$ vanishes. Permutations and operators in the triple
commutants commute with this projection because both they and
their transposes preserve $L_s$. In particular $v$ is symmetric.
Fix a pair $0$, put $x=A_0v$ and let $e_k$ project onto row $9$
on the triple $0,k$.
For any two further letters $k,j$ we claim
\[
    e_k x=x,\qquad e_k A_{kj}x=r x,\qquad r=7/36.
\]
On the quartet $0,k,j$ the part of the moment orthogonal
to $R\oplus W$ already lies in $L_s$. On the remaining part,
$A_0$ kills $W$ and maps $R$ into the copy of row $9$ on which
the compression of $A_{kj}$ is given by \eqref{blk:overlap}.
The two identities thus hold on this part before projection.
Since they involve only pair and triple operators, they pass
to $Z_s$ without any assumption that the projection onto
$Z_s$ commutes with the quartet projection onto $R\oplus W$.

For a second pair $1=cd$ and a further letter $i$, put
$w=A_{cd}x$. The two identities give $e_c w=e_d w=r x$,
so $A_{cd}e_c w=r w$. Also $e_i$ fixes $w$ because it fixes
$x$ and acts on positions disjoint from $cd$. Interchanging
the roles of the pairs, we see that $e'_i$ fixes $A_{cd}v$
and hence also $w$ after application of $A_0$. Now
Lemma~\ref{five:two} gives $w=0$, and $e_c w=r x$ gives $x=0$.

We have proved that $A_0v=0$ on every pair. The same quartet
argument applies to the metric and product projections, both
of which kill $R$ and $W$. Together with symmetry these
vanishings show that $v$ is harmonic. For $s=8$ the invariant
line in $W\otimes W$ is spanned by the projector onto $W$.
This projector belongs to $L_8$ since it is the spectral
projection for eigenvalue zero of $\sum_{i<j}(I-\Pi_5^{ij})$
on the quartet. For $s=9$, Lemma~\ref{alt:quartet} shows that
$W\otimes H_5$ has no invariants. Thus $v=0$ in both cases.
We obtain the desired lifts by symmetrizing the paired lifts
given by Lemma~\ref{lem:closure}.
\end{proof}

\subsection{The quartet maps we need}\label{eight:force}
The proof for the orbit moments used Lemma~\ref{five:two}
with $X=A$. The case $X=U$ supplies the maps with which we
shall test the kernel of the reference projection in
\S\ref{new:nine}. Here we write $P^2=P^{\otimes2}$. By a
\emph{copy through $U$} we mean an irreducible summand in
which a specified pair lies in $U$. After permuting the letters
we may regard it as a copy in $UP^2$. We use the same
terminology for $A$.

\begin{proposition}\label{quartet:lifts}
The reference algebra $L_8$ contains every matrix unit between
a copy through $U$ and a copy through $U$ or $A$. It also
contains all units between $UP^2$ and $E_7 P$.
\end{proposition}
\begin{proof}
Write $L=L_8$ and $Z=L^\perp$ in $I_8$, and recall that
$B=E_5$ and $7P=E_7\otimes P$. As an algebra on four letters,
$L$ is unital and closed under transpose. For each old row,
that is, one already occurring on three letters, composition
through three letters gives all its matrix units in $L$.

To test for the remaining units, we divide the eight letters
into two quartets. When testing $Z$ on disjoint blocks of at
most three letters, we may choose the copy of each row by
Lemma~\ref{cut:common}. On a block of at most four letters,
only rows new at that size can occur in $Z$, since we can
lower and restore the old copies. For tests on opposite sides
of the cut, the two projectors preserve $Z$ and the matrix
units between the selected copies span the corresponding
compressed space in $I_8$. Thus all these units belong to
$L$ precisely when the two tests cannot hold simultaneously
on a nonzero vector of $Z$.

Suppose that a nonzero vector in $Z$ has a pair in $U$ and
a disjoint triple in row $7$. Using triple matrix units we
may choose the copy of $7$ through a second $U$, with $i$ the
remaining letter of the triple. The only new row of $UU$ is
$11$, and it occurs once, so pair interchange acts by a scalar.
Thus if one pair together with $i$ lies in row $7$, so does
the other together with $i$. Both $e_i$ and $e'_i$ fix the
vector, contradicting Lemma~\ref{five:two}. Hence $L$ contains
all units between $UP^2$ and $7P$ in both directions. Since
rows $18,19$ both occur in $7P$, composition gives all units
within $UP^2$ on those two rows.

We use these units to exclude a pair in $U$ disjoint from
$H_3$. The common new rows of $UP^2$ and $PH_3$ are
$18,19,23$. On each of them the projection from $UB$ onto
the unique $PH_3$ copy is nonzero by Lemma~\ref{later:quartet}.
The map lies in $L$ because it is the composite of the $UB$
projector on $12,34$ and the $H_3$ projector on $234$, in
that order. On rows $18,19$ precomposition with the units
just obtained gives all units from $UP^2$ to $PH_3$.
Subtracting the contributions of these two rows and of the
old rows isolates row $23$. On this row $UP^2$ consists of
the single $UB$ copy, so the remaining map is the required
unit up to scale. This rules out disjoint $U,H_3$.

Once we fix a pair in $U$ in $Z$, no triple among the other
six letters can therefore lie in $H_3$. By the
\hyperref[cut:rule]{restriction on seven letters}, a second $U$
would leave four alternating letters with no pair in $U$. Their
row must be new and occur in $UU$, so it must be $11$,
which Lemma~\ref{alt:quartet} excludes. Having ruled out a
second $U$, we can apply the same restriction to a pair in
$A$. The four remaining letters would again alternate, this
time in the only new row $18$ of $UA$, also excluded by the
lemma. This settles the two remaining simultaneous tests.
\end{proof}

\section{The kernel of the reference projection for seven to ten inputs}\label{new:nine}

The construction of the orbit moments in Proposition~\ref{sm:ninth}
leaves one question open. If we express the same reference
moment in two ways, must the resulting tensors in the candidate
agree? Their difference has zero reference component, so the
answer depends on the kernel of the reference projection
$\pr^\natural$. On $\B_{9,s}$ we write
\[
       N_s=\ker\pr^\natural
           =\{(v,0)\in\B_{9,s}\}.
\]
We identify $(v,0)$ with $v$. Proposition~\ref{sm:seven} gives
$N_s=0$ for $s\le6$. To prove faithfulness for $s=7,8,9$,
we first use the collision estimates of \S\ref{geo:poles}
to control the quotient of $N_s$ by the low pair images.
The quartet maps of \S\ref{eight:force} will then allow us
to rule out the low pairs themselves.

An advantage of working with the kernel is that we can act
on it by paired maps. With the two metrics, a paired tensor on
$a+b$ letters gives a map from $a$ letters to $b$ in each
theory. Contracting the $a$ inputs against chosen slots leaves
the others unchanged and preserves the vanishing of the
reference component. Whenever Lemma~\ref{lem:closure} permits
this contraction, the result therefore lies in the kernel
at the new size.

We denote simultaneous projections on disjoint slots by
listing their channels or rows. For instance, $UA=0$ on
$N_s$ means that projecting one pair to the skew channel
$U$ (channel $3$) and another to the symmetric channel $A$
(channel $4$) kills $N_s$. In $A,9$ the second projection
acts on a triple and comes from the comparison on at most
six letters. For $T=\B_{5,10}=\B_{9,10}$ we need only exclude
$A,9$ on elements of $N_{10}$ symmetric in four other letters.
This last assertion of Lemma~\ref{steps:cubic} will give the
exchange in \S\ref{proj:main}.

\subsection{Relations among pair images}

For a pair $e$ of specified positions, the low pair image
is the image of $D_e=\sum_{j=1}^4\Pi_j^e$. If a sum of
tensors in these images belongs to the kernel, their reference
components may cancel. We want to choose the summands so that
each belongs to the kernel. The relations among pairs studied
in \S\ref{pair:spectrum} make this possible on up to six
specified letters.

\begin{lemma}\label{gap:lift}
Let $B$ be a space of paired tensors stable under the low pair
projections $D_e$ among at most six specified letters, and $N$
its kernel of reference projection. Then
\[
             N\cap\sum_e D_e B=\sum_e D_e N .
\]
\end{lemma}
\begin{proof}
The reference components of the summands form a relation
in $\pr^\natural B$. This subspace is stable under the
projections, so it inherits the triple bound of
\S\ref{pair:spectrum}. Lemma~\ref{pair:gap} therefore gives
generators for the relations, using the Hermitian metric
in the complex case. We show that each generator lifts to
a relation in $B$.

For disjoint pairs $e,f$, the two entries are a common vector
and its negative. If $b$ is any paired preimage of that vector,
the entries $D_eD_f b$ and $-D_eD_f b$ give the desired lift.

For a relation on a triple, let $S$ be the sum of its three
projections. On the full reference triple choose a polynomial
$h$ equal to the reciprocal on the positive spectrum of $S$
and zero at zero. Since the kernel of $S$ is the common kernel
of the projections, $Sh(S)D_e=D_e$ for each edge $e$.
The comparison on at most six letters transfers this identity
to the candidate. Starting with arbitrary lifts $b_e\in D_e B$
of the three entries, we can therefore replace each $b_e$ by
\[
             b_e-D_e h(S)\sum_{f\text{ in the triple}} b_f .
\]
Each subtracted term has zero reference component because
the original entries form a relation there. By $Sh(S)D_e=D_e$
the subtracted terms add up to $\sum_f b_f$, so the new lifts
sum to zero.

For any tuple with sum in $N$, subtracting the lifted relation
now leaves its sum unchanged and puts each entry in $N$.
The entry at $e$ still lies in $D_eB$, hence in $D_eN$
by idempotence.
\end{proof}

\paragraph{\emph{The quotient by low pair images}}
The reason to divide out the low images comes from the
splitting bound in \S\ref{geo:comparison}. We select some
weight-two marks as \emph{ordinary} and call the others
\emph{distinguished}, even when they too have weight two.
Only pairs of ordinary marks enter $\sum_e D_e B$. A test
on the quotient kills this sum and therefore vanishes whenever
two ordinary marks meet. These \emph{mutual zeros} impose
independent conditions as we vary one mark with the others
fixed. Poles at the distinguished marks can enlarge the space
of available sections, but the bounds on the weight lost in
extracting poles limit that enlargement.

\begin{lemma}\label{ordinary:weight}
Take $r$ ordinary weight-two primary marks and $m$ distinguished
primary marks of weights at least two and total weight $d$.
Suppose
\[
          r\ge4,\qquad d\le\min(7,r+2),\qquad 2r+d\le19 .
\]
In the paired span through genus nine take the quotient
by the sum of the low pair images among the ordinary marks.
The quotient is zero except possibly at $r=6$, where only
the following cases can occur.
\begin{itemize}
\item For $d=6,m=3$ it alternates on the six and is symmetric
on the three.
\item For $d=7,m\le2$ it alternates on the six.
\item For $d=7,m=3$ symmetrization on any three of the six
gives zero.
\end{itemize}
\end{lemma}
\begin{proof}
Since $w=2r+d\le19$, Proposition~\ref{geo:bounds} reduces the
span to genus at most three, and Lemma~\ref{lem:closure}
makes it stable under pair projections. We test the quotient
with a functional that vanishes on the low images and work
in the least genus in which it is nonzero. We may impose
the relevant symmetries on the functional itself. By
Lemma~\ref{sm:pair} the low images contain all sphere
splittings through weight four, so \S\ref{geo:poles} gives
the mutual zeros.

Suppose the test takes values in the same $h$-dimensional
space of sections in each of $k$ ordinary marks. As we fix
$k-1$ general points, the mutual zeros impose independent
conditions on the last slot until the space is exhausted.
Thus the test vanishes if $h<k$. If $h=k$, fixing $k-2$
points leaves two slots in a two-dimensional space with
basis $s,t$. The products $s^2,st,t^2$ are independent
because $s/t$ is nonconstant. Vanishing on the diagonal
kills the symmetric part in these two slots, so the test
alternates in all $k$ marks.

On the sphere a fourth-order pole between an ordinary mark
and a distinguished mark of weight two contributes the vacuum
and removes both marks. After extracting all such poles, say
$j$ of them, the total pole order allowed at each remaining
ordinary mark is at most $d-2j$. Indeed weight one is absent,
so two weight-two marks have no third-order pole, and unequal
primary weights have no vacuum coupling. Since $d<2r$, at
least one ordinary mark remains. Quadratic differentials on
the sphere have degree $-4$, so the dimension with the allowed
poles is at most $\max(0,d-2j-3)<r-j$ by $d\le r+2$.
The mutual zeros therefore exclude genus zero.

In positive genus the same dimension argument gives a lower
bound on the weight lost in extracting poles. Let $h_k$ be
an upper bound for the dimension of the space of quadratic
differentials with poles of order at most $k$ at the
distinguished marks. We claim that the loss is at least
\[
                  (r-h_0)_+ + (r-h_1)_+,
                  \qquad u_+=\max(u,0).
\]
While more than $h_k$ ordinary marks remain, some ordinary
mark must have a pole of order greater than $k$ against a
distinguished mark. We extract a pole of highest such order.
Each step consumes one ordinary mark without increasing the
number of distinguished marks. There must be at least
$(r-h_0)_+$ steps costing at least one unit each, of which
at least $(r-h_1)_+$ cost a second unit.

The remaining weight is thus at most $d+h_0+h_1$. By
Riemann--Roch we may take $(h_0,h_1)=(1,\max(1,m))$ in
genus one and $(3,3+m)$ in genus two. The cusp bound of
\S\ref{new:collisions} and \eqref{geo:thresholds} give
\[
      d+h_0+h_1\ge 12\quad\text{or}\quad d+h_0+h_1\ge16,
\]
respectively. Since $d\le7$ and $m\le3$, the first inequality
is impossible and the second forces equality with $d=7,m=3$.
Equality in the loss estimate requires $r\ge h_1=6$, so
$2r+d\le19$ gives $r=6$. No pole of order greater than one
is possible. The six ordinary marks therefore alternate by
the equality case of the dimension argument.

In genus three we have $w\ge18$. Thus $r\ge6$ and the loss
is at most one, leaving at least five ordinary marks untouched.
On a general plane quartic the quadratic differentials form
the six-dimensional space of conics. Hence at most six ordinary
marks can survive, and if six survive they alternate.

To prove alternation when five survive, we fix three of them
at the coordinate points. The conics through these points have
basis $XY,XZ,YZ$. Their six symmetric products are distinct
monomials, each vanishing doubly at every fixed point.
Since the quartic is smooth there, no linear combination can
be a nonzero multiple of its equation. The products are thus
independent on the curve, and the same diagonal argument
gives alternation.

At weight nineteen, if there is no loss, we have thus proved
that $r=6$ and the ordinary marks alternate. If there are three
distinguished marks, even a single extraction leaves at least
two of any three symmetrized ordinary marks untouched. The
symmetrization therefore vanishes as required. In the remaining
cases the weight after extraction is eighteen, so the equality
case of \S\ref{geo:low} applies. Once we fix the distinguished
points in the plane, the tensor of ordinary conics is constant
on the linear system through them.

If there are at most two fixed points, we may put them in the
first two coordinate directions. Constancy and equivariance
then give invariance under $\operatorname{diag}(t,t,t^{-2})$.
A monomial of total degree eighteen, including the fixed marks,
would have to use the third coordinate six times. The fixed
marks contribute none, and the exterior powers of the six
conics allow at most four occurrences, from $XZ,YZ,Z^2$.

The only case left consists of nine marks of weight two.
The top exterior power of the six ordinary conics is trivial
under $\SL_3$, so the three distinguished points carry an
invariant of separate degree two. Evaluation on a basis
shows it is a multiple of the determinant squared, which is
symmetric in the three points.
\end{proof}

\paragraph{\emph{Applying the quotient bounds to the kernel}}
To apply Lemma~\ref{ordinary:weight} to the kernel, suppose
we have projected some disjoint pairs in $\B_{9,s}$ to
$U$ or $A$, and let $B$ be the resulting space. We choose
$r$ of the remaining letters as ordinary marks. Each fixed
pair gives a single distinguished mark when we \emph{close}
it by applying $b_3$ or $b_4$. The unused weight-two marks
are also distinguished.

We can recover each pair after closing it, since by
Lemma~\ref{sm:pair} the normalized transposes satisfy
$b_3^t b_3/\rho_3=\Pi_3$ and $b_4^t b_4/\rho_4=\Pi_4$.
By Lemma~\ref{lem:closure}, reopening maps the entire paired
span with the closed marks back into $B$ and is a left inverse
to closing on $B$. Both operations commute with every ordinary
pair projection $D_e$. Hence closing remains injective after we
quotient both spaces by the sums of the images of these projections.
The symmetry restrictions of Lemma~\ref{ordinary:weight}
therefore hold on $B/\sum_eD_e B$ whenever its hypotheses
are met. For $r\le6$ these restrictions pass to the kernel
as well, since Lemma~\ref{gap:lift} gives an injection
\[
             N/\sum_eD_e N\ \longrightarrow\ B/\sum_eD_e B,
             \qquad N=B\cap N_s.
\]

For instance, if we take all $s-4$ remaining letters as
ordinary, closing $U,A$ gives two distinguished marks of
total weight seven, while closing $U,U$ gives total weight
six. In both cases the argument applies for $s=9,10$.
For $s=7$ there are only three ordinary marks, and for $s=8$
the bound on $d$ can fail. We deal with these smaller cases
directly in the next lemma.

\begin{lemma}\label{short:ordinary}
For $7\le s\le10$ fix two disjoint pairs $U,Y$ with $Y=U,A$.
Their projected space in $N_s$ is spanned by its low pair
images on the other $r=s-4$ letters, except possibly at
$s=10,Y=A$, when the quotient alternates on those six letters.
\end{lemma}
\begin{proof}
The cases $s=9,10$ follow as above with $m=2$ and $d=6,7$.
For $s=7,8$ we again consider the projected paired space $B$
and the quotient $B/\sum_e D_eB$ on the $r=3,4$ ordinary
marks. If $y\in\{3,4\}$ is the weight of $Y$, then
$3+y+2r\le15$, so only the sphere and torus need be considered.
If a test vanished on the sphere but were nonzero on the torus,
the argument of Lemma~\ref{ordinary:weight} would give a loss
of at least $(r-1)+(r-2)$ units of weight. This leaves at most
$y+6$, below the cusp bound of twelve.

On the sphere we put the two closed marks $U,Y$ at $0,\infty$.
Since each ordinary position has a pole of order at most
three at zero, multiplying the test by $\prod_i z_i^3$
clears the poles. The mutual zeros allow us to divide by
the Vandermonde $\prod_{i<j}(z_i-z_j)$. The resulting
polynomial has degree under simultaneous scaling
\[
        y-3-2r+3r-\tbinom r2 .
\]
For four ordinary marks the degree is $y-5<0$, so the
quotient vanishes. For three ordinary marks the degree is
$y-3$, giving dimension at most one for $Y=U$ and at most
three for $Y=A$.

These last bounds leave no room for a kernel in the quotient.
Indeed, let $G_3$ be the common kernel of the three low pair
projections. Since $L_7=I_7$, every invariant with ordinary
triple in $G_3$ occurs in the reference image. These invariants
are orthogonal to the low images on the reference, and the
character calculation gives
\[
  \dim(UY\otimes G_3)^\M=1,3\qquad(Y=U,A),
\]
where only row $12$ contributes for $Y=U$, while rows $12,15$
contribute for $Y=A$, with $15$ counted twice. The reference
thus attains both bounds, so the kernel in $B$ lies in the
sum of the low images. Lemma~\ref{gap:lift} then expresses
the kernel as the sum of its own low images.
\end{proof}

\subsection{Vanishing of the kernels and the restriction on ten letters}

We turn to the low images themselves. By treating $s=7,8,9,10$
in order, we can assume at each step that $N_{s-1}=0$.
Every permitted map removing one letter then annihilates
$N_s$, since its image on $N_s$ lies in $N_{s-1}$. In
particular, we shall use \emph{lowerings} on $k$ letters.
By a lowering we mean a paired lift of a Monster intertwiner
from $(P^\natural)^{\otimes k}$ to $(P^\natural)^{\otimes(k-1)}$.

Such a map uses $2k-1$ slots. Even at the first step, before
we know uniqueness on seven letters, $L_7=I_7$ supplies a
lift of every intertwiner from four letters to three, and
each lift sends $N_7$ to zero. We combine the resulting
equations with pair and triple projections, using traces
on at most five letters to exclude nonzero solutions.

\begin{lemma}\label{steps:cubic}
We have $N_7=N_8=N_9=0$. On tensors of $N_{10}$ symmetric in four
positions, projection to disjoint $A,9$ on five other positions
is zero.
\end{lemma}
\begin{proof}
We argue by induction on $s$ from seven to ten, assuming
faithfulness at every smaller size. By Lemma~\ref{lem:closure}
paired operators on at most three letters preserve $N_s$,
while every metric contraction and every lowering on $k$
letters for $2\le k\le4$ kills it. The lowerings exist by
$L_{2k-1}=I_{2k-1}$.

Consequently only new rows can occur on blocks of at most
three letters. The metric contracts a pair to a scalar.
For any other old copy, lowering and then restoring the copy
gives its projector by the comparison on at most six letters.
In particular, channels $1,2$ vanish on every pair in $N_s$,
leaving $U,A$ as the only possible low channels.

\paragraph{\emph{Testing on at most five letters}}
To apply the quartet maps of \S\ref{eight:force} on ten
letters, we must control the genus of the resulting tensors.
For a paired quartet operator $Q$ we first form $U_fQ$,
where $U_f$ projects an output pair $f$ to $U$. This composite
has a representative of genus at most one. Closing $f$ by $b_3$
reduces the weight from $16$ to $16+7-8=15$, so
Lemma~\ref{lem:closure} and Proposition~\ref{geo:bounds}
allow us to reduce the genus to at most one. Reopening with
$b_3^t/\rho_3$ on a sphere uses one separating edge. The action
on ten letters therefore requires at most $5+1+3=9$ handles,
including the three joins after the first. Permuting external
slots gives the same bound for the transpose. Thus both maps
act on $N_s$.

On a reference quartet the common kernel of the lowerings is
precisely the sum of the new rows. We can therefore obtain
a system with only the zero solution on the reference by
adjoining equations that exclude all these rows. The following
trace argument gives the same conclusion on the candidate
even before we have proved faithfulness on eight letters.

Consider a system of equations $Q_jv=0$ on at most five
letters. Each $Q_j$ is either a lowering or a linear
combination of compositions of maps $U_fQ$, their transposes
and paired operators on at most three letters. We choose a
finite basis of tests that are real on the reference. If
their common kernel there is zero, positivity makes
$\sum_j Q_j^tQ_j$ invertible.

We can compare the traces of all powers of this sum, since
each term is a composition of the permitted operators,
possibly including lowerings followed by their transposes.
On five letters we compute the trace by starting with five
metric pairs, applying the successive operators on one side
and closing the five pairs. Lemma~\ref{lem:closure} applies
throughout, since a lowering and its transpose each have
weight at most $14$. The traces therefore agree. By Newton's
identities the characteristic polynomials agree as well,
so the sum is invertible on $V$. Any simultaneous solution
lies in its kernel and must therefore vanish, even if we
leave additional slots untouched.

\paragraph{\emph{Two skew pairs}}
Our first application excludes disjoint $U,7$ in $N_s$.
The triple matrix units allow us to take the copy of $7$
through a second $U$. On the reference, imposing the lowerings
on the resulting quartet $UU$ leaves only its new row $11$.
This row occurs once, so interchanging the two pairs acts
by a scalar. The fifth letter must therefore give row $7$
with either pair. Lemma~\ref{five:two} rules out a nonzero
solution, and the trace argument gives the same exclusion
on $N_s$.

To see why this also excludes $UUA$, keep one $U$ fixed and
consider the quartet $UA$. Any available map on this quartet
followed by projection to $7P$ must vanish, since the first
$U$ is untouched. By choosing the copy of $7$ through $U$,
we can realize these tests by forming $U_fQ$ from a paired
lift and then applying the triple projector. On the reference
the lowerings leave only the new row $18$ of $UA$, which the
units of \S\ref{eight:force} exclude. The trace argument
again gives the same conclusion on $N_s$.

A third $U$ together with a further letter could lie only
in row $7$ or $8$. Both rows admit copies through $A$, so
moving to such a copy would give the forbidden $UUA$. Thus,
once we fix $UU$, every low projection on the remaining
letters vanishes. Lemma~\ref{short:ordinary} now gives $UU=0$.

\paragraph{\emph{Two symmetric pairs}}
Once we fix a skew pair, no further $U$ can occur. We shall
need the same argument later with a different symmetry fixed,
so we allow any pair conditions or symmetries on disjoint
positions that exclude $U$ on the remaining letters.

Suppose two pairs $0=ab$ and $ij$ among those letters lie
in $A$. In addition to the lowerings, every $U_fQ$ on this
quartet must vanish, since it preserves the fixed conditions
and would produce a $U$. Here $Q$ ranges over paired lifts
of the units in Proposition~\ref{quartet:lifts}. On the
reference the units from $AP^2$ to $UP^2$ in
\S\ref{eight:force} leave just the simple row $21$ of $AA$.

On this single copy we can test both pair interchange and
the compression of a triple projection. Since
$[21:\Lambda^2 A]=0$, the system obtained by requiring skew
symmetry under pair interchange has only the zero solution
on the reference. The skew part of the candidate vector
satisfies this system and hence vanishes by the trace argument.
Thus interchange fixes the vector. Moreover, if $e_i$ projects
to row $9$ on $0,i$ through $A_0$, the compression $A_{ij}e_i$
has value $7/36$ on the reference copy by \eqref{blk:overlap}.
Adjoining the eigenvector equation first for eigenvalue $0$
and then separately for eigenvalue $1$ therefore excludes
both eigenvalues on the candidate.

With a fifth letter we can also exclude disjoint $A,9$ among
the remaining letters. As in the skew case, triple matrix
units let us take row $9$ through a second $A$. On the
reference the two pairs again force row $21$, so interchanging
them gives $9$ through either pair with the fifth letter.
Lemma~\ref{five:two} excludes a nonzero solution of this
enlarged system.

To apply these conclusions to overlapping triples, we need
to compare $e_i$ and $e_j$. On the triple $0,i$ through
$A_0$, only rows $9,10$ can occur, since rows $7,8$ admit
copies through $U$. By Lemma~\ref{sm:angle} the compressed
flips act on these two rows by $13/54$ and $-1/18$, giving
\[
          A_0 F_{bi}v=-v/18+(8/27)e_i v\qquad(A_0v=v).
\]
If also $A_{ij}v=v$, invariance under the interchange
$(ai)(bj)$ gives $F_{ai}v=F_{bj}v$. Since $F_{ai}v=(ab)F_{bi}v$
and $A_0(ab)=A_0$, we can apply $A_0$ to this equality and
compare the two compressed flips to obtain
\[
                         e_i v=e_j v .
\]

\paragraph{\emph{One skew pair fixed}}
We apply the symmetric pair argument with one $U$ fixed,
using $UU=0$. After fixing $A_0$ as well, we consider the
subspaces $L_f=A_f(UA_0N_s)$ for pairs $f$ of the remaining
$s-4$ letters. The exclusion of disjoint $A,9$ gives
$A_f e_i=e_i A_f=0$ whenever $i\notin f$.

The equality just proved lets us distinguish these subspaces
even when the pairs overlap. For $k\in f$, the map $A_f e_k$
is injective on $L_f$ by the exclusion of eigenvalue zero.
It kills every $L_g$ with $g\ne f$. This is immediate if
$k\notin g$, since $e_k L_g=0$. If $k\in g$, we can replace
$e_k$ on $L_g$ by the projection for the other endpoint of
$g$, which lies outside $f$. Hence $\sum_f L_f$ is direct.
For disjoint $f,g$ the projections commute, so $A_f A_g=0$
because their images intersect trivially.

Now let $v\in L_{ij}$ and put $w=e_i v=e_j v$. Interchanging
$i,j$ fixes $v$ and exchanges the two expressions for $w$.
Thus $w-v$ is symmetric in $i,j$. By Lemma~\ref{short:ordinary}
it belongs to $\bigoplus_f L_f$ even for $s=10$, since its
class in the alternating quotient must vanish. Both $e_i$ and
$e_j$ kill $w-v$ by idempotence. Applying $A_f e_k$ with
$k\in f\cap\{i,j\}$ therefore eliminates every component
meeting $ij$. The disjoint components are killed by $A_{ij}$,
so $A_{ij}(w-v)=0$. We have obtained $A_{ij}e_i v=v$, and
the exclusion of eigenvalue one forces $v=0$. This proves
$UAA=0$.

\paragraph{\emph{Vanishing on seven, eight and nine letters}}
For $7\le s\le9$ we can remove the fixed pairs in turn.
With $UA$ fixed, the identities $UU=UAA=0$ leave no low image on the
remaining letters, so Lemma~\ref{short:ordinary} gives $UA=0$.
With only $U$ fixed we distinguish one more letter, leaving
$r=s-3$ ordinary letters and $d=5$. All low projections on
these letters now vanish, so Lemmas~\ref{ordinary:weight}
and \ref{gap:lift} give $U=0$.

The symmetric pair argument consequently applies without
any auxiliary conditions. With $A_0$ fixed, write
$L_f=A_f(A_0N_s)$. Distinguishing one letter $i$ among the
other $s-2$ gives $r=s-3$, $d=6$ and $m=2$. The same lemmas
show that the $L_f$ with $i\notin f$ span $A_0N_s$. Since
$e_i$ kills each of them, it vanishes on $A_0N_s$. Since
$i$ was arbitrary and $A_{ij}e_i$ is injective on $L_{ij}$,
every $L_{ij}$ vanishes. These spaces span $A_0N_s$, so
$A_0N_s=0$.

We have now excluded all low projections and may take any
six letters as ordinary. The quotient estimate gives
$N_7=N_8=0$. For $s=9$ it gives alternation on the six
ordinary letters and symmetry on the other three. Any pair
can lie in either set, so each transposition acts by both
signs, forcing $N_9=0$.

\paragraph{\emph{The restriction on ten letters}}
For $s=10$ the exceptional quotient of
Lemma~\ref{short:ordinary} can occur. Since $UU=UAA=0$,
fixing $UA$ forces alternation on the other six letters.
This suffices in the presence of four symmetric letters.

Indeed, suppose a $U$ pair occurs with four further symmetric
letters. Taking six ordinary positions including these four
gives $d=7,m=3$. By Lemmas~\ref{ordinary:weight} and
\ref{gap:lift}, symmetry on the four puts the vector in the
sum of the $UA$ images. Symmetrizing again on the four kills
each summand, since at least two of these letters lie outside
$A$ and alternate. Hence fixing four symmetric letters excludes
$U$ on the other six. The symmetric pair argument then excludes
disjoint $A,9$ there, as required.
\end{proof}

The next section will require an inclusion of images for
a map from five letters to four. The map itself uses nine
positions, but an endomorphism of its source would use ten.
Factoring through the common target lets us express the
inclusion by an identity within the range of faithfulness.

\begin{proposition}\label{sm:eight}
Identities of paired tensors on at most nine positions transfer
from the reference to $V$. Moreover, for paired maps
$X,Y$ real on the reference, with common target on at most
four letters, the inclusion
$\im X\subset\im Y$ transfers if $X$ takes at most five input
letters and $Y$ at most four. In this case one can write
$X=YQ$ with $Q$ paired.
\end{proposition}
\begin{proof}
The first assertion follows from Proposition~\ref{sm:seven}
and Lemma~\ref{steps:cubic}. It also applies block by block to
direct sums of tensor powers and their symmetric parts.

On the positive real form of the reference, $YY^t$ has image
$\im Y$. Choose a polynomial $h$ that agrees with the reciprocal
on the nonzero spectrum of $YY^t$ and vanishes at zero. Then
$YY^t h(YY^t)$ is the orthogonal projection onto $\im Y$.
By the assumed inclusion this projection fixes $X$, so
$X=YQ$ on the reference with $Q=Y^t h(YY^t)X$. The intermediate
operators on the target use at most eight letters, and the
compositions with $X$ at most nine. Lemma~\ref{lem:closure}
therefore makes all the maps paired, so the identity transfers
to the candidate.
\end{proof}

\section{An exchange identity for the tenth moment}\label{proj:main}

Split a product of ten letters into two groups of five.
If we can replace either group by a polynomial of degree at
most four, the first nine moments will suffice to evaluate the
product. We can already test a proposed replacement against
any polynomial of degree at most four, since each test involves
at most nine letters.

These tests give a symmetric pairing of quintets. We use it
to prescribe the tenth moment only when one quintet contains
a pair in channel $A$. Lemma~\ref{steps:cubic} on $N_{10}$
will give the exchange identity that makes these prescriptions
compatible. Section~\ref{blk:coordinates} shows how they
determine a symmetric extension in every higher degree.

\subsection{Testing against quartets}

We regard a letter $a\in P$ as the linear polynomial
$x\mapsto(a,x)$ and adjoin a formal letter $1$ representing
the constant polynomial one. With $P_0=\C1\oplus P$, a word
of length $s$ is a symmetric product in $\Sym^s P_0$.
We denote the symmetric product by $\odot$ and usually omit
the symbol, writing products of words as products of polynomials. Triples, quartets and quintets have lengths
three, four and five respectively, counting all copies of $1$.
Padding each homogeneous term to length $s$ gives the identification
\[
       \Sym^s P_0=\bigoplus_{j=0}^s 1^{s-j}\Sym^j P
             \ \cong\ \bigoplus_{j=0}^s\Sym^j P .
\]
For example, the quartet $1\odot a\odot b\odot c$ represents
the cubic $abc$. We equip each homogeneous summand with its tensor product
form, take the summands to be mutually orthogonal and use
the resulting form to identify the space with its dual.

In each theory let $M_j^0$ be the corresponding component of
the paired moment of degree $j$ from Proposition~\ref{sm:ninth},
with $M^0_0=1$. These components define a single linear functional
$M^0$ on polynomials of degree at most nine by
\[
       M^0(a_1\cdots a_j)
          =(M^0_j,a_1\otimes\cdots\otimes a_j),\qquad a_i\in P .
\]
We write $M_9$ for this functional on words of length nine.
Since padding does not affect its value, $M_9$ determines
$M^0$ in every degree up to nine.

For $s\le5$ the map $D^-_s\colon\Sym^s P_0\to(\Sym^4 P_0)^*$
records the tests of a word $f$ against all quartets $h$ by
\begin{equation}\label{blk:lower}
                D^-_s(f)(h)=M^0(fh).
\end{equation}
In the reference, let $\mathrm{ev}_s$ denote evaluation of
words of length $s$ at the points $x_a$ of the orbit. With
respect to the averaged inner product of \S\ref{sm:orbit}, we have
$D^-_s=\mathrm{ev}_4^t\mathrm{ev}_s$. Two evaluations give the
same tests precisely when their difference is perpendicular to
the space of quartic evaluations. Thus $D^-_s(f)$ determines
exactly the orthogonal projection of $\mathrm{ev}_s(f)$ onto
that space. Every such projection is the evaluation of a quartet.
Conversely, padding a quartet gives a quintet with the same
evaluation. Hence $\im D^-_5=\im D^-_4$ in the reference.

Since the blocks of $D^-_5,D^-_4$ are moments, both maps are
paired. Proposition~\ref{sm:eight} therefore gives a paired
reduction $Q$ from quintets to quartets satisfying
\[
                D^-_4 Q=D^-_5,\qquad Q(1g)=g .
\]
The second identity fixes $Q$ on padded quintets, so only
the homogeneous summand of degree five requires a choice of
factorization.
Any two choices of $Q(B)$ differ by an element of $\ker D^-_4$.
For quintets $B,C$ we obtain the pairing
\[
          L(B,C)=M^0(Q(B)C)=M^0(Q(B)Q(C)).
\]
The second equality follows by testing the reduction of $C$
against the quartet $Q(B)$. Thus $L(B,C)=L(C,B)$. This symmetry
interchanges whole blocks of five. It gives no reason to expect
symmetry in all ten letters. Indeed, in the reference the
projection onto quartic evaluations discards the component in
row $35$.

The first expression for $L$ shows that on ten unpadded letters
it belongs to $T$ by Lemma~\ref{lem:closure}. Indeed, the contribution of the degree-$j$ part of $Q(B)$
is obtained by joining two tensors, each on $5+j$ letters,
along $j$ positions. For $j=0$ we use a vacuum join.

The same reduction allows us to use quartet tests inside longer
words. In any four positions $M_9$ vanishes on $\ker D^-_4$,
since we may replace the complementary quintet by its quartet.
It follows that for a letter $i$ and a quartet $g$, the class
of $Q(ig)$ modulo $\ker D^-_4$ depends only on $D^-_4(g)$.
Indeed, if $D^-_4(g)=0$, then for every quartet $h$ we have
\[
  D^-_4(Q(ig))(h)=M^0(g\,ih)=M^0(g\,Q(ih))=0 .
\]
Thus if two quartets agree in every test, they still agree
after we adjoin one letter and reduce by $Q$. We have yet to
show that multiplication by an arbitrary polynomial preserves
the quartet relations.

\subsection{An exchange on two pairs}

The symmetric channel $A=\im\Pi_4\subset\Sym^2P$ gives a space
of quadratic polynomials. We say that a quintet \emph{contains
an $A$ pair} if it has the form $pS$ with $p\in A$ and $S$ a
triple. We seek an extension of $M_9$ in which we may replace
every such quintet by $Q(pS)$.

The word $ijpq h$, with letters $i,j$, pairs $p,q\in A$ and a
quartet $h$, admits two such reductions. Reducing $ipq$ gives
$M_9(Q(ipq)jh)$, while reducing $jpq$ gives $M_9(Q(jpq)ih)$.
The difference between the two values is the case $g=pq$ of
\[
          \delta_{ij}(g,h)=L(ig,jh)-L(jg,ih).
\]
For arbitrary quartets $g,h$ this difference depends only on
$D^-_4(g),D^-_4(h)$ by the preceding calculation. It vanishes
if any letter is $1$, since both terms then evaluate the same
word under $M_9$.

Here we exchange $i$ and $j$ between the two quintets while
keeping $g$ and $h$ fixed. The symmetry of $Q$ only allows
permutations within a quintet. The next lemma justifies the
exchange between quintets when $g$ is a product of two $A$ pairs.

\begin{lemma}\label{direct:pair}
For $p,q\in A$ we have $\delta_{ij}(pq,h)=0$.
\end{lemma}
\begin{proof}
First fix one $A$ pair $p$. To interpret an expression
involving $p$ as a tensor on ten letters, we precompose with
the projection $A_p$ onto $A$ in the two slots occupied by $p$.
We leave the letters $k,l$ of the second pair free for the
moment. Symmetry of $L$ within each quintet gives
\[
 \delta_{ij}(pkl,h)=\delta_{il}(pkj,h)+\delta_{lj}(pki,h)
\]
by cancellation. In each term on the right, one of $k,l$ has
moved out of the quartet containing $p$.

On unpadded words each of these differences belongs to $N_{10}$.
To see this, recall that the only row missing from quartic
evaluation on the reference is $35$. The character calculation shows that row $35$ is absent from
$A\otimes P^{\otimes3}$. Thus for a quintet $B$ containing
$p$, the projection $\mathrm{ev}_4(QB)$ equals
$\mathrm{ev}_5(B)$. Hence $L(B,C)$ averages the product of the
two evaluations even if $\mathrm{ev}_5(C)$ has a component in
row $35$. Both terms of each difference therefore agree with the tenth
moment of the reference orbit.

In the first term on the right, the quartet containing $p$ is
$pkj$. Let $J_{p,j}$ select row $9$ on the triple formed by
the two slots of $p$ and the slot $j$. We claim that
\[
           \im D^-_4 A_p(I-J_{p,j})\subset\im D^-_3 ,
\]
where we multiply the four inputs as polynomials after applying
the operators. In the reference, only $R$ and $W$ first appear in degree four. By \S\ref{sm:orbit}, $A_p$ kills
$W$ and $A_pR$ lies in row $9$ on $p,j$. Thus the transposed
operator $(I-J_{p,j})A_p$ kills both $R$ and $W$. The image of
$A_p(I-J_{p,j})$ is therefore perpendicular to both, so the resulting
quartets evaluate in degree at most three. This proves the
inclusion on the reference, and Proposition~\ref{sm:eight}
transfers it to the candidate.

The part outside row $9$ consequently has the same tests as a
quartet padded with $1$ and contributes zero to $\delta$.
The first term on the right is therefore supported on row $9$
in the triple formed by $p$ and $j$. The same argument applies
to the second term with $i$ in place of $j$. In both terms the pair $kl$ is disjoint from the
indicated triple and from the four symmetric letters of $h$.
We may therefore project $kl$ to $A$ while preserving both
conditions. Both projected terms still belong to $N_{10}$ and hence
vanish by Lemma~\ref{steps:cubic}. Projecting the left-hand
side now gives the desired identity by linearity in the
second $A$ pair.
\end{proof}

\section{Extending the moments}\label{blk:coordinates}

Lemma~\ref{direct:pair} compares two reductions of a word
containing two $A$ pairs. To apply it to an arbitrary word, we first show that in every
quartet test we can replace a padded triple by a sum of products
of two pairs of a prescribed kind. We can then choose any three
positions in the word and perform two quintet reductions in
each summand, one for each pair.

The replacement adds one letter and each reduction removes
one. The resulting word is therefore one letter shorter than
the original, so we know its moment by induction. We must show
that the value depends neither on the triple we chose nor on
how we expressed it in pairs. Comparing two disjoint triples
will establish this independence and allow us to carry the
exchange identity over to the next degree.

\subsection{A triple from two pairs}

We allow both $A$ pairs and pairs padded with $1$. Their span
\[
          E=1\odot P_0+A\ \subset\ \Sym^2P_0
\]
is the space of \emph{low pairs}, whose elements we denote by
$p,q,r$. Here we work in the padded symmetric square. The projections
$D_e$ used earlier acted on the full tensor square and also
included the skew channel $U$. All arguments on words
extend by multilinearity.

For the induction we need to replace any quartet containing
one low pair by a sum of products of two low pairs with the
same tests. This includes the padded quartet $1I$ for every
triple $I$. In both theories the required equality is
\begin{equation}\label{iter:range}
        D^-_4(E\cdot\Sym^2P_0)=D^-_4(E\cdot E),
\end{equation}
where products denote linear spans. Both sides are images of
paired maps on two pairs of inputs. We project the indicated
pairs onto $E$ before multiplication. By
Proposition~\ref{sm:eight} it suffices to prove the equality
on the reference.

In the reference the left-hand side has no component in $W$. Indeed, a harmonic
quartet is orthogonal to every quartet containing an $A$ pair,
and row $34$ is absent in lower degrees. The only other row that first appears in degree four is row
$21$. By \eqref{sm:masses} and irreducibility, products of two
$A$ pairs span this component after projection. The filtration
by degree on the orbit therefore leaves us with one task.
We must express every cubic on the orbit as a sum of products
of two low pairs.

In this calculation $\equiv$ denotes equality of functions on
the orbit modulo the \emph{linear span} of these products.
Padding puts every term of degree at most two in this span.
By polarization it suffices to treat the cube of a linear
form $a=(x,y)$, where $y\in P$ is fixed and $x$ varies over
the shifted orbit.

Recall $s_5=-1024$ and $t=1/48$ from \S\ref{sm:orbit}.
With $\tau_x$ restricted to $P$, the matrix
$D=D_x=xx^t-\tau_x/s_5$ has entries represented by low pairs.
Indeed, $\mathrm{id}+S/1024$ kills channel $5$, and
\eqref{eq:shift} makes the projections of $x^{\otimes2}$ on
$1,2$ constant and linear respectively. It follows that
$(y,m(Dy,Dy))$ is a sum of products of low pairs. Expanding
$Dy=ax-\tau_x y/s_5$ in this expression gives
\[
\begin{aligned}
 0 &\equiv (y,m(Dy,Dy))\\
   &\equiv \mu a^3-2a(y,L_x\tau_x y)/s_5\\
   &\equiv \mu a^3-2ta(y,\tau_x y)/s_5
     \equiv(\mu-2t)a^3 .
\end{aligned}
\]
The term involving two copies of $\tau_x y$ drops out because
$m(\tau_x y,\tau_x y)=\tau_x m(y,y)$ has degree at most two
in $x$ by \eqref{axis:involution}. In the mixed term we use
$L_x\tau_x=L_x+t(\tau_x-I)$, since $L_x$ acts by $t$ on
the $(-1)$-eigenspace of $\tau_x$. After multiplication by $a$
the terms involving $L_x$ and $I$ alone still have degree at
most two. The last congruence follows from
$a(y,\tau_x y)/s_5=a^3-a(y,Dy)$, since $a(y,Dy)$ is a product
of low pairs. As $\mu-2t=15/8$, the cube belongs to the
required span, proving \eqref{iter:range}.

Applying \eqref{iter:range} to $1I$ gives an element
$\sum p\otimes q$ of $E\otimes E$ whose image under multiplication
agrees with $1I$ in every quartet test. We call this element a
\emph{presentation} of the triple $I$ and write it as
$\sigma(I)=\sum pq$, keeping track of both factors in each summand. Its product satisfies
$\sum pq-1I\in\ker D^-_4$. Since $M_9$ vanishes on this kernel
in any four positions, we may multiply by a letter $i$ and
test against any quartet to obtain
\begin{equation}\label{iter:replace}
              \sum D^-_5(pqi)=D^-_4(Ii)\qquad(i\in P_0),
\end{equation}
where the padding in $1I$ has no effect on the right.

By choosing presentations for a basis of triples and extending
linearly, we can make $\sigma$ linear in $I$. For a triple of the form $I=pj$ we also
have the special presentation $p(1j)$. We will use this presentation once we have shown that the
result is independent of the choice.

\subsection{Extending the functional by one degree}

Write $|B|$ for the length of a padded word $B$. In this
argument $I,S,U$ denote triples and $i,j,b$ single letters.
We start with a symmetric functional $M_k$ on words of length
$k\ge9$. We say that $M_k$ \emph{respects $D^-_4$} if it
vanishes on $\ker D^-_4$ in any four positions. Equivalently,
we may replace any four letters by a quartet with the same
tests without changing the value of $M_k$.

Assume that $M_k$ respects $D^-_4$. We also need the freedom
to choose the three letters that accompany a low pair in a reduction.
For each low pair $p$, triple $S$ and word $B$ of length
$k-4$, we require that
\begin{equation}\label{iter:one}
                 F_p(SB)=M_k(Q(pS)B)
\end{equation}
be symmetric in all the letters of $S,B$ for fixed $p$.
We call the letters in $S$ and $B$ the \emph{ordinary letters}. Symmetry within $S$ and
within $B$ is automatic, so it remains to exchange a letter
$i$ of $S$ with a letter $j$ of $B$. For this it suffices to
check the following identity for every word $H$ of length $k-5$.
\begin{equation}\label{iter:criterion}
       M_k(Q(pqi)jH)=M_k(Q(pqj)iH) \qquad(p,q\in A).
\end{equation}

Indeed, for $S=abi$ the two values we compare depend on $pab$
only through $D^-_4(pab)$. This follows from the property of
$Q$ proved in \S\ref{proj:main} and the assumption that $M_k$
respects $D^-_4$. By \eqref{iter:range} we may therefore
replace $pab$ by a sum of products of two low pairs. In a
summand with a padded pair, write the product as $1G$ with
$G$ the other three letters. Then $Q(i1G)=iG$, and the
exchange follows from symmetry of $M_k$. By linearity the
remaining terms have both pairs in $A$ and give
\eqref{iter:criterion}.

At $k=9$ we already know that $M_9$ respects $D^-_4$.
Here $H$ is a quartet and $M_9(Q(pqi)jH)=L(ipq,jH)$, so
\eqref{iter:criterion} is precisely Lemma~\ref{direct:pair}.

\begin{lemma}\label{iter:extend}
Under these hypotheses $M_k$ extends to a symmetric $M_{k+1}$
satisfying the same conditions, with
\[
               M_{k+1}(pSB)=M_k(Q(pS)B).
\]
\end{lemma}
\begin{proof}
Since $F_p$ is symmetric in its ordinary letters, we can put
any four of them outside the triple used in \eqref{iter:one}.
There $M_k$ respects the quartet tests, so $F_p$ respects
$D^-_4$ on every quartet. This lets us perform a second
reduction. For fixed low pairs $p,q$ and triples $S,U$ define
\[
 F_{pq}(S U J)=F_p\big(Q(qU)S J\big)
         =M_k\big(Q(pS)Q(qU)J\big),\qquad |J|=k-8 .
\]
With $Q(qU)$ fixed, the symmetry of $F_p$ in \eqref{iter:one}
allows every permutation of the letters of $S,J$. With $Q(pS)$
fixed, the symmetry of $F_q$ does the same for $U,J$.
Since $k\ge9$, the word $J$ contains a letter $b$ common to
both sets of positions. For $s$ in $S$ and $u$ in $U$ the
transposition $(s\,u)$ is $(s\,b)(u\,b)(s\,b)$. Hence all
ordinary letters are interchangeable.

In particular, since $|SJ|=k-5\ge4$, we can place any quartet
outside $U$ in the expression using $F_p$. This shows that
$F_{pq}$ also respects $D^-_4$. Interchanging $S,U$ in the
expression using $M_k$ gives $F_{pq}=F_{qp}$.

To compare two presentations we need to exchange four low
pairs $p,q,r,t$. Let $b$ be a letter and $J'$ a word of
length $k-9$. In the expression for $F_{pq}$ in terms of $F_p$
we can now use any ordinary triple. Using $S$ for $F_{pq}$
and $tb$ for $F_{pr}$ gives
\[
 \begin{aligned}
 F_{pq}\big(Q(rt b)S J'\big)
        &=F_p\big(Q(rt b)Q(qS)J'\big)\\
        &=F_{pr}\big(t b\,Q(qS)J'\big).
 \end{aligned}
\]
The left side is unchanged by $(p,q)$ since $F_{pq}=F_{qp}$,
and by $(r,t)$ within $Q$. The last expression also allows
$(p,r)$. Together these transpositions generate all permutations
of the four pairs.

We can now define the moment of a word of length $k+1$.
Choose three positions to form $I$ and write the remaining
word as $BS$ with $|B|=k-5$. For now, fix a linear choice
of presentation $\sigma(I)=\sum pq$ and set
\begin{equation}\label{iter:glue}
            M_{k+1}(I B S)=\sum_{\sigma(I)} F_{pq}(B S).
\end{equation}
By symmetry of $F_{pq}$ the only choices that can affect the
answer are $I$ and its presentation. To compare with a disjoint
triple $I'$, we may therefore arrange the remaining letters
so that $B=I'bJ'$. For any presentation $\sigma(I')=\sum rt$,
\eqref{iter:replace} gives
\[
             D^-_4(I'b)=\sum D^-_4 Q(rt b).
\]
Since $F_{pq}$ respects $D^-_4$, we can replace $I'b$ in
\eqref{iter:glue} by the sum of the quartets $Q(rt b)$.
Exchanging the four pairs changes each term to one with
$F_{rt}$ acting on $Q(pq b)S J'$. We can now undo the
substitution for $I$, obtaining exactly the prescription
with $I'$ as the chosen triple.

Any two triples occupy at most six positions, so even when
they overlap we can compare each with a third triple disjoint
from both. Similarly, two presentations of the same triple give the same
value, since we can compare both with a fixed presentation of
a disjoint triple. This proves that $M_{k+1}$ is well defined and symmetric.
It respects $D^-_4$ on any quartet because we can choose $I$
outside that quartet and use the corresponding property of
$F_{pq}$.

For $I=pi$ we are now free to use the presentation $p(1i)$.
Since $Q((1i)S)=iS$, we have $F_{p,1i}(T)=F_p(iT)$ for every
word $T$ of length $k-2$. This gives the asserted value on a
word with a low pair. Taking $p=1j$ recovers the original
functional, since $M_{k+1}(1B)=M_k(B)$ for every $|B|=k$.

It remains to prove the exchange identity in degree $k+1$. For a word $H=ISJ'$
of length $k-3$ the same comparison of presentations gives
\[
 \begin{aligned}
 M_{k+1}(Q(pq i)H)
   &=\sum_{\sigma(I)} F_{rt}(Q(pq i)S J')\\
   &=\sum_{\sigma(I)} F_{pq}(Q(rt i)S J')= F_{pq}(iH),
 \end{aligned}
\]
where $\sigma(I)=\sum rt$. The second equality exchanges the
four pairs, and the last uses \eqref{iter:replace} to restore
$Ii$. Writing $H=jH'$ with $|H'|=k-4$, we see that symmetry of
$F_{pq}(ijH')$ in $i,j$ proves \eqref{iter:criterion} in the
next degree.
\end{proof}

\paragraph{\emph{The first step, from nine to ten}}
For ten letters $x_1,\ldots,x_{10}$ let
$I=x_1x_2x_3$, $I'=x_4x_5x_6$, $b=x_7$ and $S=x_8x_9x_{10}$.
Here $J$ consists of the single letter $b$ and $J'$ is empty.
In the expression
\[
 F_{pq}(I'bS)=M_9\big(Q(pI')Q(qS)b\big)
\]
the letter $b$ lets us exchange letters between $I'$ and $S$.
Writing the same value as $F_p(Q(qS)I'b)$ shows how $b$
also completes the quartet $I'b$ on which we can use the
presentation of $I'$. For $\sigma(I)=\sum pq$
and $\sigma(I')=\sum rt$ the two choices of triple give the
same tenth moment by the calculation
\[
\begin{aligned}
 \sum_{p,q}F_{pq}(I'bS)
   &=\sum_{p,q,r,t}F_{pq}\big(Q(rtb)S\big)\\
   &=\sum_{p,q,r,t}F_{rt}\big(Q(pqb)S\big)
     =\sum_{r,t}F_{rt}(IbS).
\end{aligned}
\]
The sums run over the indicated presentations. The outer
equalities use \eqref{iter:replace} and $D^-_4Q=D^-_5$ in
opposite directions. The middle equality exchanges the four
low pairs.

\subsection{The polynomial relations}

Iterating Lemma~\ref{iter:extend} from $k=9$ gives a linear
functional $M$ on the polynomial ring $\Sym P$. To evaluate
a polynomial, we pad it to any length $k$ at least nine and
at least its degree, then apply $M_k$. Compatibility under
padding makes the value independent of $k$ and gives $M(1)=1$.

We can now impose the quartet relations and the allowed quintet
reductions as polynomial identities. From now on, $\F$ denotes the resulting quotient algebra.
We write $\mathbb R^\Omega$ for the space of functions on the
reference orbit that we previously denoted by $\F$.
If $\mathcal I$ is the ideal generated by the relations, then
\[
    \F=\Sym P/\mathcal I,\qquad
    \mathcal I=\big(\ker D^-_4,\ pS-Q(pS): p\in E,\ S\in\Sym^3P_0\big)
\]
where each padding letter represents the constant $1$. To see that $M$ descends
to $\F$, take any polynomial multiplier and choose $k$ large
enough to pad it to length $k-4$. The quartet condition on
$M_k$ makes every such multiple of an element of $\ker D^-_4$
vanish under $M$. For a multiple of $pS-Q(pS)$, the formula
for $M_{k+1}$ in Lemma~\ref{iter:extend} gives the same value
on the two products.

Let $C\subset\F$ be the image of the padded quartets. It also
contains every quintet with a low pair. By construction the
map from quartets to $C$ kills $\ker D^-_4$. Conversely, any
quartet vanishing in $\F$ pairs to zero with every quartet
because $M$ descends, so it belongs to $\ker D^-_4$ by
\eqref{blk:lower}. Thus the kernel is exactly $\ker D^-_4$.
Adjoining the quintet relations has introduced no further
relations in degrees at most four.

It follows that $(g,h)\mapsto M(gh)$ is nondegenerate on $C$.
We can therefore test equality in $C$ by pairing with arbitrary
quartets, and in $C\otimes C$ by testing in both factors.
For a word of length at most five, testing against a quartet
requires only the first nine moments.

\section{Recovering the orthogonal pair}\label{short:skew}

We can now answer the question that motivated the extension
of the moments. Do all the polynomial relations have a common
zero? We need the full functional $M$ to prove that they do.
Once we have
the points, the first nine moments suffice to recognize the
Ising vectors and find a pair with zero inner product.
To deduce orthogonality from that scalar equality, we will
use a different average in which every point has equal weight.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Since $M$ annihilates $\mathcal I$ and $M(1)=1$, the ideal
$\mathcal I$ is proper. The Nullstellensatz therefore gives a
common zero in $P$ of its generators, where we identify $P$ with
its dual by the form. Equivalently, we have a point of $\F$,
that is, a unital $\C$-algebra map $\F\to\C$.

We can recognize the Ising vectors at all such points at once
by working in the quotient algebra itself.

Let $x\in P\otimes\F$ denote the vector of coordinate functions,
so $(a,x)$ is the class of the linear polynomial defined by
$a\in P$. Set $e=u/24+x$. If we prove \eqref{eq:nulltests} in $\F$,
then evaluation at any point gives an Ising vector. Testing
either quadratic in \eqref{eq:shift} against a quartet uses
at most six letters. The tests vanish in the reference, so the
comparison for up to six inputs shows that they vanish in the
candidate as well. Nondegeneracy on $C$ now implies both
quadratic equations. The argument
of \S\ref{sec:recognition} applies over any commutative coefficient
algebra, so $s(e)\in U_6\otimes\F$.

By \eqref{low:span} and nondegeneracy of $U_6$ it suffices to
show for all $p,a,b\in P$ that
\[
       (p_{(-2)}a_{(0)}b,s(e))=(b,a_{(2)}p_{(4)}s(e))=0 ,
\]
where the first equality uses $p_{(d)}^t=p_{(2-d)}$.
Substituting $l_{-j}=L(-j)/48+x_{(1-j)}$ expresses the coefficients of degree
$r\le3$ in $x$ as sphere tensors with $r$ coordinate letters
and at most three test letters. The Virasoro relations
and $[L(k),p_{(d)}]=(k+1-d)p_{(k+d)}$ allow us to move negative Virasoro
modes to the primary on the left and the rest to the vacuum
on the right. The remaining mode products are coefficients
of the corresponding sphere correlations.

Pairing with a quartet of degree $j\le4$ contracts the $r$
coordinate letters of each sphere coefficient against $M^0_{r+j}$.
Both inputs and the output have at most seven letters, so the
sum over $r$ is paired by Lemma~\ref{lem:closure}. On the reference
this sum vanishes by evaluation at the Ising vectors. It therefore
vanishes on the candidate by Proposition~\ref{sm:eight}.
Since the quartet was arbitrary and each polynomial tested has
degree at most three, nondegeneracy on $C$ and \eqref{low:span}
give $s(e)=0$. Theorem~\ref{th:recognition} now identifies every
point with an Ising vector.

We next show that each point is isolated and simple. A tangent
vector at $x$ is an element $b\in P$ for which $x+\epsilon b$
satisfies the defining equations over $\C[\epsilon]/(\epsilon^2)$.
Taking the coefficients of $\epsilon$ in the two quadratics
$(e,e)=1/4$ and $e^2=2e$ gives $(b,e)=0$ and $eb=b$.
Since $l_1b\in V_1=0$ and $l_2b=(e,b)\mathbf1=0$, and higher modes
vanish by weight, all positive $l_n$ kill $b$. The cubic identity on highest-weight vectors
in \S\ref{sec:recognition} rules out $1$ as an eigenvalue
of $l_0=R_e$ on this subspace. Thus $b=0$.

Let $\mathfrak m$ be the maximal ideal in the local ring at
$x$. The tangent space is dual to $\mathfrak m/\mathfrak m^2$,
so its vanishing gives $\mathfrak m=\mathfrak m^2$. Nakayama's
lemma then gives $\mathfrak m=0$. Every localization at a maximal ideal is
therefore a field. Since $\F$ is a finitely generated complex
algebra, it is reduced and zero-dimensional. It follows that
$\F$ is the algebra of all functions on a finite set $\Omega'$
of distinct points.

\paragraph{\emph{From one point to a pair}}
We can now interpret identities in $\F\otimes\F$ as identities
of functions on $\Omega'\times\Omega'$. For $x,b\in\Omega'$ let $e=u/24+x$, $f=u/24+b$ and put
\[
        z=1024(e,f),\qquad y=z^2+1024(f,\tau_x f),
\]
where $\tau_x$ is the Miyamoto involution of $e$.
Since the calculation of \eqref{axis:involution} uses only the
Ising spectrum, it applies to these vectors as well. In particular, \eqref{axis:four} expresses
$y$ in terms of $(x^{\otimes2},\Pi_4 b^{\otimes2}),1,z$
with the same coefficients as on the reference.

We can therefore test the equations $F(z,y)=0$ and $a(z)y=b(z)$
of \S\ref{sm:orbit} in $\F\otimes\F$. Here $b(z)$ denotes the
polynomial in the second equation, while $b$ denotes the point.
By \eqref{axis:four} every term belongs to $C\otimes C$.
Indeed, only $yz^3$ reaches degree five in either variable,
and its degree-five part contains an $A$ pair on each side
from $\Pi_4$, so the quintet reduction applies.

Testing against a quartet on each side contracts two original
moments of at most nine letters each. We apply the indicated
pair projections before contracting, leaving at most eight
letters. Lemma~\ref{lem:closure} thus gives a paired tensor
for each equation. The values in the table of \S\ref{sm:orbit} show that both
tensors vanish in the reference. By Proposition~\ref{sm:eight}
they also vanish in the candidate.
Nondegeneracy on $C\otimes C$ proves both equations.

The two equations tell us which values of $z$ are possible.
To decide whether zero actually occurs, it is enough to separate
it from the other seven values. We do this with the polynomial
\[
     p(Z)=\prod_{r\in\{4,5,6,8,13,32,256\}}(1-Z/r).
\]
For instance, the factor $1-Z/4$ vanishes on both $3C$ and
$4B$, since both have $z=4$. All seven factors equal one on
$2B$, so on the reference orbit $p(z)$ is the indicator
function of the pairs of type $2B$.

The functional $M\otimes M$ acts on a product $g(x)h(b)$
by $M(g)M(h)$. Since $z=1024((x,b)+1/192)$, its value on
$p(z)$ is determined by
\[
 (M\otimes M)\big((x,b)^j\big)=(M_j^0,M_j^0)
                         \qquad(0\le j\le7).
\]
These complete contractions agree in the two theories. On the
reference they give $(M\otimes M)(p(z))$ as the positive
proportion of ordered pairs of type $2B$. Consequently
$(M\otimes M)(p(z))\ne0$ on the candidate as well, without
any assumption of positivity on $M$. Thus $p(z)$ is nonzero
in $\F\otimes\F$, the algebra of functions on
$\Omega'\times\Omega'$. At any pair where it is nonzero we
have $(e,f)=0$.

\paragraph{\emph{A real form in weight two}}
For this pair the identity $(f,R_e f)=2(e,f)$ will yield
$ef=0$ once we have a positive inner product for which $R_e$
is positive semidefinite. We shall obtain the inner product
by averaging over $\Omega'$. The key to this averaging argument
is that the matrices $xx^t$ for $x\in\Omega'$ span $\Sym^2P$.

In the reference, evaluation on the orbit is injective on
homogeneous quadratics. Indeed, channels $4$ and $5$ account
for the degree-two part of the filtration, while the metric
and $m^tP$ give the constants and linear functions by
\eqref{eq:shift}.
The operator $M_4^0$ on $\Sym^2P$ is the Gram operator of this
evaluation for the averaged inner product on the orbit. Positivity
on the reference makes it invertible, and comparison on four
letters transfers a polynomial inverse to the candidate.

A homogeneous quadratic vanishing on $\Omega'$ pairs to zero
with every quadratic under $M$, so invertibility forces it to
be zero. Evaluation at $x$ pairs the coefficient tensor with
$xx^t$, proving the spanning claim by duality. In particular
the points span $P$. Applying the invertible operator $S$ of
\eqref{axis:involution} to the spanning tensors shows that the operators
$\tau_x|_P=S(x^{\otimes2})$ span all symmetric endomorphisms.

Choose a complex basis among the points and take its real
span $P_{\mathbb R}$. The table gives real pairings of every point
with the basis vectors. Since the Gram matrix is real and
nonsingular, every point has real coordinates in this basis.
The tensors $xx^t$ are therefore real, and their complex span
is $\Sym^2P$, so they span the real symmetric tensors over
$\mathbb R$. Since $m$ sends each spanning tensor $x^{\otimes2}$ to
$\mu x$, the multiplication is real in this basis. Hence every
$\tau_x$, $x\in\Omega'$, preserves the real form.

To see why automorphisms of $V$ preserve $\Omega'$, recall
that $M_s^{0,\natural}\in L_s$ for $s\le9$. Since the reference
projection is injective in this range, the same expressions
in the metric and $m$ give the moments in the candidate.
Every automorphism preserves both the metric and $m$. It follows that $D^-_4,D^-_5$ commute with the induced actions.
For an
automorphism $\gamma$ and a quintet $B$ we have
\[
 D^-_4\big(Q(\gamma B)-\gamma Q(B)\big)
       =D^-_5(\gamma B)-\gamma D^-_5(B)=0.
\]
The space of low pairs is invariant under $\gamma$, since
the pair projections are polynomials in $K$. Hence $\gamma$ preserves both the
quartet relations and the quintet reductions modulo those
relations. It therefore preserves the ideal defining $\F$.
In particular each $\tau_x$ permutes $\Omega'$.

We can now form $D=\sum_{b\in\Omega'}bb^t$, counting each
distinct point once, independently of $M$. Each $\tau_x|_P$ is an isometry
permuting the summands by conjugation. Since these
isometries span the symmetric endomorphisms, $D$ commutes
with every such endomorphism. In particular it preserves each
line $\C v$, since this is the image of $vv^t$ for $v\ne0$.
Hence $D$ is scalar. Its trace is $|\Omega'|\eta$, so
$D=(|\Omega'|\eta/n)I$ and
\[
    (v,v)=\frac{n}{|\Omega'|\eta}\sum_{b\in\Omega'}(v,b)^2 .
\]
For nonzero $v\in P_{\mathbb R}$ the right side is positive
since $\Omega'$ spans $P$. As $(u,u)=3$ and $u\perp P$,
this gives a positive real form $\mathbb R u\oplus P_{\mathbb R}$
of $B$.

We return at last to the pair $e,f$ with $(e,f)=0$. Both
vectors belong to the positive real form just constructed,
on which $R_e$ is self-adjoint by invariance.
To see that it is positive semidefinite, observe that $R_e$
has eigenvectors $e,u-e/2$ with eigenvalues
$2,0$ on the plane spanned by $e,u$. Every vector in the orthogonal complement of this plane
is annihilated by the positive modes $l_n$, since $V_1=0$
and the vector is orthogonal to $e$. The cubic identity of
\S\ref{sec:recognition} therefore applies on this complement. The remaining possible
eigenvalues $0,1/2,1/16$ are all nonnegative. Thus
\[
          (f,R_e f)=(e,f^2)=2(e,f)=0
          \quad\Longrightarrow\quad ef=0 .
\]
By Theorem~\ref{th:recognition} the two Ising vectors are
orthogonal, and hence $V\cong V^\natural$.
\end{proof}

\section*{Checking the character calculations}

The comparison for six inputs in Proposition~\ref{new:character}
illustrates how to check the character calculations in
Sections~\ref{sec:harmonics}--\ref{new:nine}. The geometry of
correlations gives an upper bound of $196$. Decomposing the
tensor cube of $P^\natural$ gives the same number as the
dimension of the invariant space. For this we use
the ordinary character table, centralizer orders and class
power maps, with the row numbering of \cite{ctbl}.

The key is to keep track of permutations of tensor factors
as we project onto a given Monster representation. For a
Monster module $X$, the multiplicity space
$\Hom_{\M}(E_j,X^{\otimes r})$ is the invariant subspace of
$E_j^*\otimes X^{\otimes r}$. Averaging over the group projects
onto this subspace. In the trace of a permutation with cycle
lengths $\ell_1,\ldots,\ell_b$, each cycle contributes one
factor $\Tr_X(a^{\ell_i})$ for a group element $a$. Grouping
the terms by conjugacy class gives the trace on the
multiplicity space as
\[
   \sum_{[a]}\frac{\overline{\chi_j(a)}}{|C_{\M}(a)|}
                  \prod_{i=1}^b\chi_X(a^{\ell_i}).
\]
In the tensor cube of $X=P^\natural$ there are three such traces
$u,v,w$, corresponding to cycle types $111,21,3$. Taking inner
products with the trivial, standard and sign characters of $S_3$
gives $(u+3v+2w)/6$, $(u-w)/3$ and $(u-3v+2w)/6$, respectively.
These are the multiplicities $\iota_j,\sigma_j,\epsilon_j$
of Lemma~\ref{sm:angle}. Since the standard representation
has dimension two, the total multiplicity of row $j$ is
$m_j=\iota_j+2\sigma_j+\epsilon_j$. For instance, the two
trivial and two standard copies on row $2$ give $m_2=6$.
Including the three one-dimensional multiplicity spaces omitted
from the table in that lemma gives
\[
\begin{array}{c|rrrrrrrrrrrrrrr}
 j &1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\ \hline
 m_j &1&6&4&5&4&6&4&5&3&3&0&1&1&1&2
\end{array}
\]
We can now group the six inputs into two triples. The invariant
form identifies an invariant tensor with an endomorphism of
$(P^\natural)^{\otimes3}$ commuting with the Monster. Such an
endomorphism acts on each multiplicity space by an arbitrary
$m_j\times m_j$ matrix, so
\[
      \dim I_6=\sum_j m_j^2
       =2\cdot6^2+2\cdot5^2+3\cdot4^2+2\cdot3^2+2^2+4=196 .
\]
This is just the dimension accounted for by the $175$ forests,
the $15$ splittings of the extra five-point tensor and the
$5+1$ additional terms in the geometric count.

For the fourth and fifth powers we often need only the
symmetric or alternating part. In that case we can sum over the
cycle types implicitly using Newton's identities. For fixed $a$
write $c_i=\chi_X(a^i)$, $s_r=\chi_{\Sym^r X}(a)$ and
$e_r=\chi_{\Lambda^r X}(a)$. Starting with $s_0=e_0=1$, we have
\[
  r s_r=\sum_{i=1}^r c_i s_{r-i},\qquad
  r e_r=\sum_{i=1}^r(-1)^{i-1}c_i e_{r-i}.
\]
The character inner product of Section~\ref{sm:small} now
extracts the multiplicity of any specified row.

The two trace systems in Lemma~\ref{sm:angle} require one
further check, since their solutions determine the compressed
exchanges. With the rows and columns ordered as in the lemma,
elimination modulo seven gives pivots $(6,3,1,2,4,4)$ for
$i=5$ after interchanging rows four and five just before the
fourth pivot. For $i=3$ the pivots are $(1,5,6,6,4,3)$ with
no row exchanges. Both matrices are therefore nonsingular over
the rationals, so substitution in the six original trace
equations suffices to verify each row of values $f_{ij}$.

\section*{Index of notation}
The superscript $\natural$ denotes the reference and is omitted
when we work entirely in Moonshine. In the candidate, a Monster
row number labels a projection obtained by comparison. This
notation does not presuppose a Monster action on the candidate.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.195\linewidth}p{.715\linewidth}r@{}}
\hline
\textbf{Symbol}&\textbf{Meaning}&\textbf{Sec.}\\ \hline
$B,\,u,\,P$ & The weight-two algebra $V_2$, its unit $\omega/2$ and $u^\perp$ in $B$. &1\\
$R_a,\,L_x,\,m$ & Multiplication by $a$ in $B$, the compression of $R_x$ to $P$ and the projected product $m(x,y)=L_xy$. &1\\
$\Omega,\,x_a$ & The Monster class $2A$ and the primary part $e_a-u^\natural/24$ of $e_a$. &1\\
$l_j,\,s(e),\,\tau_x$ & Virasoro modes of $e=u/24+x$, the singular vector evaluated at $e$ and the Miyamoto involution of $e$ when $e$ is Ising. &2\\
$\lambda,\,\psi_i,\,E_b$ & Hodge line, cotangent line at a mark and bundle of $b$-differentials. &3\\
$\B_{g,s},\,C_s,\,T$ & Span of pairs of weight-two correlation tensors on $s$ marks through genus $g$, with $C_s=\B_{9,s}$ and $T=C_{10}$. &3\\
$E_j,\,d_j,\,[j:Y]$ & Monster row $j$, its dimension and its multiplicity in $Y$. &4\\
$I_s,\,L_s,\,Z_s$ & Monster invariants, the span generated by the metric and product, and its orthogonal complement in $I_s$. &4\\
$U_h,\,\pi_h,\,b_h$ & Primaries of weight $h$, projection onto $U_h$ and $b_h(a,b)=\pi_h a_{(3-h)}b$. &4\\
$K,\,\Pi_j,\,F$ & The operator $\sum_i L_{p_i}\otimes L_{p_i}$, its spectral projections and the flip. &4\\
$U,A,B,C$ & Channels $3,4,5,6$ in tensor products. $U,A$ are identified with the weight-three and weight-four primaries. &4, 5\\
$D_e,\,\Pi_D^e$ & Projection onto channels $1$ to $4$ in slots $e$ and its symmetric part. &5\\
$G_s,\,H_s,\,W$ & Common kernel of the $D_e$ in Moonshine, its symmetric part and $H_4$. &5\\
$\F,\,\nu_j$ & Real functions on $\Omega$ and the first degree in which row $j$ occurs. &6\\
$z,\,y$ & The pair invariants $1024(e,f)$ and $z^2+1024(f,\tau_x f)$. &6, 10\\
$N_s$ & Kernel of projection from $C_s$ to its reference component. &7\\
$P_0,\,D_s^-,\,Q$ & The space $\C 1\oplus P$, the quartet tests and the reduction of quintets to quartets. &8\\
$E,\,\sigma,\,M$ & Low pairs, presentations of triples and the extended moment functional. &9\\
$\mathcal I,\,\F,\,C$ & The ideal of relations, $\Sym P/\mathcal I$ and the image of quartets in this quotient. &9\\
$\Omega'$ & The common zeros of $\mathcal I$, each counted once in the final sum. &10\\
\hline
\end{tabular}
\endgroup

\end{document}